\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.08in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{
  pdftitle={Query Bounds for Gaussian Convexity Testing and an Exponential One-Sided Adaptivity Gap},
  pdfauthor={Qian Peng and Peiwei Wu},
  pdfsubject={Testing exact convexity under standard Gaussian measure}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\R}{\mathbb{R}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\eps}{\varepsilon}
\newcommand{\lam}{\lambda}
\newcommand{\Frob}{\mathrm{F}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\Cvx}{\mathcal{C}}
\newcommand{\KL}{\operatorname{KL}}
\newcommand{\Div}{\operatorname{div}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\ball}{\overline B_2^n}
\newcommand{\loss}{\psi_m}
\newcommand{\cost}{\mathsf{C}}
\newcommand{\Poly}{\mathcal{P}}
\newcommand{\HH}{\mathcal{H}}
\newcommand{\LL}{\mathcal{L}}
\newcommand{\BM}{B_{\mathrm{bd}}}
\newcommand{\BV}{B_{\mathrm{hom}}}
\newcommand{\depthRaw}{d_{\mathrm{raw}}}
\newcommand{\depthHom}{d_{\mathrm{hom}}}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}
\title{Query Bounds for Gaussian Convexity Testing\\
and an Exponential One-Sided Adaptivity Gap}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.} \and Peiwei Wu}
\date{December 29, 2026}
\begin{document}
\maketitle

\begin{abstract}
For every fixed $0<\eps<1/2$, one-sided Gaussian convexity testing uses
$O_\eps(n^{7/2}\log^{9/2}(2n))$ adaptive membership queries yet requires
$\exp(\Omega_\eps(n))$ non-adaptive queries, even on compact inputs.
Each query reveals the exact label of a chosen real point. Our adaptive
tester always accepts convex sets and rejects sets at Gaussian
symmetric-difference distance at least $\eps$ from convexity with
probability at least $0.99$. Every rejection exhibits a queried negative
in the convex hull of at most $n+1$ queried positives.

The tester compares nearby rays. A curvature estimate guides a search
along a segment, and large variation between rays can itself yield a
witness. The proof bounds the Gaussian $L^2$ distance of a $C^2$ function
in that space to convexity by $1/\sqrt2$ times the root mean square
Frobenius norm of the negative part of its Hessian. The constant is sharp.

With two-sided error, non-adaptive and adaptive testing take
$O_\eps(n^{15/4}\log^{5/2}(2n))$ and $O_\eps(n^{7/2}\log^3(2n))$ queries,
with lower bounds $\Omega_\eps(n^2/\log^8 n)$ and $\Omega_\eps(n/\log^4 n)$. For independent labeled Gaussian samples,
the leading coefficient of $n\log n$ in the logarithm of the one-sided
sample complexity rises from $1/6$ for radial alternatives to $3/16$
when the label may also depend on a projection onto an unknown subspace
of fixed positive dimension.
\end{abstract}

\section{Introduction}

On the line, a negative point between two positives rules out an
interval. In higher dimensions the corresponding witness is a negative
in the convex hull of the positives. Without such a witness the hull
itself explains every label. We can slightly enlarge a nonempty hull to a rational
polytope that still excludes all the negatives. These polytopes and the
empty set form a countable family. Outside a single null set of seeds,
a one-sided tester cannot reject on any consistent finite transcript.

How much does seeing the labels help in finding a witness? Consider
a quadratic epigraph whose matrix has $\lfloor d/4\rfloor$ eigenvalues
$-1$ and the rest $+1$ in $d$ horizontal dimensions. After a uniform
rotation, the form is typically nonnegative on all pairwise horizontal
differences in a fixed list of subexponential size. The quadratic
identity for convex combinations then puts the whole positive hull
in the epigraph. An adaptive tester can estimate curvature from nearby
rays and query a segment in a direction suggested by the answers.

Let $\gamma=N(0,I_n)$ with density $\phi_n$, and let $\Cvx$ consist of all
convex subsets of $\R^n$, including the empty set. We use the completion
of $\gamma$. A convex set lies in a proper affine subspace or differs
from its interior by a subset of a null boundary. For a fixed measurable
$S\subseteq\R^n$, put
\[
 d_\gamma(S,\Cvx)=\inf_{K\in\Cvx}\gamma(S\mathbin{\triangle}K),
 \qquad \ell=\log(2n/\eps),\quad a=\log(2/\eps).
\]
A query at $x\in\R^n$ returns $\ind_S(x)$. The promises are pointwise
convexity and $d_\gamma(S,\Cvx)\ge\eps$, called $\eps$-farness. The tests
charge only membership calls. The labels are noiseless and there is
no input-dependent advice. An independent labeled Gaussian example costs one
query. Chosen queries can also share randomness or depend on earlier
answers. The query model alone imposes no running-time, random-bit
or finite-precision guarantee.

At each finite bit history the query, stopping and decision maps are
measurable in the private seed. Probabilities must be well defined on
each promised input. A non-adaptive list is fixed by the seed before
any answers. Early stopping leaves its locations fixed.

Unless specified otherwise, each promised
input must be classified correctly with probability at least $2/3$.
One-sided error requires acceptance with probability one for each
convex input. Section~\ref{sec:polytope} proves the uniform assertion
about seeds above. Upper bounds count calls in the worst case over inputs
and seeds. Lower bounds apply even to the supremum over promised inputs
of the expected number of calls. Logarithms are natural unless a base
is shown.

\subsection{General upper bounds}

The next three results hold for $n\ge1$ and $0<\eps\le1$. No interior
point, integration oracle or optimization oracle is supplied.
All three query budgets are polynomial in $n$ and $1/\eps$. Local work
is polynomial as well, counting exact real arithmetic, comparisons,
square roots and independent standard normal and uniform draws at unit
cost. We analyze ideal rejection samplers first. The implementation in
Section~\ref{sec:local} caps the attempts on every seed.
We keep two terms in each bound. In high dimension the cost depends
on how much the answers to nearby queries can differ. At very small
$\eps$ it also matters how much we spend estimating that difference.

\begin{theorem}[Non-adaptive two-sided testing]\label{thm:non}
There is a randomized tester that fixes its entire query list before
receiving any labels and uses
\[
 O\big(n^2\eps^{-12}\ell^3a^8+n^{15/4}\eps^{-21/2}\ell^{5/2}a^7\big)
\]
queries.
It accepts every convex input with probability at least $0.99$ and
rejects every $\eps$-far input with probability at least $0.99$.
\end{theorem}

\begin{theorem}[Adaptive two-sided testing]\label{thm:two}
An adaptive randomized tester achieves the same two guarantees with
$O(n^2\eps^{-11}\ell^4a^3+n^{7/2}\eps^{-8}\ell^3a^2)$ queries.
\end{theorem}

\begin{theorem}[Adaptive one-sided testing]\label{thm:one}
An adaptive randomized tester uses
$O(n^2\eps^{-11}\ell^5a^7+n^{7/2}\eps^{-8}\ell^{9/2}a^3)$ queries,
always accepts convex inputs and rejects every $\eps$-far input with
probability at least $0.99$. On every rejection, for the query sequence
$(x_i)$, it returns indices $i_-,i_1,\ldots,i_k$ and coefficients
$\omega_1,\ldots,\omega_k$ such that $k\le n+1$ and
\[
 \ind_S(x_{i_-})=0,\qquad \ind_S(x_{i_j})=1,\qquad
 \omega_j\ge0,\qquad \sum_j\omega_j=1,\qquad
 x_{i_-}=\sum_j\omega_jx_{i_j}.
\]
The certificate can be recovered with polynomially many exact real
operations and comparisons in $n$ and $1/\eps$.
\end{theorem}

For fixed proximity, the second term dominates in each theorem.
For varying proximity the two terms distinguish the cost of checking
scalar variances from that of resolving small negative eigenvalues.
For example the non-adaptive bound can also be written more loosely as
$O(n^{15/4}\eps^{-12}\ell^{5/2}a^{17/2})$, using
$\ell/a\le 1+\log n/\log 2$. The powers of $\eps^{-1}$ here are upper bounds. The lower
bounds below fix $\eps$ and do not imply matching accuracy dependence.
The results allow arbitrary measurable far inputs, including sets whose
labels reverse repeatedly along a ray. The distinction between drawing a
real point and describing one exactly by a finite string is essential.

\begin{theorem}[Null-set obstruction]\label{thm:null}
Suppose that on the all-zero transcript a tester's queries lie almost
surely in a common Gaussian null set. For each $0<\eps<1/2$ there is a
compact $S$ with $d_\gamma(S,\Cvx)>\eps$ on which the transcript law
is identical to that on the empty set. Thus both errors cannot be below
$1/2$. This applies in particular to adaptive exact point queries encoded
by finite strings under a fixed decoding rule, even at variable precision.
\end{theorem}

The threshold is sharp. At mass $1/2$ a convex ball can improve on the
empty set by centering at a density point of the input. At every other
mass either the empty set or the whole space already has error below
$1/2$. The upper bounds have large constants and give no
positive-tolerance guarantee. For $\alpha\in(0,1/2)$, a majority vote
over an odd number $k\ge3\log(1/\alpha)$ of independent copies reduces
either two-sided error to at most $\exp(-2k(0.49)^2)\le\alpha$
by Hoeffding's bound~\cite[Theorem 2]{Hoeffding}. All non-adaptive lists
can be drawn together. With one-sided error, a single certificate in
$\ceil{\log(1/\alpha)/\log 100}$ independent runs suffices for rejection.

\subsection{Lower bounds and the role of adaptivity}

\begin{theorem}[Membership lower bounds]\label{thm:lower}
Fix $0<\eps<1/2$. As $n\to\infty$, the worst-case expected query
costs of two-sided testing are at least
$\Omega_\eps(n^2/\log^8 n)$ non-adaptively and
$\Omega_\eps(n/\log^4 n)$ adaptively. For one-sided testing the
lower bounds are $\exp(\Omega_\eps(n))$ and $\Omega_\eps(n)$,
respectively. All four bounds continue to hold when both promises
are restricted to compact sets.
\end{theorem}

\begin{corollary}[Exponential one-sided separation]\label{cor:gap}
At every fixed $0<\eps<1/2$, the ratio of non-adaptive to adaptive
one-sided query complexity is at least $\exp(\Omega_\eps(n))$.
This holds for general inputs and for compact inputs.
\end{corollary}
\begin{proof}
The logarithm of the adaptive budget in Theorem~\ref{thm:one} is
$O_\eps(\log n)$. Dividing the non-adaptive lower bound in
Theorem~\ref{thm:lower} by this budget preserves its exponential order.
\end{proof}

For general inputs the two-sided polynomial exponents remain in
$[2,15/4]$ non-adaptively and $[1,7/2]$ adaptively, ignoring logarithms.
The latter interval also bounds the adaptive one-sided exponent.
The two intervals overlap, so the bounds do not separate the general
two-sided exponents. Independent samples give one possible
non-adaptive list. Their lower bounds rely on independence of the
directions and leave open the cost of a better arrangement.

\paragraph{Accuracy on the line and in higher dimensions.}
As $\eps\downarrow0$, every dimension requires $\Omega(1/\eps)$
queries, even for adaptive two-sided testing on compact inputs.
The interval $[2\eps,1-2\eps]$ contains $\Omega(1/\eps)$ disjoint
open gaps of length $2\eps$. Each gap defines an alternative by removing
the points whose first Gaussian coordinate has quantile in that gap.
On each line parallel to the first axis an interval either misses a
whole flank or covers the gap, so the error against convexity is at
least $2\eps$. Intersecting every input with the same closed ball
of mass at least $1-\eps$ leaves each alternative $\eps$-far.
On the ball input the probability of querying each removed region
must be at least $1/3$, by coupling to the corresponding alternative.
Summing over disjoint regions proves the bound.

For $n=1$ the hull test on $\ceil{24/\eps}$ independent
samples already suffices. On a far input the positive mass is at least $\eps$.
Since the law has no atoms, two cuts can isolate positive mass
$\eps/4$ in each tail. The interval between
the cuts contains negative mass at least $\eps/2$, by farness from
that interval. All three groups are hit except with probability at
most $3\exp(-6)<1/100$. A negative between two positives is an exact certificate.
The cuts only enter the argument.

\subsection{What the quadratic examples settle}

Write $d=n-1$ for $n\ge2$. For a real symmetric $d\times d$ matrix $A$ put
\[
 f_A(x)=\frac{x^\top Ax-\operatorname{tr} A}{\sqrt d},
 \qquad E_A=\{(x,y)\in\R^d\times\R:y\ge f_A(x)\}.
\]
The centering makes the height have mean zero on a Gaussian input.
Let $\mathcal E_K$ consist of these epigraphs with
$\|A\|_{\Frob}\le K\sqrt d$ and a known vertical axis. Here
$\|\cdot\|_{\Frob}$ is the Frobenius norm.

\begin{theorem}[Known-axis quadratic epigraphs]\label{thm:family}
For each fixed $0<\eps<1/2$ take $K=2048/(1/2-\eps)$. Then
all four lower rates of Theorem~\ref{thm:lower} hold with the far inputs
restricted to $\mathcal E_K$. In the two-sided rows convex inputs may
also be restricted to $\mathcal E_K$. With these promises the upper
bounds in Table~\ref{tab:family} hold. In the one-sided rows perfect
acceptance of every convex set is retained throughout.

The order of $K$ is necessary. For an absolute $c_0>0$, every member
of $\mathcal E_{K'}$ has distance at most $1/2-c_0/(1+K')$ from
convexity, for all $K'\ge0$.
\end{theorem}

\begin{table}[ht]
\centering
\small
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}lccl@{}}
\toprule
\shortstack[l]{Error and\\query order}&
\shortstack{General lower bound,\\also for compact inputs}&
\shortstack{Upper bound for the\\indicated quadratic promise}&
\shortstack[l]{What this\\settles}\\
\midrule
Two-sided, non-adaptive & $\Omega_\eps(n^2/\log^8 n)$ & $O_\eps(n^2)$ & Exponent $2$\\
Two-sided, adaptive & $\Omega_\eps(n/\log^4 n)$ & $O_\eps(n)$ & Exponent $1$\\
One-sided, non-adaptive & $\exp(\Omega_\eps(n))$ & $\exp(O_\eps(n))$ & Exponential order\\
One-sided, adaptive & $\Omega_\eps(n)$ & $O_\eps(n)$ & Linear order\\
\bottomrule
\end{tabular}
\caption{Fixed $0<\eps<1/2$. The last two columns concern the
known-axis promise of Theorem~\ref{thm:family}. In both one-sided rows
the tester accepts every convex set. Intersecting the hard examples
with a ball gives compact lower bounds but generally destroys the
epigraph promise.}\label{tab:family}
\end{table}

\subsection{Prior results and the role of the oracle}

The closest membership bounds are due to Chen, De, Nadimpalli,
Servedio and Waingarten (CDNSW). They describe the hull certificate
in \cite[full paper, Section 1.2.2]{CDNSW}. For exact convexity their
Theorem~1 gives an $n^{\Omega(1)}$ one-sided lower bound at some
constant proximity, even with adaptivity. Their Theorem~3 gives a
non-adaptive two-sided lower bound of $n^{1/4-c}$ for every $c>0$
at a proximity $\eps_c>0$. Theorem~\ref{thm:lower} raises this last
exponent to $2$ up to logarithms at every fixed $\eps<1/2$.
The exponential lower bound in CDNSW's Theorem~2 concerns
\emph{tolerant} testing. For some $0<\eps_1<\eps_2<1/2$, distinguishing
$\eps_1$-close sets from $\eps_2$-far sets takes
$2^{\Omega(n^{1/4})}$ non-adaptive queries even with two-sided error.
The polynomial upper bound in Theorem~\ref{thm:non} requires convexity
on the yes side.

CDNSW already use signed moment matching, rotated quadratic thresholds
and a section equal to the exterior of a ball
\cite[full paper, Section 6, (44)--(45) and (53)]{CDNSW}.
We match a growing number of moments while retaining fixed mass at a
negative atom, compare entire spaces of linear measurements, and prove
that the exterior has asymptotic distance $1/2$ even against shifted
convex competitors.

The distinction between chosen queries and independent Gaussian examples
matters even for a single batch. Chen, Freilich, Servedio and Sun
\cite[Theorems 3 and 4]{CFSS} give a two-sided sample upper bound of
$n^{O(\sqrt n/\eps^2)}$ and a lower bound of $2^{\Omega(\sqrt n)}$
for sufficiently small constant $\eps$. Correlations between query
locations allow Theorem~\ref{thm:non} to use only polynomially many bits.
For one-sided error, their Theorems~1 and~2 give a $2^{\Omega(n)}$
sample lower bound for $\eps<1/2$ and an $(n/\eps)^{O(n)}$ upper bound.
Their test looks for a negative in the positive hull. The lower bound
uses convex position~\cite[full paper, Lemma 29]{CFSS}. A membership tester can put three
points on a line deliberately. In the relative-volume model, Blais and
Bommireddi~\cite[Theorem 1.2]{BB} give a body far from convexity that
typically contains the whole hull of exponentially many uniform points
sampled from it.

Our Theorem~\ref{thm:passive} puts the logarithm of the one-sided
sample cost between $\tfrac3{16}n\log n-O_\eps(n)$ and
$\tfrac14 n\log n+O_\eps(n)$. The lower coefficient is exact when the
radius and a projection onto an unknown subspace of fixed positive
dimension determine the label on far inputs. For radial alternatives it drops to $1/6$.

Needell, Swartworth and Woodruff (NSW)~\cite[full paper, Definition 1]{NSW}
test positive semidefiniteness using matrix--vector or bilinear queries.
Their gap compares the most negative eigenvalue with the Schatten
$p$-norm, $1\le p\le\infty$. The matrix $A=\operatorname{diag}(-1,1,\ldots,1)$
has operator-relative gap one, yet replacing $A$ by $A_+$ changes
its epigraph on Gaussian mass at most $1/\sqrt d$. At fixed distance
we need negative eigenvalues with total squared magnitude at least a
constant multiple of $d$. NSW's rotation simulation and directional descent are
precedents for the adaptive arguments here. Our comparison also involves
the trace, and we must pay for every step of descent in threshold bits.

\subsection{\texorpdfstring{F\kern0.04em rom}{From} a bit to a violation}

For a closed convex set $K$ and $c$ in its interior, the scales $a>0$
such that $c+(z-c)/a\in K$ form an upper interval. The length of the
excluded interval is the gauge of $K-c$ at $z-c$. For instance, for
$K=\{x:u\cdot x\ge b\}$ with $u\ne0$ and $u\cdot c>b$, the length is
$(u\cdot(c-z))_+/(u\cdot c-b)$.
A uniformly sampled scale in a bounded range estimates the clipped
length with one bit. For arbitrary inputs the level-one prediction
can be wrong even when the length is convex, so we also compare it
with labels.

A convex approximation inequality explains why these two tests suffice.
A smooth function on our Gaussian domain is close in $L^2$ to a convex
function if its negative Hessian is small in mean square. We perturb the reference
law in convex order and choose a common source for the two transport
maps. Entropy regularizes the difference of maximal correlations.
Its first variation and integration by parts produce a positive
semidefinite matrix field for each separating functional. The sharp
constant comes from retaining two terms in the entropy at the midpoint
of the maps. Displacement controls the score of the source. A relative
Jacobian term gives the same control a second time.

Santambrogio's moment measure problem~\cite[preprint, (P) and Section 3]{Sant}
adds entropy to a maximal correlation. The Bass functional of
Backhoff-Veraguas, Schachermayer and Tschiderer~\cite[preprint, (1.5)]{BST}
subtracts two maximal correlations, convolving the source with a Gaussian
in the first term. In \eqref{eq:min} both terms use the same source.
We penalize its relative entropy and let the two targets approach each
other. The tester never computes the source or the field.

A distinction from second-order transport duality is useful here.
For compactly supported laws $\mu\preceq_{\rm cx}\nu$, Strassen's theorem
in the form of Bo{\l}botowski and Bouchitt\'e~\cite[preprint, Theorem 2.3]{BoB}
gives $X\sim\mu$, $Y\sim\nu$ with $\E[Y\mid X]=X$. The linear term
thus vanishes in expectation. Taylor expansion along the segments represents
the change of expectations by pairing the Hessian with a positive
matrix-valued measure. Its integrand at $X+t(Y-X)$ is
$(1-t)(Y-X)(Y-X)^\top$ for $0\le t\le1$. This observation alone gives
no $L^2$ density estimate relative to the reference Gaussian. Obtaining
that estimate with a dimension-independent constant is the purpose of
Sections~\ref{sec:entropy} and~\ref{sec:field}.

Ferreira Pinto Jr., Marcussen, Mossel and Nadimpalli~\cite[Question 5]{FPMN}
ask whether the expected operator norm of the negative Hessian controls
Gaussian distance to convexity for Lipschitz functions up to a polynomial
factor in the dimension. For the $L^2$ norm in their Section~1.1,
a translated bump rules this out already on the line
(Section~\ref{sec:polarL2}). With a second moment we obtain
\[
 \inf_{G\ \mathrm{convex}}\|F-G\|_{L^2(\lam)}
 \le\frac{1}{\sqrt2}\left(\int\|(D^2F)_-\|_{\Frob}^2\dd\lam\right)^{1/2} .
\]
Here $\lam$ may be Gaussian measure conditioned on any compact convex
domain of positive mass. More generally its potential may have Hessian
at least $I$ there (Corollary~\ref{cor:distance}). The constant is
sharp already on the line in the limit of expanding intervals.
The approximants have no Lipschitz restriction. The square matters for testing.
A perturbation of height $m$ on a set of mass $\eps$ costs order
$m\sqrt\eps$ in $L^2$, compared with $m\eps$ in $L^1$.

The upper bounds begin with a choice between a prediction error and
negative curvature. The unpaired tests illustrate how either signal can
be detected. Pairing observations then lets a scalar variance estimate
rule out strong curvature at many levels. A large variance can disqualify
an anchor in the two-sided test. With one-sided error it must instead
guide a search for a witness. Algorithm~\ref{alg:one} gives the final
search, including the case when a ray lacks its expected positive endpoint.

The transport proof in Sections~\ref{sec:entropy}--\ref{sec:field}
is self-contained apart from the cited background. The lower bounds
in Sections~\ref{sec:epidist}--\ref{sec:full} need only the Gaussian
rotation estimate of Section~\ref{sec:gausstail} from the upper bounds.
The sample arguments use the alternating strips and the countable
witnesses from Sections~\ref{sec:limits} and~\ref{sec:polytope}.

\section{\texorpdfstring{T\kern0.04em wo}{Two} estimates for transport from a common source}\label{sec:entropy}

A bound on the optimal cost between two targets would not suffice for
the approximation argument. We need to compare the two transports at
the same source point.

Throughout this section and the next, $D\subset\R^n$ is compact and convex
with nonempty interior. Our application takes $\lam=\gamma(\,\cdot\mid D)$,
independently of the input set. The proof works more generally with
$\dd\lam=Z_D^{-1}e^{-V(x)}\ind_D(x)\dd x$, where $V$ is $C^2$ near
$D$ and $D^2V\succeq I$ on $D$. We also use auxiliary targets with
curvature bound $D^2V\succeq\kappa I$, $\kappa>0$. The entropy penalty
on the \emph{source} will always use the full standard Gaussian. Write $T_\#\nu$ for
pushforward, $|\,\cdot\,|$ for the Euclidean norm and
$A:B=\operatorname{tr}(A^\top B)$ for the Frobenius inner product, with
norm $\|\cdot\|_{\Frob}$. For probability measures $\xi,\zeta$, set
$\KL(\xi\mid\zeta)=\int\log(\dd\xi/\dd\zeta)\dd\xi$ if $\xi\ll\zeta$
and $+\infty$ otherwise. Logarithms are natural unless indicated.

Let the source $\nu$ have finite $\KL(\nu\mid\gamma)$ and write
$\rho$ for its Lebesgue density. Tilting $\gamma$ by the exponential of
a bounded function $f$ and using nonnegativity of relative entropy gives
$\int f\dd\nu\le\KL(\nu\mid\gamma)+\log\int\exp(f)\dd\gamma$.
Truncating $|p|^2/4$ and passing to the limit yields
\[
 \int |p|^2\dd\nu(p)\le4\KL(\nu\mid\gamma)+2n\log 2.
\]
Consequently $\log\rho$ is integrable under $\nu$. Indeed $\log\phi_n$
is integrable by the moment bound, and the negative part of any log
likelihood ratio has integral at most $1/\exp(1)$ under the numerator
law, by the lower bound on $r\log r$.

\subsection{Displacement of the two maps}

The coupling in this argument matters. The minimum cost between two
copies of $\gamma$ is zero, while the coupling $(p,-p)$ costs $4n$.
Our coupling comes from the two maps in the first variation. Interpolating
them gives a generalized geodesic with base $\nu$ in the sense of
Ambrosio, Gigli and Savar\'e~\cite[Definition 9.2.2 and Proposition 9.3.9]{AGS}.
We prove the entropy estimate on the constrained domain, retaining the
Jacobian term that will give the sharp constant.

\begin{lemma}\label{lem:disp}
Let $X$ and $Y$ be gradients of finite convex potentials on $\R^n$, with
$X_\#\nu=\lam$, $Y_\#\nu=\eta$ and $\KL(\eta\mid\lam)<\infty$. Then
\begin{equation}\label{eq:disp}
 \int |Y-X|^2\dd\nu\le 2\KL(\eta\mid\lam).
\end{equation}
For a target $\lam$ of curvature at least $\kappa>0$ the right side
is divided by $\kappa$.
\end{lemma}

\begin{proof}
We work on pieces where the maps are Lipschitz. The two ingredients are
Alexandrov's theorem on second-order expansion~\cite[Theorem 6.9]{EG}
and the area formula with multiplicities~\cite[Theorem 3.8]{EG}.
At a point $p$ of second-order expansion
of a convex potential $u$, with quadratic term
$\tfrac12(q-p)^\top A(q-p)$, we have $A\succeq0$ and
\[
 \nabla u(q)=\nabla u(p)+A(q-p)+o(|q-p|)
\]
as $q\to p$ through differentiability points. Indeed, put $r=|q-p|$.
Convexity bounds the $i$th partial derivative at $q$ between
the difference quotients with steps $\pm\beta r$ along coordinate $i$.
Expanding at $p$ and subtracting the proposed linearization bounds
the absolute error divided by $r$ by $\beta|A_{ii}|/2+o(1)/\beta$
for fixed $\beta>0$. The claim follows as $q\to p$ and then
$\beta\downarrow0$.

On a common Borel set of full $\nu$-measure these expansions hold
and the images lie in $D$. Both maps are Lipschitz on countably many
pieces covering the set. For each $j$ consider the points where
both difference quotients in norm are bounded by an integer $j$ at
all distances less than $1/j$, and subdivide into sets of diameter
less than $1/j$. These conditions are measurable by testing against
a countable dense subset, using relative continuity. On each piece we
discard the points that are not Lebesgue density points and those where
either Lipschitz extension fails to be differentiable. The density theorem~\cite[Theorem 1.35]{EG} and
absolute continuity make these deletions $\nu$-null. At the remaining points the
extension derivatives agree with the relative ones, since a linear
approximation on a set of density one is unique. We denote them by $DT$.

Each endpoint map is injective after a null deletion. For $X=\nabla u$,
we have $p\in\partial u^*(X(p))$, where $u^*$ is the convex conjugate.
Its domain supports the absolutely continuous image law, hence has full
dimension and null boundary. In the interior $u^*$ is differentiable
Lebesgue almost everywhere, so $p=\nabla u^*(X(p))$ almost surely.
The same argument applies to $Y$. On each remaining piece the area
formula sends the zero-determinant set to a Lebesgue null set. Absolute
continuity of each image law makes its preimage $\nu$-null. Thus on a
common full-measure set both derivative matrices are positive definite.

For $0<\theta<1$, the map $Z=(1-\theta)X+\theta Y$ has positive
definite derivative there and is also injective. Indeed, if $Z(p)=Z(q)$,
pairing the difference with $p-q$ gives a zero sum of two monotonicity
terms with positive coefficients. Both terms are
nonnegative, hence both vanish. For the potential of $X$ the two
supporting-plane inequalities must then be equalities. Thus $X(p)$ is
a subgradient at $q$ and equals $X(q)$ by differentiability. Injectivity
of $X$ gives $p=q$.

After making the pieces disjoint, we apply the area formula for
$T=X,Y,Z$ on each piece with weight $\rho/\det DT$, first for simple
weights and then by monotone convergence. Since the images
are disjoint for each $T$, the law $T_\#\nu$ is absolutely continuous
with density $f_T$ satisfying
\[
 f_T(T(p))=\frac{\rho(p)}{\det DT(p)}
 \qquad\text{for $\nu$-almost every $p$.}
\]
Convexity of $D$ keeps $Z$ in $D$. The relative entropy integrand pulled
back to the source is therefore
\[
 \log\rho(p)-\log\det DT(p)+V(T(p))+\log Z_D .
\]
Concavity of $\log\det$ and the curvature bound on $V$ give
\[
 0\le\KL(Z_\#\nu\mid\lam)
 \le\theta\KL(\eta\mid\lam)
       -\frac{\kappa\theta(1-\theta)}2\int |X-Y|^2\dd\nu .
\]
Both endpoint integrands are integrable, and the negative part for
$Z$ is integrable by the likelihood bound. Divide by $\theta$ and
let $\theta\downarrow0$.

We record what was lost by dropping the determinant contribution
at $\theta=1/2$. Put $J=(DX+DY)/2$ and
$D_*=J^{-1/2}(DY-DX)J^{-1/2}$. Then $I\pm D_*/2$ are positive
definite, and
\[
 \log\det J-\tfrac12(\log\det DX+\log\det DY)
 =-\tfrac12\log\det(I-D_*^2/4)\ge\tfrac18\|D_*\|_{\Frob}^2 .
\]
Thus for $\kappa=1$ and $Z=(X+Y)/2$ we have
\begin{equation}\label{eq:midKL}
 8\KL(Z_\#\nu\mid\lam)+\int\big(|Y-X|^2+\|D_*\|_{\Frob}^2\big)\dd\nu
 \le4\KL(\eta\mid\lam).
\end{equation}
\end{proof}

\subsection{\texorpdfstring{T\kern0.04em ranslations}{Translations} and the weak derivative}

For a uniformly convex target potential on the full space, Kolesnikov
\cite[preprint, Theorem 3.1]{Kol} bounds the integrated squared
Hilbert--Schmidt norm of the derivative of the optimal map by the source
Fisher information divided by the target curvature. His Theorem~4.3
bounds translates of the map and Proposition~4.4 recovers the derivative
bound by difference quotients. Here we start from \eqref{eq:disp} so
that the target density can drop to zero outside $D$.

\begin{lemma}\label{lem:deriv}
Suppose $\rho=\exp(\chi)\phi_n$ with $\chi$ globally Lipschitz. Set
$b=\nabla\log\rho$, defined Lebesgue almost everywhere. For $X$ as in
Lemma~\ref{lem:disp}, $X\in W^{1,2}_{\mathrm{loc}}(\R^n;\R^n)$,
its weak derivative $DX$ is symmetric positive semidefinite almost
everywhere, and
\begin{equation}\label{eq:energy}
 \int\|DX\|_{\Frob}^2\dd\nu\le\int |b|^2\dd\nu.
\end{equation}
For target curvature at least $\kappa>0$, divide the right side by
$\kappa$.
\end{lemma}

\begin{proof}
We first take $\kappa=1$. Since $b(p)=\nabla\chi(p)-p$, the right
side is finite. Fix a unit
vector $v$ and let $\nu_a$ be the law of $p+av$ for $p\sim\nu$.
The translated map $p\mapsto X(p+av)$ is again a convex gradient.
The measures $\nu_a$ and $\nu$ are equivalent. Under $X$ their
likelihood ratio becomes its conditional expectation given $X$.
Jensen's inequality for $r\log r$ and \eqref{eq:disp} give
\[
 \int|X(p+av)-X(p)|^2\dd\nu(p)
 \le 2\KL(X_\#\nu_a\mid\lam)\le2\KL(\nu_a\mid\nu).
\]
We claim that
\begin{equation}\label{eq:translation}
 \lim_{a\to0}\frac{2\KL(\nu_a\mid\nu)}{a^2}
     =\int(v\cdot b)^2\dd\nu .
\end{equation}
Indeed, let $w_a(p)=\log\rho(p-av)-\log\rho(p)$. Since
$\int\exp(w_a)\dd\nu=1$, the entropy is the integral against $\nu$
of $\Psi(w_a)$, where
\[
 \Psi(w)=\exp(w)w-\exp(w)+1=\int_0^w t\exp(t)\dd t.
\]
Thus $0\le\Psi(w)\le w^2\exp(|w|)/2$ and $\Psi(w)/w^2\to1/2$ at
zero. Almost everywhere $w_a/a\to-v\cdot b$, and for $|a|\le1$,
$|w_a|\le |a|(|p|+\operatorname{Lip}(\chi)+1)$. Gaussian decay
dominates the resulting quadratic times an exponential linear in
$|p|$, proving \eqref{eq:translation} by dominated convergence.

The directional difference quotients are now bounded in $L^2(\nu)$
as $a\to0$. Any weak subsequential limit is the distributional derivative.
To see this, pair with $\psi/\rho$ for compactly supported smooth
$\psi$, change variables in the translated term and pass to the limit.
The density is locally bounded above and away from zero. Weak lower
semicontinuity gives $\int|\partial_v X|^2\dd\nu\le\int(v\cdot b)^2\dd\nu$.
Summing over an orthonormal basis proves \eqref{eq:energy}.
For general $\kappa$, Lemma~\ref{lem:disp} divides both upper bounds
in the translation estimate by $\kappa$, and the factor persists in the
directional derivative bound. The weak derivatives
agree almost everywhere with the matrices used in \eqref{eq:midKL}.
Indeed on each Lipschitz piece they agree with the derivative of its
Lipschitz extension by locality of weak derivatives (apply the Sobolev
chain rule for positive and negative parts to the difference).
The entire distributional Hessian of the convex potential is therefore
represented by this field. Symmetry and positivity follow by local
mollification of the potential.
\end{proof}

\begin{corollary}\label{cor:ibp}
Under the hypotheses of Lemma~\ref{lem:deriv}, for $F$ of class $C^2$
on a neighborhood of $D$,
\begin{equation}\label{eq:ibp}
 -\int b(p)\cdot\nabla F(X(p))\dd\nu(p)
     =\int D^2F(X(p)):DX(p)\dd\nu(p).
\end{equation}
\end{corollary}
\begin{proof}
Multiply $F$ by a smooth cutoff equal to one near $D$ and supported
inside its domain. The extended gradient has bounded derivative.
The local Sobolev chain rule identifies the divergence of $\nabla F(X)$
with $D^2F(X):DX$. Integrate against the locally Lipschitz $\rho$
using a cutoff equal to one on the radius-$j$ ball, supported on the
radius-$2j$ ball and with gradient bounded by a constant times $1/j$.
The cutoff error tends to zero since $\nabla F$ is bounded on $D$.
The other terms are integrable by \eqref{eq:energy} and $b\in L^2(\nu)$.
All differentiation here takes place in the source variable.
\end{proof}

\section{Convex order and a positive matrix field}\label{sec:field}

For a real symmetric matrix $A$, let $A_-$ have eigenvalues
$\max(0,-a_i)$ in an eigenbasis of $A$ with eigenvalues $a_i$.
Thus $A=A_+-A_-$ with $A_\pm\succeq0$. Matrix-valued $L^2$ norms
use the Frobenius norm. In this section $G$ ranges over the finite
convex functions on all of $\R^n$. The key is to represent a functional
that is nonnegative on convex functions by a positive semidefinite field.
Only the negative part of the Hessian can then contribute to a negative
value of the functional.

\begin{theorem}[Matrix representation]\label{thm:field}
Let $h\in L^2(\lam)$ and assume
\begin{equation}\label{eq:polar}
 \int hG\dd\lam\ge0\qquad\text{for every such $G$.}
\end{equation}
There is a field $B\in L^2(\lam;\Sym_n)$ with $B\succeq0$ almost
everywhere such that
\begin{equation}\label{eq:field}
 \|B\|_{L^2(\lam)}\le\|h\|_{L^2(\lam)}/\sqrt2,\qquad
 \int hF\dd\lam=\int B:D^2F\dd\lam
\end{equation}
simultaneously for every $F$ of class $C^2$ on a neighborhood of $D$.
\end{theorem}

\begin{corollary}[Convex approximation]\label{cor:distance}
For each such $F$,
\begin{equation}\label{eq:distance}
 \inf_{G\ \mathrm{convex}}\|F-G\|_{L^2(\lam)}
 \le\frac1{\sqrt2}\left(\int\|(D^2F)_-\|_{\Frob}^2\dd\lam\right)^{1/2}.
\end{equation}
\end{corollary}

\begin{proof}[Proof of Corollary~\ref{cor:distance} from Theorem~\ref{thm:field}]
The left side is the supremum of $-\int hF\dd\lam$ over the $h$ in
Theorem~\ref{thm:field} with $\|h\|_{L^2(\lam)}\le1$. Indeed, project
$F$ onto the closed $L^2$ cone obtained by taking the closure of the
convex restrictions. If the projection $G_0$ differs from $F$, the
projection inequality tested at $0$ and $2G_0$ gives
$\langle G_0-F,G_0\rangle=0$. Thus $(G_0-F)/\|G_0-F\|_{L^2(\lam)}$
satisfies \eqref{eq:polar} and attains the distance in the dual formula.
Conversely, pair any admissible $h$ with $G-F$ and use Cauchy--Schwarz.
Taking $h=0$ covers zero distance.

The pairing of two positive semidefinite matrices is nonnegative.
By \eqref{eq:field} and Cauchy--Schwarz,
\[
 -\int hF\dd\lam
 \le \int B:(D^2F)_-\dd\lam
 \le \frac{\|h\|_{L^2(\lam)}}{\sqrt2}\|(D^2F)_-\|_{L^2(\lam)}.
\]
Taking the supremum proves the bound. Only membership of the projection
in the closed cone was needed.
\end{proof}

\subsection{Choosing the source}

We first take $h$ smooth on a neighborhood of $D$, with $|h|\le1$
on $D$. We remove these restrictions after constructing the field. Direct truncation of $h$
could destroy the sign condition \eqref{eq:polar}.
The function $h$ annihilates affine functions by \eqref{eq:polar}
because both signs are convex. In particular $\int h\dd\lam=0$.
Write $H=\|h\|_{L^2(\lam)}$, choose $R$ with $|x|\le R$ on $D$, and
fix $0<t<1$. Then $\mu=(1+th)\lam$ is a probability measure, and
$\lam$ precedes $\mu$ in convex order, meaning that the integral of
each convex $G$ increases weakly.

For a source probability $\nu$ of finite second moment and a probability
$\kappa$ on $D$ define
\[
 J_\kappa(\nu)=\max_{\pi\in\Pi(\nu,\kappa)}
       \int p\cdot x\dd\pi(p,x),
\]
where $\Pi$ denotes the set of couplings. Tightness and uniform
integrability of $R|p|$ for fixed first marginal give attainment.
Write $W_1$ for the infimum of expected Euclidean distance over
couplings. Gluing a coupling of two sources to an optimizing coupling
with $\kappa$ changes the objective by at most $R$ times the mean source
displacement. Exchanging the sources proves $R$-Lipschitz continuity
of $J_\kappa$ in $W_1$.

For every source we have
\begin{equation}\label{eq:order}
 J_\mu(\nu)-J_\lam(\nu)\ge0.
\end{equation}
To see the direction of this inequality, first let
$\nu=\sum_{i=1}^k a_i\delta_{p_i}$. Transportation duality gives
\[
 J_\kappa(\nu)
 =\inf_{d\in\R^k}\left\{\sum_{i=1}^k a_i d_i+
       \int\max_{1\le i\le k}(p_i\cdot x-d_i)\dd\kappa(x)\right\}.
\]
For a finite target this is linear programming duality, eliminating
the target variables by taking the indicated maximum. Approximate
a general target on $D$ by finite probabilities in $W_1$. The maximum
over couplings and the displayed infimum are both Lipschitz with
constant $\max_i|p_i|$, by gluing and by the uniform Lipschitz bound
on the integrands, respectively. For every $d$ the integrand is convex,
so the expression in braces for $\mu$ dominates that for $\lam$.
The order survives taking infima, and approximation of the source in
$W_1$ by finite laws gives \eqref{eq:order}.

For $\delta>0$ choose $\nu$ to minimize
\begin{equation}\label{eq:min}
 J_\mu(\nu)-J_\lam(\nu)+t\delta\,\KL(\nu\mid\gamma)
\end{equation}
over sources of finite second moment. The common source makes it possible
to differentiate both transport terms by moving the same points.
The penalty makes this variation informative about the source density.

\begin{lemma}\label{lem:min}
A minimizer exists. Every minimizer satisfies, with
$P_\nu^2=\int|p|^2\dd\nu(p)$,
\begin{equation}\label{eq:moment}
 \KL(\nu\mid\gamma)\le\frac{2R\sqrt n}{t\delta},\qquad
 \delta P_\nu\le\left(\frac{8R\sqrt n\,\delta}{t}+2n\delta^2\log2\right)^{1/2}.
\end{equation}
\end{lemma}
\begin{proof}
Comparison with $\gamma$ and \eqref{eq:order} bound the entropies of
a minimizing sequence. The moment bound in Section~\ref{sec:entropy}
gives bounded second moments, hence tightness and uniform integrability
of first moments. A weakly convergent subsequence converges in $W_1$
and its limit has finite second moment. Relative entropy is weakly lower
semicontinuous, by its variational formula as a supremum of
$\int f\dd\nu-\log\int\exp(f)\dd\gamma$ over bounded continuous $f$.
Continuity of both $J$ terms gives a minimizer. Since
$|J_\kappa(\gamma)|\le R\sqrt n$, comparison once more with $\gamma$
and the moment bound give \eqref{eq:moment}.
\end{proof}

The source is absolutely continuous by finite entropy. Thus Brenier's
theorem~\cite{Brenier}, in the finite-second-moment form of
Villani~\cite[Theorem 2.12(ii)]{Villani}, gives uniqueness of both
optimal plans. Convex gradients $X$ and $Y$ induce the plans to $\lam$
and $\mu$, respectively.
Indeed maximizing the inner product minimizes the squared displacement
for fixed marginals. The potentials may be taken finite and $R$-Lipschitz
on $\R^n$. For each, take the supremum of its supporting planes at a
full-measure set of transported differentiability points with slopes
in $D$. At one such point all planes are bounded above by the potential
there. Their slopes are bounded, so the supremum is finite everywhere.
At the retained points it agrees with the original potential and retains
the supporting slope, which is the new gradient almost everywhere.

\subsection{Stationarity and positivity}

\begin{lemma}\label{lem:stationary}
The density $\rho$ of a minimizer satisfies, in distributions,
\begin{equation}\label{eq:rho}
 \nabla\rho=\left(\frac{X-Y}{t\delta}-p\right)\rho .
\end{equation}
It has a version $\rho=\exp(\chi)\phi_n$ with $\chi$ globally Lipschitz.
In particular, almost everywhere,
\begin{equation}\label{eq:score}
 b=\nabla\log\rho=\frac{X-Y}{t\delta}-p .
\end{equation}
\end{lemma}

\begin{proof}
Fix a smooth compactly supported vector field $w$. For sufficiently
small $|u|$, $T_u(p)=p+uw(p)$ is a diffeomorphism. Pulling couplings
back by $T_u^{-1}$ writes $J_\kappa((T_u)_\#\nu)$ as the maximum over
$\Pi(\nu,\kappa)$ of the affine functions
\[
 \int p\cdot x\dd\pi+u\int w(p)\cdot x\dd\pi .
\]
The slopes are bounded and continuous in the weak topology on couplings.
As $u\to0$, every limit of maximizing couplings maximizes at zero by
uniform integrability of $R|p|$. Uniqueness at zero thus gives convergence
of the maximizing slopes. Bounding the difference quotient by the slopes
of the optimizers at zero and at $u$ proves that the derivative is
$\int w\cdot X\dd\nu$ for $\kappa=\lam$, and $\int w\cdot Y\dd\nu$ for
$\kappa=\mu$.

Change of variables gives the entropy increment
\[
 \int\left(\tfrac12|p+uw(p)|^2-\tfrac12|p|^2
              -\log\det(I+uDw(p))\right)\dd\nu(p).
\]
This calculation is valid even where the initial density vanishes.
Differentiating at zero, stationarity becomes
\[
 \int\big[(Y-X)\cdot w+t\delta(p\cdot w-\Div w)\big]\dd\nu=0,
\]
which is \eqref{eq:rho}.

To justify taking a logarithm, first divide by the smooth positive
$\phi_n$ and set $f=\rho/\phi_n$. Then $\nabla f=a f$ in distributions
with $a=(X-Y)/(t\delta)$, extended by zero where needed, and
$|a|\le K_\nu=2R/(t\delta)$. Convolve $f$ with nonnegative smooth compactly
supported approximate identities. Local integrability suffices, and the
resulting functions satisfy $|\nabla f_j|\le K_\nu f_j$. Integration along
segments gives
\[
 f_j(x)\le\exp(K_\nu|x-y|)f_j(y)
\]
and the reverse comparison with $x,y$ exchanged. Pass to Lebesgue points,
using one point with a finite positive value as a reference. The values
of $f$ there are positive and their logarithms are $K_\nu$-Lipschitz.
Extending from this dense set gives $\chi$. The local chain rule now
yields \eqref{eq:score}.
\end{proof}

\subsection{A quantitative representation and its limit}

The first variation gives a difference of maps, while the desired
identity involves a second derivative. A Taylor expansion followed
by \eqref{eq:ibp} supplies the second derivative. We record the error
before taking either parameter to zero.

\begin{proposition}\label{prop:finite}
With $L^2$ norms over $\nu$, we have
\begin{equation}\label{eq:uniform}
 \frac{\|Y-X\|_2}{t}\le\frac{H}{\sqrt{1-t}},\qquad
 \delta\|DX\|_2\le\delta\|b\|_2\le\frac{H}{\sqrt{1-t}}+\delta P_\nu.
\end{equation}
Define $B_{t,\delta}(x)=\E_\nu[\delta DX(p)\mid X(p)=x]$.
This field is positive semidefinite and its $L^2(\lam)$ norm is at most
$H/\sqrt{1-t}+\delta P_\nu$. For $F$ as in Theorem~\ref{thm:field}, let
$L_F=\sup_D|\nabla F|$ and $M_F=\sup_D\|D^2F\|_{\op}$. Then
\begin{equation}\label{eq:error}
 \left|\int hF\dd\lam-\int B_{t,\delta}:D^2F\dd\lam\right|
 \le L_F\delta P_\nu+\frac{M_F t H^2}{2(1-t)} .
\end{equation}
\end{proposition}

\begin{proof}
The second derivative of $(1+z)\log(1+z)$ on $[-t,t]$ is bounded
by $(1-t)^{-1}$. The linear term vanishes on integrating $z=th$,
so $2\KL(\mu\mid\lam)\le t^2 H^2/(1-t)$. Apply \eqref{eq:disp}
to $X,Y$, then \eqref{eq:energy} to $X$ using \eqref{eq:score}.
This gives \eqref{eq:uniform}. All translation limits in
Lemma~\ref{lem:deriv} are taken at fixed $t,\delta$.
Conditional expectation preserves positive semidefiniteness and
contracts the $L^2$ norm.

The segment from $X$ to $Y$ lies in $D$. By Taylor's formula,
\begin{align*}
 \int hF\dd\lam
  &=\int\frac{F(Y)-F(X)}{t}\dd\nu\\
  &=-\delta\int (b(p)+p)\cdot\nabla F(X(p))\dd\nu(p)+E_F,\\
 |E_F|&\le\frac{M_F}{2t}\int|Y-X|^2\dd\nu
          \le\frac{M_F t H^2}{2(1-t)} .
\end{align*}
By \eqref{eq:ibp} the term with $b$ equals
$\int B_{t,\delta}:D^2F\dd\lam$. The remaining linear term is bounded
in absolute value by $L_F\delta P_\nu$. This proves \eqref{eq:error}.
\end{proof}

\subsection{The sharp factor from the midpoint}

The two terms in \eqref{eq:midKL} measure different changes of the
transport. The displacement pays for the score in \eqref{eq:score}.
The change of Jacobian pays for the same score a second time. To see
the latter, we pair the relative change $D_*$ with the average
Jacobian. This avoids any pointwise bound on its inverse.

\begin{proof}[Proof of Theorem~\ref{thm:field} for smooth data]
Set $\delta=t^2$ and let $t\downarrow0$. By \eqref{eq:moment},
$\delta P_\nu=o(1)$. In the notation of \eqref{eq:midKL}, take
$\eta=\mu$ and $Z=(X+Y)/2$. Taylor expansion gives
\[
 \KL(\mu\mid\lam)=t^2H^2/2+O(t^3),\qquad
 \int h(Z)\dd\nu=tH^2/2+O(t^2).
\]
Indeed the midpoint value differs from the average endpoint value
by at most a constant times $|Y-X|^2$, whose integral is $O(t^2)$
by \eqref{eq:uniform}. Testing the entropy at the midpoint with
$th/2$ gives
\[
 \KL(Z_\#\nu\mid\lam)\ge
 \tfrac t2\int h(Z)\dd\nu-\log\int e^{th/2}\dd\lam
 \ge t^2H^2/8-O(t^3).
\]
It follows from \eqref{eq:midKL} that
\begin{equation}\label{eq:twocharges}
 \|(Y-X)/t\|_2^2+\|D_*/t\|_2^2\le H^2+O(t).
\end{equation}

Write $u_t=\delta\|b\|_2$, bounded by \eqref{eq:uniform}. The first
norm in \eqref{eq:twocharges} differs from $u_t$ by at most
$\delta P_\nu$. For the second, the target potential for $Y$ is
$V-\log(1+th)$ up to a constant. Its Hessian is bounded below by
$(1-O(t))I$ on $D$ by smoothness of $h$. Thus
Lemma~\ref{lem:deriv} applies with curvature $1$ for $X$ and
$1-O(t)$ for $Y$, giving $\delta\|J\|_2\le(1+O(t))u_t$.
Cyclicity of the trace cancels the two inverse square roots in
$J:D_*=\operatorname{tr}(DY-DX)$. Integration by parts for each map
as in \eqref{eq:ibp}, with $F(x)=|x|^2/2$, now gives
\[
 \begin{aligned}
 (1+O(t))u_t\|D_*/t\|_2
 &\ge \int (\delta J):(D_*/t)\dd\nu
   =\frac{\delta}{t}\int\operatorname{tr}(DY-DX)\dd\nu\\
 &=-\frac{\delta}{t}\int b\cdot(Y-X)\dd\nu
   =\delta^2\int b\cdot(b+p)\dd\nu
   \ge u_t(u_t-\delta P_\nu).
 \end{aligned}
\]
Consequently $\|D_*/t\|_2\ge u_t-o(1)$, also when $u_t=0$.
Equation~\eqref{eq:twocharges} yields $2u_t^2\le H^2+o(1)$.

By conditional Jensen and \eqref{eq:energy},
$\|B_{t,\delta}\|_{L^2(\lam)}\le u_t$. Although the source changes, the
fields belong to the fixed Hilbert space $L^2(\lam;\Sym_n)$.
A subsequence therefore converges weakly. The positive semidefinite cone
is norm closed by almost-everywhere subsequence convergence, and convex,
hence weakly closed. Weak lower semicontinuity gives the required norm.
For every admissible $F$, $D^2F$ is a fixed element of this space, so
\eqref{eq:error} gives the identities along the same subsequence for
all $F$. Scaling removes the bound on smooth $h$.
\end{proof}

\subsection{Preserving convex order under approximation}\label{sec:polarL2}

\begin{proof}[Completion of Theorem~\ref{thm:field}]
We smooth the signed measure, moving its support inward at the same
time. Let $U$ have a smooth density supported in a closed ball
inside the interior of $D$. For $0<\theta<1/2$, push $h\lam$ forward
under $x\mapsto(1-\theta)x+\theta U$ and average over $U$. The result
has bounded density $h_\theta$ relative to $\lam$, of class $C^2$
on a neighborhood of $D$. Indeed its Lebesgue
density is a convolution with a smooth bounded density, supported in
the interior of $D$. Dividing there by $Z_D^{-1}e^{-V}$ and
extending by zero gives the asserted regularity. Here and above
$C^2$ regularity suffices for the smooth data argument. For each fixed $U$
the change of variables is affine, so testing against any convex $G$
preserves \eqref{eq:polar}.

Moreover $h_\theta\to h$ in $L^2(\lam)$. To see this, extend the
Lebesgue density $f$ of $h\lam$ by zero. It belongs to $L^2(\R^n)$.
The density of the pushforward for a fixed $u$ is
\[
 (1-\theta)^{-n}f\big((\,\cdot-\theta u)/(1-\theta)\big).
\]
These operators have norms $(1-\theta)^{-n/2}$ on Lebesgue $L^2$.
They converge strongly to the identity, first on continuous functions
of compact support and then by density. Integrate over $u$ by dominated
convergence and use the lower bound on the reference density once more.
The fields for $h_\theta$ now have a weakly convergent subsequence as
$\theta\downarrow0$. The sign, norm bound and identities pass to the
limit as in the smooth case.
\end{proof}

We next remove the conditioning and determine the optimal constant.
For a reference density proportional to $e^{-V}$ on all of $\R^n$,
$V\in C^2$ and $D^2V\succeq I$, the same distance inequality holds for
$C^2$ functions $F$ in $L^2$ with square-integrable negative Hessian.
The infimum is over finite convex functions. Apply the
conditional inequality on balls of integer radius $j$, multiply by
the square root of their mass and choose approximants within $1/j$.
Their Lebesgue $L^2$ norms on each fixed ball are eventually bounded.
For clarity, Jensen on unit balls bounds their values from above on
any smaller fixed ball. For $x$ in that smaller ball, average
$G(x)\ge 2G(x+u)-G(x+2u)$ over $|u|\le1$, using the norm bound on
a ball enlarged by two. This gives a uniform lower bound as well.
The secant-slope inequalities on a further enlargement give local
equicontinuity. A diagonal subsequence converges locally uniformly to
a finite convex function, and Fatou's lemma gives the asserted bound.
For curvature $\kappa>0$ in either setting, changing variables to
$\sqrt\kappa\,x$ gives the factor $1/(\sqrt2\,\kappa)$.

Already for $\gamma$ on the line take $F(x)=-x^2/2$. For any
square-integrable convex $G$, its even part is nondecreasing in
$|x|$, so $\operatorname{Cov}(G(X),X^2)\ge0$ by symmetry and the
independent-copy covariance formula. The best convex approximant is
therefore the constant $\E F$, giving error $1/\sqrt2$ while the
negative Hessian has norm one. The same argument on $[-j,j]$ gives
errors tending to $1/\sqrt2$. This proves sharpness even for a
uniform bound over compact conditioning intervals.

\paragraph{Why the second moment matters.}
Section~1.1 of \cite{FPMN} defines $d_{\rm conv}^L$ as the infimum
of the Gaussian $L^2$ \emph{norm} of the error over convex
$L$-Lipschitz functions. Question~5 there writes $d_{\rm conv}$ without
the superscript. For the norm, even allowing all convex approximants,
no constant times the $L^p$ norm of negative curvature suffices for
$1\le p<2$. This fails already for smooth $1$-Lipschitz functions on
the line. Let $b$ be a nonnegative smooth bump supported in $(0,1)$,
positive on $[1/3,2/3]$, with $|b'|\le1$. Let
$f_R(x)=b(x-R)$ for $R>1$. For every convex $G$ and
$x\in[R+1/3,R+2/3]$, convexity at $x-1,x,x+1$ gives
\[
 2|f_R-G|(x)+|f_R-G|(x-1)+|f_R-G|(x+1)
 \ge 2\min_{[1/3,2/3]} b .
\]
Squaring and integrating in Lebesgue measure gives a fixed positive
lower bound on the squared error on $[R-1,R+2]$. Hence the Gaussian
$L^2$ error is at least $c\exp(-(R+2)^2/4)$, whereas
$\|(f_R'')_-\|_{L^p(\gamma)}\le C_b\exp(-R^2/(2p))$.
The ratio tends to infinity. This also applies when $G$ is required
to be $1$-Lipschitz. This calculation concerns the norm alone. Squaring the lower bound changes the exponential rate.

\section{Finding negative curvature at several precisions}\label{sec:detect}

At a typical point we can compare a smoothed prediction with its label.
If this comparison rarely fails on a far input, negative curvature must
account for the discrepancy. A large curvature signal may occur rarely,
but it takes fewer observations to detect. We balance those costs by
varying the precision with the threshold.

In the membership tests $X,Z,Z'$ denote independent standard Gaussian
vectors unless specified otherwise. We write $e$ for capped proximity
and use the following parameters throughout the general upper bounds.
\[
 \begin{gathered}
 e=\min(\eps,1/2),\qquad P=2^{16}/e,\qquad T=Pn,\quad L=\ceil{\log_2 T},\quad\Lambda=\ceil{\log_2 P},\\
 R=4\sqrt{n\Lambda},\quad D=\{x:|x|\le R\},\quad m=\frac1{P\sqrt{n\Lambda}},
 \quad W_0=\frac mP,\quad W=\frac m{\sqrt P}.
 \end{gathered}
\]
We use $W_0$ to bound smoothing errors in mean and $W$ as the curvature
threshold. Here $\Lambda=O(a)$ depends only on proximity.
We use $L$ for probabilities small enough to sum over every query.
The smaller $\Lambda$ suffices for the center radius and the shell
estimate, since $n\Lambda\ge L$. All rounded binary logarithms can
be found by comparisons to powers of two. We have $P\ge2^{17}$, $L\ge17$, $P\le2^{17}/\eps$ and $L=O(\ell)$.
By the exponential moment of $|X|^2/4$,
$\gamma(D^c)\le2^{n/2}\exp(-4n\Lambda)\le T^{-3}$.

\begin{table}[ht]
\centering\small
\caption{Parameters of the tests. RMS denotes root mean square in
Frobenius norm. The two-sided rules use shared bits ($C=\Lambda$)
or, only with adaptivity, raw bisection ($C=2$).}\label{tab:parameters}
\smallskip\renewcommand{\arraystretch}{1.22}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
Quantity & Two-sided & One-sided\\
\midrule
Ray cutoff $M$ & $CP\sqrt L$ & $512P\sqrt{L\Lambda}$\\
Scalar moment bound $V$ & $M$ & $16M\sqrt\Lambda$\\
Smoothing variance $s^2$ & $W_0/(CP\sqrt\Lambda)$ & $W_0/(32\sqrt\Lambda\,V)$\\
Mean Hessian bound $E_0$ & $\BM=2M/s^2$ & $\BV=2V/s^2$\\
Single matrix, RMS bound & $B=4nM/s^2$ & $B=4nV/s^2$\\
Paired RMS at variance $\le\beta V^2$ & $B_p=B\min\{1/2,4\sqrt\beta\}$ & $B_p=B\min\{1/2,4\sqrt\beta\}$\\
Pilot floor $\beta$ & $\max\{1/n^2,b_0\}$ & $\max\{1/n^2,s^2/\Lambda^2\}$\\
Value of $b_0$ & $s/\sqrt L$ or $s^2/L$ & ---\\
Bisected displacement & $z-c$ & $\sqrt n\,(z-c)/|z-c|$\\
Bisection depth & $\depthRaw$ (adaptive only) & $\depthHom$ after endpoint check\\
\midrule
\multicolumn{3}{@{}l}{The first $b_0$ is for shared bits. $\loss$ is the clipped loss and $\LL$ its integral.}\\
\multicolumn{3}{@{}l}{$\Poly$ is the hull of the first kept positives. $\cost(b,u)$ counts observations for a mean.}\\
\multicolumn{3}{@{}l}{$t_j,N_j$ denote curvature thresholds and center counts. $A$ counts certificate trials.}\\
\bottomrule
\end{tabular*}
\end{table}

\subsection{\texorpdfstring{T\kern0.04em wo}{Two} ways to be far}

For a measurable $g$ of at most linear growth and $0<s\le1$, put
$F(x)=\E g(x+sZ)$, $H(x)=D^2F(x)$, $h(x)=\|H(x)_-\|_{\Frob}$ and
$\HH^2=\int_D h^2\dd\gamma$. Gaussian differentiation yields
\begin{equation}\label{eq:hessian}
 D_Z=ZZ^\top-I_n,\qquad H(x)=s^{-2}\E[g(x+sZ)D_Z].
\end{equation}
Gaussian decay dominates all derivatives locally uniformly in $x$.
In an eigenbasis, minimizing the Frobenius distance to a positive
semidefinite matrix amounts to deleting the negative eigenvalues.
Thus $h$ is a distance and is $1$-Lipschitz in the matrix.

Write $[v]_0^1=\max(0,\min(1,v))$ and define
\[
 \loss(y,u)=\left[1+(2y-1)(u-1)/m\right]_0^1,\qquad
 \LL=\int_D\loss(\ind_S(x),F(x))\dd\gamma(x).
\]
If $S$ and $\{G\le1\}$ disagree at $x$, then either
$\loss(\ind_S(x),F(x))\ge1/2$ or $|G(x)-F(x)|\ge m/2$.
This includes a tie at a negative label. The loss is $1/m$-Lipschitz
in its second argument. Integrate the two exceptional-set bounds
over $D$, then take the infimum over all finite convex $G$.
Squaring \eqref{eq:distance} for the conditional law cancels the
normalizing mass on both sides, giving
\begin{equation}\label{eq:dichotomy}
 d_\gamma(S,\Cvx)\le T^{-3}+2\LL+2\HH^2/m^2 .
\end{equation}
Consequently, on an $e$-far input either $\LL>e/4$ or $\HH\ge W$,
since $T^{-3}+e/2+2/P<e$.

For the label comparison we need a shell estimate that works even for
irregular functions. If $g$ is finite, measurable, nonnegative and
homogeneous about $c\in D$, meaning $g(c+au)=a g(c+u)$ for $a>0$, then
\begin{equation}\label{eq:shell}
 \Pr(|g(X)-1|\le2m)\le96/P .
\end{equation}
Indeed $\{g\le a\}=c+a(\{g\le1\}-c)$. Change variables to the fixed
set $\{g\le1\}$ in its dilated Gaussian mass and differentiate
$a^n\phi_n(c+a(z-c))$. For $1/2\le a\le3/2$ a polynomial times a
decaying Gaussian dominates the derivative. Its absolute integral is at most
\[
 a^{-1}\E\big|n-|X|^2+c\cdot X\big|
       \le2(\sqrt{2n}+|c|).
\]
The sublevels at $1\pm4m$ thus give the bound
$16m(\sqrt{2n}+R)\le96/P$, including rays on which $g$ vanishes.

\subsection{Estimating the whole matrix}

At a fixed $x,c\in D$, suppose a scalar $U$ satisfies
$\E[U\mid Z]=g(x+sZ)$. We use either $0\le U\le M$ or
$0\le U\le M|x+sZ-c|/\sqrt n$, with the corresponding $V$ in
Table~\ref{tab:parameters}. Then
\[
 Y=UD_Z/s^2,\qquad \E Y=H(x),\qquad
 \big(\E\|Y\|_{\Frob}^2\big)^{1/2}\le B=4nV/s^2.
\]
Indeed $\|D_Z\|_{\Frob}\le |Z|^2+\sqrt n$ has $L^2$ norm at most $3n$.
After multiplication by $|Z|/\sqrt n$ the bound is $5n$ by
$\E|Z|^6=n(n+2)(n+4)$. In the second case
$|x-c|/\sqrt n\le8\sqrt\Lambda$.

One observation contributes to every entry, so we estimate the matrix
in a single batch. For any scalar, vector or matrix of root second
moment at most $b>0$ in its Euclidean norm, the estimator uses $256L+1$
independent blocks of $\ceil{256b^2/u^2}$ observations each for accuracy
$u>0$. Its sample count is
\[
 \cost(b,u)=(256L+1)\ceil{256b^2/u^2}.
\]
The estimate is the first block mean within $2u/3$ of a strict majority
of the means, counting itself, or zero if none qualifies. By the centered second
moment, a block misses radius $u/3$ about the true mean with probability
at most $9/256<1/16$. The chance that at least half miss is at most
$2^{256L+1}(1/16)^{(256L+1)/2}\le T^{-256}$. Otherwise a good block
qualifies, and any qualifying majority intersects the good blocks.
The output is then accurate to $u$. For scalar data the median of the
block means has the same guarantee.

\subsection{Thresholds, flags and retained directions}\label{sec:flags}

Let $E_0\ge W$ bound $h$ on $D$ and let $b\ge E_0$ bound the root
second moment of a matrix observation. Initially both may be $B$.
Set $l_*=\Lambda$ for the non-adaptive test and $l_*=1$ for
the adaptive tests. This pays for the number of anchors, independently
of the number of scales. Draw independent Gaussian centers at each scale, with
\begin{equation}\label{eq:levels}
 k(E_0)=\ceil{\log_2(2E_0/W)},\quad
 t_j=2^jW/2,\quad N_j=\ceil{512l_*(t_j/W)^2},\quad 0\le j\le k(E_0).
\end{equation}
The tester skips centers outside $D$. At each remaining center it estimates $H(x)$ to $t_j/8$ by
the mean routine. It records an orthonormal basis $(v_i)$ in which
the off-diagonal part has Frobenius norm at most $t_j/8$, together
with the diagonal. A flag is raised if the vector $\mathbf w$ of
negative parts of the diagonal entries satisfies $|\mathbf w|\ge t_j/2$.

One implementation rotates a principal two-by-two block of largest
off-diagonal magnitude to diagonal form. The squared off-diagonal norm
decreases by twice the squared pivot, at least a fraction $2/(n(n-1))$
of the current value for $n\ge2$. Stop at the desired tolerance.
Diagonal matrices, including the scalar case, require no rotations.
A fixed tie rule and the quadratic formula suffice.

On successful estimation the retained approximation is within $t_j/4$
of $H(x)$. Thus $h(x)\ge t_j$ forces a flag. Conversely a flag implies
$h(x)\ge t_j/4$. In fact, if $\mathbf w'_i=(-v_i^\top H(x)v_i)_+$, then
$|\mathbf w-\mathbf w'|\le t_j/4$ by contraction under taking diagonals and clipping.
Some retained direction therefore satisfies $v_i^\top H(x)v_i\le
-t_j/(4\sqrt n)$. It need not be the most negative estimated direction.

\subsection{A joint miss probability}

Set $k=k(E_0)$, $N(E_0)=\sum_{j=0}^kN_j$ and
$p_j=\Pr(X\in D,\ h(X)\ge t_j)$. Since $t_k\ge E_0$, using the
largest threshold reached at each point gives
$\HH^2\le W^2/4+4\sum_{j=0}^k t_j^2p_j$. When $\HH\ge W$ the chance
that every list misses its threshold is at most
\begin{equation}\label{eq:miss}
 \prod_{j=0}^k(1-p_j)^{N_j}
 \le\exp\left(-512l_*\sum_{j=0}^k t_j^2p_j/W^2\right)
 \le\exp(-96l_*).
\end{equation}
In the opposite direction a flag with accurate estimates requires
$h\ge W/8$, so the chance of any such flag is at most
$64N(E_0)\HH^2/W^2$. Both bounds apply to the original draws before
conditioning on estimation success.

The number of matrix observations is bounded by
\begin{equation}\label{eq:searchcost}
 Q(E_0,b)=\sum_{j=0}^kN_j\cost(b,t_j/8)
          \le 2^{32}Ll_*(k+1)(b/W)^2 .
\end{equation}
Indeed $t_k<2E_0\le2b$, $N_j\le516l_*(t_j/W)^2$ and the inner ceiling
is at most $(2^{14}+4)b^2/t_j^2$. Also $\sum_jt_j^2<16E_0^2/3$, so
$N(E_0)\le3000l_*(E_0/W)^2$. The larger lists use fewer observations
per center. We write $Q(B)=Q(B,B)$ and $N=N(B)$ for the unpaired search.

\section{Random anchors and a bounded ray statistic}\label{sec:bounded}

We first give a non-adaptive two-sided test with a quartic dependence
on $n$ up to logarithms. This isolates the choice of smoothing variance
from the pairing argument of Section~\ref{sec:paired}. Throughout this
section $M=V=CP\sqrt L$, $C\in\{\Lambda,2\}$, $s^2=W_0/(CP\sqrt\Lambda)$ and $B=4nM/s^2$.

\subsection{Gaussian estimates}\label{sec:gausstail}

If $Y$ has the Gaussian law conditioned on an event of probability $q>0$
and $b=\E Y$, then $|b|\le\sqrt{2\log(1/q)}$. Apply Jensen to the
exponential in the mean direction and minimize the bound
$\log(1/q)/a+a/2$ over $a>0$. Every unit projection has density at most
$1/q$, so the interval of radius $q/4$ about its mean has probability
at most $1/2$. Hence for each unit $v$,
\begin{equation}\label{eq:support}
 \E(v\cdot(Y-b))_+=\tfrac12\E|v\cdot(Y-b)|\ge q/16.
\end{equation}

We also use a rotation argument for a $K$-Lipschitz function $f$,
$K>0$. Either one-sided deviation of size $u>0$ from $\E f(X)$ has
probability at most $\exp(-u^2/(8K^2))$. For smooth $f$, Jensen bounds
the centered exponential moment by $\E\exp(a(f(X)-f(Z)))$. Integrate
the derivative of $f(Z\cos t+X\sin t)$ from $0$ to $\pi/2$.
Jensen on this interval bounds the moment by the average exponential
moment of $a\pi/2$ times that derivative. The velocity is a standard
Gaussian independent of the position, so the bound is
$\exp(a^2\pi^2 K^2/8)$. Chernoff's inequality gives the stated weaker
bound. Smooth approximation preserves the Lipschitz constant and
converges uniformly, giving the general case.

\subsection{A single bit and its convex reference}

For a retained anchor $c\in D$, set
\begin{equation}\label{eq:bit}
 g(z)=\int_0^M\left[1-\ind_S\left(c+\frac{z-c}{a}\right)\right]\dd a,
 \qquad U(z)=M\left[1-\ind_S\left(c+\frac{z-c}{a}\right)\right],
\end{equation}
where the observation on the right uses an independent uniform
$a\in(0,M)$. With $z=x+sZ$ this gives the scalar observation of
Section~\ref{sec:detect}. A Borel representative of $S$ defines
the integral. For fixed $c$ and $a>0$ the affine map of $z$ is
nonsingular. The smoothed function is therefore independent of the
representative, and all these queries and the direct Gaussian labels
avoid any fixed null modification almost surely.

Suppose $S$ is convex with mass $q\ge e/4$. Its closure $K$ changes only
a null boundary. Let $b$ be the conditional mean on $K$. By
\eqref{eq:support} and separation by halfspaces,
\[
 b+(1024/P)\ball\subset K,\qquad |b|\le\sqrt{2\Lambda},
\]
where $\ball$ is the closed unit ball. Write
$p_b(u)=\inf\{a>0:u\in a(K-b)\}$ for the gauge on vectors.
It is finite, nonnegative and positively homogeneous. If
$u_i\in a_i(K-b)$ for $a_i>0$, then $u_1+u_2\in(a_1+a_2)(K-b)$.
Taking infima proves subadditivity. The ball gives
$p_b(u)\le P|u|/1024$, hence the same Lipschitz constant $P/1024$.
No boundedness of $K$ is needed.

Write $M_0=P\sqrt L$. On $X\in K$ we have
$p_b(X)\le1+P|b|/1024$. Apply the lower deviation bound to this
event of probability $q\ge1/P$ to obtain
\[
 \E p_b(X)\le1+(\sqrt{2\Lambda}+\sqrt{8\Lambda})P/1024\le P\sqrt\Lambda/128\le M_0/128 .
\]
The upper deviation bound with gap $15M_0/128$ gives
\begin{equation}\label{eq:gaugetail}
 \Pr(p_b(X)>M_0/8)\le\exp(-1800L)\le T^{-1000}.
\end{equation}

Call $c\in D$ good if $(K-b)/C\subset K-c$ and
$p_b(-c)\le M_0/8$. The key tradeoff is that allowing a factor $C$
in the gauge permits moving only a fraction $1/C$ of the way from
a sample to the unknown mean.

\paragraph{Anchors fixed before the labels.}
With $C=\Lambda$, the anchor is $c=(1-1/C)X$. We discard $c\notin D$.
For comparison let $w$ be standard Gaussian and consider
$c'=(1-1/C)w+b/C$. Require $w\in K\cap D$, $p_b(-w)\le M_0/8$,
and $b\cdot w\le |b|\sqrt{2\Lambda}$. The last exception has
probability at most $\exp(-\Lambda)\le1/P$ if $b\ne0$, and
the other restrictions cost at most $T^{-3}+T^{-1000}$ beyond
requiring $w\in K$. Their intersection has mass at least $q/2$.
There $c'$ is good by convexity, subadditivity and
$p_b(-b)\le P|b|/1024$. Indeed $|b|\le\sqrt{2\Lambda}$.
With $v=b/(C-1)$ we have $c'=(1-1/C)(w+v)$. On this event
\[
 \frac{\phi_n(w+v)}{\phi_n(w)}
 \ge \exp\left(-\frac{2\Lambda}{C-1}
               -\frac{\Lambda}{(C-1)^2}\right)\ge\exp(-3).
\]
Changing variables to $w+v$ shows that the actual draw satisfies
\begin{equation}\label{eq:goodanchor}
 \Pr(c\text{ good})\ge q\exp(-3)/2\ge 1/P .
\end{equation}

\paragraph{An anchor chosen after observing labels.}
Here $C=2$. Put $q_c=e/4$, $K_c=\ceil{nP^2/q_c}$ and
$H_c=\ceil{4K_c/q_c}$. Among $H_c$ independent Gaussian queries,
the first $K_c$ positives determine the anchor by their mean. The tester
discards the anchor if there are too few positives or the mean lies
outside $D$. For $q\ge q_c$, the count fails with probability at most
$\exp(-K_c)$ by the multiplicative Chernoff bound. On an infinite
extension of the list, the mean of the first $K_c$ positives has
expected squared distance from $b$ at most $n/(qK_c)\le P^{-2}$.
Except with additional probability $2^{-14}$, $|c-b|\le128/P$.
Then $c\in D$, $2c-b\in K$ and $p_b(-c)\le P|c|/1024\le M_0/8$.
Taking midpoints of $2c-b$ and points of $K$ proves goodness.

For either construction at a good anchor let $p^c$ be the gauge of
$K-c$ on vectors and put $p(z)=p^c(z-c)$. Then $p^c\le C p_b$.
The admissible scales form an upper interval. Closedness gives
$K=\{p\le1\}$ and the integral in \eqref{eq:bit} for $K$ equals
$\min(p(z),M)$, also on rays of gauge zero.

Set $\sigma=\sqrt{1+s^2}\le2$ and $r_M(z)=(p(z)-M)_+$. Since
$p(\sigma X)\le C(\sigma p_b(X)+p_b(-c))$, the probability of clipping
is at most $T^{-1000}$. Also
$\|p(\sigma X)\|_4\le(CP/1024)(2(n(n+2))^{1/4}+R)\le T^3$.
Cauchy--Schwarz gives
\begin{equation}\label{eq:clip}
 \E r_M(\sigma X)^2\le T^6 T^{-500}=T^{-494}.
\end{equation}

\subsection{Smoothing in the mean}

The unclipped smoothing $F_*(x)=\E p(x+sZ)$ is convex and satisfies
$F_*\ge p$ by Jensen. This sign allows us to place the absolute value
outside the average over the perturbation. Since $X+sZ$ has law
$\sigma X$, subadditivity on vectors gives
\begin{equation}\label{eq:smoothing}
 \int |F_*-p|\dd\gamma
 =\E[p(\sigma X)-p(X)]
 \le(\sigma-1)\E p^c(X)\le s^2 CP\sqrt\Lambda=W_0 .
\end{equation}
Here $p^c(X)\le C p_b(X)$. A bound on the absolute increment before
averaging would typically cost order $s$.

By \eqref{eq:clip}, $\int |F-p|\dd\gamma\le W_0+T^{-247}\le2W_0$.
The shell estimate \eqref{eq:shell} for $p$ gives
$\LL\le96/P+2W_0/m=98/P<e/32$. The Hessian of $F_*$ is positive
semidefinite. Apply conditional Cauchy--Schwarz in \eqref{eq:hessian}
and use $\E\|D_Z\|_{\Frob}^2=n^2+n$ to obtain
\begin{equation}\label{eq:smallcurv}
 \HH^2\le\int\|D^2(F-F_*)\|_{\Frob}^2\dd\gamma
 \le(n^2+n)s^{-4}\E r_M(\sigma X)^2\le T^{-470}.
\end{equation}
Here $s^{-4}=C^2P^6n\Lambda^2$, while $W_0^{-1}\le T^3$ and $M\le T^3$.
Clipping can introduce negative curvature even on a convex input.

\subsection{The unpaired test and its error budget}\label{sec:unpaired}

The mass estimate uses Gaussian labels with $(b,u)=(1,e/8)$.
There are $J=\ceil{10P}$ independent anchors with $C=\Lambda$.
Each retained anchor gets the search \eqref{eq:levels} with $E_0=b=B$
and a separate loss estimate. All batches are independent given the
anchors.

The outer loss estimate uses block sizes for $(1,e/32)$ on Gaussian
centers $x$. A center contributes zero outside $D$ and
$\loss(\ind_S(x),\widehat F(x))$ inside, where the label is queried
and the inner mean of \eqref{eq:bit} uses $(M,me/64)$. Taking the median
of the outer block means makes the estimate stable under simultaneous
perturbations of their values. On the ideal list with true $F$ the median error is
at most $e/32$ except with probability $T^{-256}$. Accurate inner means
change every block mean and therefore its median by at most $e/64$.
The total error is less than $e/16$.

Accept if the mass estimate is at most $e/2$ or if some retained anchor
has estimated loss at most $e/8$ and no flag. Reject otherwise. All
locations can be chosen before any answers arrive. Write
$Q_{\rm loss}=\cost(1,e/32)(1+\cost(M,me/64))$. A deterministic call
bound is
\begin{equation}\label{eq:quartic}
 \cost(1,e/8)+J\big[Q(B)+Q_{\rm loss}\big].
\end{equation}

For explicit error accounting,
$B/W=4n^2P^{11/2}C^2L^{1/2}\Lambda^{3/2}\le T^{10}$, $k(B)+1\le12L$, $N\le T^{23}$,
$Q(B)\le T^{27}$ and $J\le T^2$. Substitution using $L\le T$ bounds
\eqref{eq:quartic} by $T^{40}$, also a bound on the number of mean
routines and medians. Condition first on anchors and then, where needed,
on centers. The probability of any estimation error beyond tolerance
is at most $T^{-216}$.

On convex inputs of mass below $e/4$, the mass test suffices. Otherwise
\eqref{eq:goodanchor} bounds the probability of no good anchor by
$\exp(-10)$. For the first good anchor, determined by the anchors alone,
the loss passes and, on estimation success, a flag requires a center
with $h\ge W/8$. By \eqref{eq:smallcurv} this costs at most
$64NT^{-470}/W^2$. On a far input $\gamma(S)\ge\eps$ by comparison with
the empty set. A passing loss estimate on estimation success requires
$\LL<e/4$, hence $\HH\ge W$. Conditional only on the anchors, apply
\eqref{eq:miss} to all anchors with this population loss, at total cost
$J\exp(-96\Lambda)\le 11P^{-95}$. This avoids selecting centers on their empirical performance.
Both error sums are below $1/100$.

Finally \eqref{eq:searchcost} gives
$Q(B)=O(n^4P^{11}L^3\Lambda^8)$ and
$Q_{\rm loss}=O(nP^8L^3\Lambda^3)$. Thus \eqref{eq:quartic} is
$O(n^4P^{12}L^3\Lambda^8)$.

\section{\texorpdfstring{F\kern0.04em rom}{From} a numerical gap to queried points}\label{sec:radial}

A statistical flag cannot by itself justify one-sided rejection. Even
perfect knowledge of the clipped gauge can be misleading. For the
convex interval $[-1,1]$ with anchor zero, smoothing $\min(|z|,M)$ by
a Gaussian of variance $s^2$ gives second derivative
$2\varphi_s(M)-\varphi_s(0)-\varphi_s(2M)$ at $M$, where here $\varphi_s$ is the
density of $N(0,s^2)$. This follows from the three slope jumps and is
negative for large $M/s$. We therefore use curvature only to choose
where to look for a violation.

For now $c$ is a queried positive with $|c|\le3\sqrt\Lambda$.
We analyze the search on a Borel representative of the input.
For each potential trial, including those skipped or never reached,
we assign an independent list of random draws in advance. A trial
shares the prescribed variables within each pair or triple. Its
center, basis or direction may depend on earlier draws. The ideal
search uses the midpoint answers even on a ray whose initial endpoint
would stop the actual search. Both searches read the same lists up
to that stop. Section~\ref{sec:measurable} justifies this comparison
for completed-measurable inputs with the sampled anchor.
The parameters for one-sided testing are
\begin{equation}\label{eq:hompar}
 \begin{aligned}
 M&=512P\sqrt{L\Lambda}, & V&=16M\sqrt\Lambda, & s^2&=\frac{W_0}{32\sqrt\Lambda\,V},\\
 B&=4nV/s^2, & d&=\frac{s^2W}{16\sqrt n}, &
 \depthHom&=\ceil{\log_2\frac{64M\sqrt\Lambda}{d}} .
 \end{aligned}
\end{equation}

\subsection{Homogeneous bisection and the endpoint invariant}\label{sec:bracket}

For $z\ne c$ let $u=(z-c)/|z-c|$. Starting from $[0,M]$, bisect
$\depthHom$ times, querying $c+\sqrt n\,u/a$ at the midpoint $a$. Move the
upper end on a positive answer and the lower end on a negative answer.
Multiply the final lower and upper ends by $|z-c|/\sqrt n$ to get
$g(z)$ and $g^+(z)$, respectively. Set both to zero at $c$.
This defines two \emph{ideal} functions using just the midpoint answers.
Even if the labels reverse along the ray, each direction uses the same
decision tree at every distance, so both functions are homogeneous about
$c$. They satisfy
\begin{equation}\label{eq:bracket}
 \begin{gathered}
 0\le g(z)\le g^+(z)\le M|z-c|/\sqrt n,\\
 g^+(z)-g(z)\le\delta |z-c|/\sqrt n,\qquad
 \delta=M2^{-\depthHom}\le d/(64\sqrt\Lambda).
 \end{gathered}
\end{equation}

On every evaluation at $z\ne c$ the tester first queries
$c+\sqrt n\,u/M$. A negative answer interrupts the \emph{entire} search
and invokes the recovery procedure of Section~\ref{sec:stop} once.
Otherwise the upper endpoint always names a positive, and the lower
endpoint names a negative whenever it is nonzero. The tester stores
their query indices.
For $g(z)>0$, the point $p^-(z)=c+(z-c)/g(z)$ is a recorded negative.
For $z\ne c$ the point $p^+(z)=c+(z-c)/g^+(z)$ is a recorded positive,
even if no midpoint was positive. At $c$ no radial query is needed.

The endpoint indices convert strict inequalities into certificates.
If $\ind_S(x)=1$ and $g(x)>1$, the negative $p^-(x)$ is a mixture of
$x$ with weight $1/g(x)$ and $c$ with the balance. If $\ind_S(x)=0$
and $g^+(x)<1$, then $x$ is a mixture of $p^+(x)$ with weight $g^+(x)$
and $c$ with the balance. In this case $x\ne c$.

More generally let $y=\sum_i\theta_i z_i$ for nonnegative weights of
sum one. The strict gap
\begin{equation}\label{eq:gap}
 g(y)>\sum_i\theta_i g^+(z_i)
\end{equation}
forces $g(y)>0$. Give $p^+(z_i)$ weight $\theta_i g^+(z_i)/g(y)$,
omitting terms with $z_i=c$, and put the remaining weight on $c$.
The displacement from $c$ is $(y-c)/g(y)$, so the resulting point
is the negative $p^-(y)$. This uses only finite query answers.

\subsection{Three experiments}

The preliminary search has three independent batches, with
$A=\ceil{16(V/d)^{4/3}}$ computed by comparing integer cubes with
$16^3(V/d)^4$. In the first batch the tester draws $A$ Gaussian points
$X$ and tests the two label inequalities at each $X\in D$ using its
queried label. In the second it tests \eqref{eq:gap} on $A$ independent
pairs $X,Z$ with $y=X$, $z_\pm=X\pm sZ$ and weights $1/2$.
Of the first two batches, only the label batch skips $X\notin D$.

The third batch searches for a direction by Section~\ref{sec:flags}
with $U=g(x+sZ)$ and $E_0=b=B$. The first flag triggers $A$ fresh
segment trials in each of the $n$ retained basis directions. The search
stops on a certificate and accepts on exhaustion. The final tester
replaces this third batch by paired estimates and, in the matrix
branch, samples just $32$ directions with replacement.

Let $\phi$ be the one-dimensional standard Gaussian density. Since
$(t\phi(t))'=(1-t^2)\phi(t)$,
\[
 q_0=\int(1-t^2)_+\phi(t)\dd t=\int(t^2-1)_+\phi(t)\dd t
     =2\phi(1)\in(1/3,1/2).
\]
For center $x$ and unit vector $v$, draw independent $I_0,O_0$ with
respective densities $(1-t^2)_+\phi(t)/q_0$ and
$(t^2-1)_+\phi(t)/q_0$. Independently draw a standard Gaussian
$Z_\perp$ on $v^\perp$, zero in dimension one. Test \eqref{eq:gap} with
\begin{equation}\label{eq:segment}
 \begin{aligned}
 y&=x+s(Z_\perp+I_0v), & z_\pm&=x+s(Z_\perp\pm |O_0|v),\\
 \theta_\pm&=(1\pm I_0/|O_0|)/2, & y&=\theta_+z_++\theta_-z_- .
 \end{aligned}
\end{equation}
Here $|I_0|<1<|O_0|$ almost surely. One can sample the inner law by
accepting a standard normal $t$ with probability $(1-t^2)_+$. For the
outer law use a random sign times the norm of a standard three-dimensional
Gaussian, accepting $t$ with probability $(1-1/t^2)_+$, zero at zero.
These continuous draws cost no membership queries.

\subsection{The signed segment identity}\label{sec:segment}

For fixed $x,v$, let $D_0=g(y)-\sum_\pm\theta_\pm g(z_\pm)$.
Given $Z_\perp,|O_0|$, each outer weight has mean $1/2$. The two
outer terms together thus integrate against the symmetric outer law.
The signed density in direction $v$ is $(1-t^2)\phi(t)/q_0$. By
\eqref{eq:hessian},
\begin{equation}\label{eq:segmentid}
 \E D_0=-\frac{s^2}{q_0}v^\top H(x)v .
\end{equation}
Sharing the perpendicular draw keeps the three points on one segment.

If $\HH\ge W$, then except with probability $\exp(-96)+NT^{-256}$,
\eqref{eq:miss} and accurate estimates give a flag and a retained
direction with $v^\top H(x)v\le-W/(8\sqrt n)$. Conditional on the
search up to the choice of basis, this direction gives $\E D_0\ge2d$.
More generally, whenever this last inequality holds, replacing the
outer values by $g^+$ costs at most $2\delta(8\sqrt\Lambda+3)\le d/2$
in expectation. Indeed $|x-c|\le2R$ and $\E O_0^2\le3/q_0\le9$,
so the root mean square norm of $Z_\perp\pm|O_0|v$ is at most
$3\sqrt n$. Also $\|g(y)\|_4\le V$
by \eqref{eq:bracket}, since $|I_0|\le1$ and
$\||Z_\perp|\|_4\le 2\sqrt n$. The positive part of the corrected
gap has mean at least $d$ and is bounded by $g(y)$. H\"older on
its support gives
\begin{equation}\label{eq:segmentprob}
 \Pr\left(g(y)>\sum_\pm\theta_\pm g^+(z_\pm)\right)\ge (d/V)^{4/3}.
\end{equation}
The $A$ trials on that direction miss with probability at most
$\exp(-16)$.

\subsection{When the labels carry the signal}\label{sec:drift}

The remaining case uses a signed mean estimate valid for every ideal
tree. With $F(x)=\E g(x+sZ)$,
\begin{equation}\label{eq:drift}
 \left|\E(F(X)-g(X))\right|\le W_0.
\end{equation}
Indeed $\|g(X)\|_2\le V$ by \eqref{eq:bracket}. For
$\sigma=\sqrt{1+s^2}$ and $b'=(1-1/\sigma)c$, we have
$\sigma X=c+\sigma(X+b'-c)$, so homogeneity about $c$ gives
$g(\sigma X)=\sigma g(X+b')$. The shifted likelihood ratio minus
one has $L^2(\gamma)$ norm $(\exp(|b'|^2)-1)^{1/2}\le2|b'|$, since
$|b'|\le s^2|c|\le1$. The left side of \eqref{eq:drift} is at most
$(\sigma-1)V+2\sigma|b'|V\le s^2(1+4|c|)V\le W_0$.

Suppose $S$ is $e$-far and $\HH<W$. By \eqref{eq:dichotomy} and
\eqref{eq:shell}, a subset of $D$ of mass at least $e/4-96/P>e/8$
has positive loss at $F(X)$ and $|g(X)-1|>2m$. There the label
disagrees with $\{g\le1\}$ or $|F-g|>m$. In the former case a label
inequality holds since $g^+-g\le8\sqrt\Lambda\,\delta<m$ on $D$. If label
success has mass at least $e/16$, the miss probability is at most
$\exp(-16)$ since $(d/V)^{4/3}\le d/V\le e/16$.

Otherwise $\E|F(X)-g(X)|\ge me/16=4096W_0$. Equation~\eqref{eq:drift}
then gives $\E(g(X)-F(X))_+\ge(4096W_0-W_0)/2$. Conditional Jensen gives the same lower bound for
\[
 \E\big(g(X)-(g(X+sZ)+g(X-sZ))/2\big)_+ .
\]
Replacing both outer values by upper scales costs at most
$\delta(2+3\sqrt\Lambda)\le W_0$ in expectation. Here $d\le W_0$
since $s^2\sqrt P\le1$. The corrected positive part
has expectation at least $W_0\ge d$ and fourth moment at most $V^4$
by comparison with $g(X)$ in \eqref{eq:bracket}. Thus each midpoint
trial succeeds with probability at least $(d/V)^{4/3}$.

In either curvature regime, for any fixed eligible anchor on a far
input, the probability that the ideal search misses all its numerical
inequalities is at most
\begin{equation}\label{eq:idealmiss}
 \exp(-96)+NT^{-256}+\exp(-16).
\end{equation}
It remains to justify a certificate when the actual run encounters a
negative initial endpoint before it can use such an inequality.

\section{The anchor hull and negative initial endpoints}\label{sec:end}

There are two reasons to keep the points used to choose $c$. Their
hull certifies a negative answer at their mean. More importantly, a
small ball in that hull can absorb a displacement when a ray endpoint
has the wrong label. In high dimension the endpoint may lie beyond
this ball. We then draw an additional sample biased toward the
argument of the ray.

\subsection{A ball in the sampled hull}\label{sec:anchorball}

Set
\[
 r=128/P,\qquad K_0=\ceil{512(R/r)^2nL},\qquad H_0=\ceil{8K_0/e}.
\]
From $H_0$ independent standard Gaussian queries the tester retains
the first $K_0$ positives in $D$, accepting if there are too few.
Their hull is $\Poly$ and their mean is $c$. The tester accepts if
$|c|>3\sqrt\Lambda$ and otherwise queries $c$. A negative answer gives
an equal-weight certificate. A positive answer starts the search.

Suppose only that $\gamma(S)\ge e$. Except with probability
$\exp(-K_0)+T^{-40}$, the list is long enough and
\begin{equation}\label{eq:ball}
 |c|\le3\sqrt\Lambda,\qquad c+4r\ball\subset\Poly.
\end{equation}
Indeed $q=\gamma(S\cap D)\ge e/2$, so the expected count is at least
$4K_0$ and the multiplicative Chernoff bound gives the first error.
Continue the list indefinitely to analyze the first $K_0$ successes
as independent copies of $Y\sim\gamma(\cdot\mid S\cap D)$. With
$b=\E Y$ we have $|b|\le\sqrt{2\Lambda}$ and, by \eqref{eq:support},
$\E(v\cdot(Y-b))_+\ge q/16\ge16r$ in every unit direction.

A packing by disjoint balls of radius $r/(8R)$ gives an $r/(4R)$-net
of the sphere of size at most $(1+8R/r)^n$. In each net direction we
need the empirical means of $v\cdot(Y-b)$ and $(v\cdot(Y-b))_+$ to be
within $r$ of their expectations. Both ranges have length at most $4R$,
so Hoeffding's inequality bounds the failure probability by
\[
 4(1+8R/r)^n\exp(-K_0r^2/(8R^2))\le T^{-40},
\]
using $1+8R/r\le T^2$. Moving to any unit direction changes each
empirical mean by at most $r/2$. Thus $|c-b|\le3r/2$. In every
direction some kept $y$ satisfies $v\cdot(y-b)\ge16r-3r/2$, whence
$v\cdot(y-c)\ge13r$. Separation proves \eqref{eq:ball}. Neither the
net nor the ball inclusion needs to be computed.

\subsection{Stopping at the first negative endpoint}\label{sec:stop}

When a radial evaluation at $z\ne c$ first gives a negative initial label
at
\begin{equation}\label{eq:w}
 w=c+\frac{\sqrt n}{M}\frac{z-c}{|z-c|},
\end{equation}
the search ends. For $n\le2^{16}L$ the tester attempts to represent
$w$ in the original hull. For larger $n$ let $\lambda$ denote the
scale of the \emph{argument} $z$. It is $1$ for
the label arguments and the unperturbed midpoint centers, and
$\sigma=\sqrt{1+s^2}$ for every other argument. Set
\[
 \rho=\frac1{1024\sqrt L},\quad\tau=\sqrt{1-\rho^2},\quad
 q_*=\frac{e^2}8,\quad K_1=\ceil{2^{13}n/q_*},\quad H_1=\ceil{4K_1/q_*}.
\]
The required weight is $\alpha=\lambda\sqrt n/(M\rho|z-c|)$.
If $\alpha\ge1$ the tester accepts. Otherwise it queries $H_1$ fresh
independent points with law $Y_z=\rho z/\lambda+\tau G$, $G\sim\gamma$,
and accepts if fewer than $K_1$ are positive. With $\bar y$ the mean
of the first $K_1$ positives, giving weight $\alpha$ to $\bar y$
leaves $(w-\alpha\bar y)/(1-\alpha)$ to represent in the original hull.
In either regime rejection requires a verified representation of $w$.
Failure ends the test with acceptance.

\subsection{Exact recovery inside the anchor hull}\label{sec:recovery}
We need only represent points $c+h$ with $|h|\le r$ when
\eqref{eq:ball} holds. The extra radius allows a simple construction.
Approximate $c+2h$ by convex averaging, then correct the residual by
a small change to the uniform weights on the kept points $y_i$.
This gives exact equality even with arbitrarily small label margins.

The routine fails for $|h|>r$ or singular empirical covariance
$G=K_0^{-1}\sum_i(y_i-c)(y_i-c)^\top$. On \eqref{eq:ball},
$G\succeq(r^2/K_0)I$, since each unit direction has some centered
projection at least $4r$. Starting at $p=c$, the routine maintains
convex weights for $p$. While the residual $u=c+2h-p$ has norm greater
than $r^2/(2K_0R)$, a maximizer $y_i$ of $u\cdot y_i$ gives the update
$p\gets(1-\theta)p+\theta y_i$. Here $\theta=2^{-j}$ for the least
integer $j\ge0$ with $2^{-j}\le r|u|/(4R^2)$. The limit is
\[
 J_h=\ceil{16(R/r)^2\ceil{\log_2(4K_0R/r)}}
\]
steps, with failure if the target precision was missed. Even off
the good event $|u|\le2R+2r$ makes each step a convex combination.
The stopping threshold lets us choose $\theta$ by
$O(\log(2K_0R/r))$ halvings from one.

On the good event $u\cdot(y_i-p)\ge r|u|$, by testing the support
function at $c+2h+ru/|u|$. The new squared residual is at most
\[
 |u|^2-2\theta r|u|+4R^2\theta^2
 \le |u|^2-\theta r|u|\le\big(1-r^2/(8R^2)\big)|u|^2.
\]
Starting at $|u|\le2r$ gives $|u|\le r^2/(2K_0R)$ by the cap.
The weights
\[
 w_i=K_0^{-1}\big(1+(y_i-c)^\top G^{-1}u\big)
\]
are nonnegative since
$|(y_i-c)^\top G^{-1}u|\le 2R(K_0/r^2)r^2/(2K_0R)=1$.
Centering shows that they sum to one and give the point $c+u$.
Averaging this representation with that of $p$ gives $c+h$ exactly.

Recovery starts with the mixture from the current trial and its
retained query indices. The tester checks the labels, nonnegativity,
sum of weights and point identity, accepting on any failure. If the
positive support exceeds $n+1$, an affine dependence lets us move the
weights until one first vanishes. We repeat on the surviving indices
and verify the compressed certificate again. The hull
routine uses $O(J_h K_0 n+K_0 n^2+n^3)$ real operations before
compression. Each elimination takes polynomial time by Gaussian
elimination, and there are at most $K_0+K_1+3$ of them. All these
bounds are polynomial in $n,1/\eps$. In the other certificate checks
the coefficients are explicit or use this same routine on a point of
$c+r\ball$. There are no further oracle calls for recovery.

Fix an initial batch satisfying \eqref{eq:ball} with a positive mean
$c$. At the first interruption we condition on the history up to the
negative endpoint, before drawing any biased sample. For $n\le2^{16}L$
the displacement $\sqrt n/M\le r$, so the first hull suffices. For
larger $n$, call $z$ regular at scale $\lambda$ if
\begin{equation}\label{eq:regular}
 |z-c|\ge\sqrt n/2,\qquad q(z/\lambda)\ge q_*,\qquad
 q(u)=\Pr(\rho u+\tau G\in S).
\end{equation}
At such $z$, the conditional mean $b_z$ of $Y_z$ given a positive
answer satisfies $|b_z-\rho z/\lambda|\le2\sqrt\Lambda$ by the conditional
Gaussian bound, since $\log(1/q_*)\le2\Lambda$. The count fails with probability at most $\exp(-K_1)$.
On a continued list let $\bar y$ be the mean of the first $K_1$
positives. Then
\[
 \E|\bar y-b_z|^2
 \le\frac{\E|Y_z-\rho z/\lambda|^2}{K_1q(z/\lambda)}
 \le\frac{n}{q_*K_1}\le2^{-13}.
\]
Thus $|\bar y-b_z|\le1$ except with additional probability $2^{-13}$.
For $\alpha=\lambda\sqrt n/(M\rho|z-c|)\le8/(P\sqrt\Lambda)<1/2$,
\[
 \begin{aligned}
 |w-[(1-\alpha)c+\alpha\bar y]|
   &=\alpha\big|(1-\rho/\lambda)c-(\bar y-\rho z/\lambda)\big|\\
   &\le6\alpha\sqrt\Lambda\le48/P\le(1-\alpha)r .
 \end{aligned}
\]
Hence $(w-\alpha\bar y)/(1-\alpha)\in c+r\ball$, precisely the
range where the representation routine succeeds.
The bound holds for every stopped history satisfying
\eqref{eq:ball} and \eqref{eq:regular}, using only randomness drawn
after stopping.

\subsection{Controlling selection of the argument}\label{sec:transfer}

Fix an $\eps$-far input. Comparison with the empty set and the whole
space gives $e\le\gamma(S)\le1-e$. We work on its Borel representative
and fix a successful initial batch satisfying \eqref{eq:ball} with a
positive mean $c$. All probabilities below are over fresh randomness.

On the lists of Section~\ref{sec:radial} we bound the joint probability
that a given index is used and its argument is irregular. We do this
before conditioning on any flag, stop or estimation event. Only the
fresh biased batch is analyzed given the stopped history.

First consider an unselected $X\sim\gamma$. For $n>2^{16}L$ and
$\lambda\in\{1,\sigma\}$ we claim
\begin{equation}\label{eq:regularprob}
 \Pr(\lambda X\text{ fails \eqref{eq:regular} at scale }\lambda)
 \le T^{-1000}.
\end{equation}
Indeed $|X|\ge3\sqrt n/5$ implies the norm condition because
$3\sqrt\Lambda<\sqrt n/10$. The exception has probability at most
$\exp(9n/50)2^{-n/2}\le\exp(-n/8)$ by the negative exponential moment.
Also $\E q(X)=\gamma(S)\ge e$ by farness and $\rho^2+\tau^2=1$.
An additive deviation bound on $q$ would require a correlation of
order $e/\sqrt L$. Instead we control
the square root of the log reciprocal, accepting a smaller positive
mass in the fresh batch.

On a far input $0<q(u)<1$ everywhere by equivalence of nonsingular
Gaussian measures. Differentiating the density and using the conditional
mean estimate of Section~\ref{sec:gausstail} gives
\[
 \nabla\log q(u)=\frac{\rho}{\tau}\E[G\mid \rho u+\tau G\in S],
 \qquad |\nabla\log q(u)|\le\frac{\rho}{\tau}\sqrt{2\log(1/q(u))}.
\]
Hence $f=\sqrt{\log(1/q)}$ is $2\rho$-Lipschitz. Since $0\le q\le1$,
$\Pr(q(X)\ge e/2)\ge e/2$. The lower deviation bound applied on this
event gives
\[
 \E f(X)\le\sqrt{\log(2/e)}+\rho\sqrt{32\log(2/e)}
 \le\sqrt{\log(2/e)}+1/128 .
\]
An upper deviation of $1/4-1/128$ costs at most
$\exp(-(1/4-1/128)^2/(32\rho^2))\le\exp(-1001L)$.
Off this event $f(X)^2\le2\log(2/e)+1/8\le\log(1/q_*)$.
Combining the two exceptions proves \eqref{eq:regularprob}.

Before selection, label arguments and midpoint centers have law
$\gamma$. Perturbed midpoints and matrix arguments have law $\sigma X$.
Equation~\eqref{eq:regularprob} applies directly to these marginals.
For a potential segment trial we first hold fixed the past through
the choice of basis, keeping the indicator of entry into the trial.
This indicator is determined before any of its three arguments is
revealed. We count all three even if the first one stops the search.
Each fresh argument in
\eqref{eq:segment} is $x+sZ'$ with likelihood ratio relative to a
standard perturbation in the $v$ coordinate given by
$(1-t^2)_+/q_0$ for the inner draw or $2(t^2-1)_+/q_0$ on the
appropriate half-line and zero elsewhere for the outer draw.
Each ratio has $L^2$ norm at most $10$ since $q_0>1/3$ and
$\E(G_1^2-1)^2=2$.

Write $b(x)=\Pr_Z(x+sZ\text{ is irregular at scale }\sigma)$.
If $I$ indicates use of that index, conditional Cauchy--Schwarz followed
by averaging over the original center bounds the joint probability by
\[
 \E[I\,10\sqrt{b(X)}]\le10\sqrt{\E b(X)}\le10T^{-500}.
\]
The last expectation uses the original Gaussian center. No independence
between $I$ and $X$ is assumed. Summing over \emph{all} candidate
indices gives an upper bound on stopping at an irregular argument of
\begin{equation}\label{eq:transfer}
 (4A+Q(B))T^{-1000}+30NnA\,T^{-500}.
\end{equation}
The actual run agrees with the ideal lists until the first stop. Only
one fresh biased batch can be used.

\subsection{A first one-sided bound}\label{sec:quarticone}

The deterministic call bound is
\begin{equation}\label{eq:quarticone}
 H_0+1+H_1+A+(\depthHom+1)\big[Q(B)+(4+3n)A\big].
\end{equation}
The standalone $A$ pays for direct labels. Each radial evaluation
includes the initial label. Substituting \eqref{eq:hompar} gives
\[
 B/W=2^{33}n^2P^{11/2}L\Lambda^{7/2},\qquad
 V/d=4B/(W\sqrt n),\qquad A\le\ceil{256(B/W)^2/n}.
\]
In particular $B/W\le T^{15}$, $k(B)+1\le17L$, $\depthHom\le20L$,
$N\le T^{33}$, $A\le T^{32}$ and $Q(B)\le T^{37}$ by
\eqref{eq:searchcost} and $L\le T$. Thus \eqref{eq:transfer} is below
$T^{-400}$. Since $H_0=O(n^2P^3L^2)$, $H_1=O(nP^4)$ and
$Q(B)=O(n^4P^{11}L^4\Lambda^7)$, the bound in \eqref{eq:quarticone} is
$O(n^4P^{11}L^5\Lambda^7)$.

Every rejection has a certificate. On far inputs charge the failure
of \eqref{eq:ball}, the ideal miss \eqref{eq:idealmiss}, the irregularity
bound \eqref{eq:transfer} and the fresh batch error $\exp(-K_1)+2^{-13}$.
Their sum is less than $1/100$. A negative mean already certifies
rejection. At a stop the fresh conditional guarantee applies, and
otherwise the ideal inequalities give actual certificates. We justify
completed measurability for both one-sided searches together in
Section~\ref{sec:measurable}.

\section{Paired observations for the two-sided tests}\label{sec:paired}

Two observations at the same center can have a much smaller difference
than either observation alone. Since the Gaussian factor in
\eqref{eq:hessian} is centered, subtracting the second observation
preserves the mean matrix. Sharing a random scale makes this effective
even with two bits. The anchors and smoothing parameters are those of
Section~\ref{sec:bounded}.

\subsection{\texorpdfstring{T\kern0.04em wo}{Two} ways to observe the ray}

The non-adaptive observation is \eqref{eq:bit} with $C=\Lambda$,
$l_*=\Lambda$, $\beta=\max\{1/n^2,s/\sqrt L\}$ and cost $b_*=1$.
The adaptive two-sided observation uses
$C=2$, $l_*=1$, $\beta=\max\{1/n^2,s^2/L\}$ and
\[
 b_*=\depthRaw=\ceil{\log_2(MT^{250})}.
\]
The adaptive tree bisects $[0,M]$ for $\depthRaw$ steps. A query at
$c+(z-c)/a$ for midpoint $a$ moves the upper end on a positive answer
and the lower end on a negative one. The final lower end is $U(z)=g(z)$.
This tree uses the full displacement $z-c$, with no normalization,
output rescaling or initial endpoint check. Both methods give
$0\le U\le M$ on arbitrary inputs and use the same observation rule
in their respective loss estimates.

At a good convex anchor put $f(z)=\min(p(z),M)$. The non-adaptive
integral equals $f$ almost everywhere. The adaptive tree has
$|g-f|\le T^{-250}$ almost everywhere, even if no scale up to $M$ is positive.
Indeed for the closure $K$ the tree bisects a threshold clipped at $M$.
Each of its finitely many fixed scales gives a nonsingular affine
map of $z$, so changing boundary labels affects only a null set.
This reasoning also justifies the adaptive queries for completed
measurable inputs. By \eqref{eq:clip},
$\|g(\sigma X)-p(\sigma X)\|_2\le T^{-247}+T^{-250}$.
Thus \eqref{eq:smoothing}--\eqref{eq:smallcurv} still give
$\LL\le98/P$ and $\HH^2\le T^{-470}$, using
$4(n^2+n)s^{-4}T^{-494}\le T^{-470}$.

\subsection{A scalar test for large curvature}\label{sec:screen}

The same scalar estimate works for shared bits, raw bisection and the
ideal homogeneous tree. At fixed $x$ let $z=x+sZ$ and $z'=x+sZ'$
for independent $Z,Z'$. The two bits share one uniform scale $a$
independent of both perturbations. The bisections use their respective
trees at both arguments. Set
\[
 U=U(z),\quad U'=U(z'),\quad
 Y=(U-U')D_Z/s^2,\qquad J_*=(U-U')^2/(2V^2),\quad v(x)=\E J_* .
\]
Although the bits share a scale, $U'$ is independent of $Z$, so
$\E Y=H(x)$. Moreover $V^2v(x)$ is the mean conditional variance of
$U$ given the shared scale, or simply its variance for the trees.
For each symmetric matrix $A_0$ of unit Frobenius norm,
$\E(A_0:D_Z)^2=2$ by the Gaussian fourth moment. Subtracting the
conditional mean from $U$ in \eqref{eq:hessian} and using duality gives
\begin{equation}\label{eq:mean}
 h(x)\le\|H(x)\|_{\Frob}\le\sqrt{2v(x)}\,V/s^2
        = E_0\sqrt{v(x)/2},\qquad E_0=2V/s^2.
\end{equation}
Here $v(x)\le1$ by the scalar second moment bound. For the homogeneous
case we use $\|U\|_8\le V$ from \eqref{eq:bracket} and
$\||Z|\|_8\le105^{1/8}\sqrt n\le2\sqrt n$.

We need relative accuracy only above a floor. For $1/n^2\le b\le1$
the pilot $\widehat v$ is the median of $256L+1$ independent block
means of $J_*$, using a total of
\[
 \cost_{\rm pil}(b)=(256L+1)\ceil{2^{11}/b}
\]
pairs. With $v=v(x)$ this gives
\begin{equation}\label{eq:relpilot}
 \E J_*^2\le 7\max(v,b),\qquad
 \Pr\big(|\widehat v-v|>\max(v,b)/4\big)\le T^{-256}.
\end{equation}
Indeed $\|J_*\|_4\le2$. When $|Z|,|Z'|\le4\sqrt n$, both observations
lie in $[0,V]$ by \eqref{eq:bracket} and $|x-c|\le2R$ for the
homogeneous tree. On the complement, of probability at most
$2\exp(-3n)$, Cauchy--Schwarz bounds the contribution to $\E J_*^2$
by $4\sqrt2\exp(-3n/2)\le6/n^2$. Thus $\E J_*^2\le v+6/n^2$.
Chebyshev bounds the failure probability of each block
by $16\cdot7/2^{11}<1/16$, giving the median guarantee as in
Section~\ref{sec:detect}. On success, $v\le b/4$ forces
$\widehat v\le b/2$, and $\widehat v\le b/2$ forces $v\le b$.

\paragraph{Which centers need a matrix?}
For the levels and centers in \eqref{eq:levels} and the floor $\beta$
from Table~\ref{tab:parameters}, define
\begin{equation}\label{eq:screen}
 \beta_j=\max\{\beta,t_j^2/(4E_0^2)\},\qquad
 \mathcal J=\{0\le j\le k(E_0):t_j<E_0\sqrt\beta\}.
\end{equation}
The cutoff satisfies $t_j<2E_0$, so $\beta_j\le1$.
A variance flag means $\widehat v>\beta_j/2$. At $j\notin\mathcal J$
a successful pilot without a flag gives
$v\le\beta_j\le t_j^2/E_0^2$, so \eqref{eq:mean} yields
$h(x)\le t_j/\sqrt2<t_j$. At $j\in\mathcal J$ we have $\beta_j=\beta$.
We schedule a matrix batch at every such center and need its accuracy
only when $v\le\beta$. Scheduling by level alone keeps the query list
independent of all labels in the non-adaptive test.

At these lower levels the matrix routine uses fresh pairs and
parameters $(B_p,t_j/8)$. Its second moment bound is
\begin{equation}\label{eq:pair}
 v\le\beta\quad\Longrightarrow\quad
 \big(\E\|Y\|_{\Frob}^2\big)^{1/2}
 \le B_p=B\min\{1/2,4\sqrt\beta\},\qquad B_p\ge E_0 .
\end{equation}
The cap $B/2$ avoids a penalty at small $n$. For bounded observations
it follows from $|U-U'|\le V$ and $\E\|D_Z\|_{\Frob}^2=n(n+1)$.
For the homogeneous tree, $(U-U')^2\le U^2+(U')^2$. The term with $U'$
contributes at most $2n^2V^2$ before division by $s^4$, by independence
from $Z$. For the other term the sixth moment estimate in
Section~\ref{sec:detect} gives
\[
 \big\|U\,\|D_Z\|_{\Frob}\big\|_2
 \le M n(8\sqrt{2\Lambda}+5)\le nV.
\]

For the variance-dependent bound, on $|Z|\le\sqrt{6n}$ the
contribution before division by $s^4$ is at most $(7n)^2\,2\beta V^2$.
On the complement, H\"older's inequality and nonnegativity give
\[
 \big\||U-U'|\,\|D_Z\|_{\Frob}\big\|_4
 \le 2^{1/8}V\,\big\||Z|^2+\sqrt n\big\|_8\le9nV .
\]
Indeed $|U-U'|^8\le U^8+(U')^8$ and
$\E |Z|^{16}=n(n+2)\cdots(n+14)\le2027025 n^8<7^8 n^8$.
The tail probability is at most $2^{n/2}\exp(-3n/2)\le\exp(-9n/8)$.
By Cauchy--Schwarz the tail contributes at most
$81n^2V^2\exp(-9n/16)$. Maximizing $x^2\exp(-9x/16)$ at $32/9$
gives $\exp(-9n/16)\le 7/(4n^2)\le7\beta/4$.
Now $2\cdot7^2+81\cdot7/4<16^2$, and $B_p\ge E_0$ since
$n\sqrt\beta\ge1$.

Counting both members of each pair, we obtain the following bound
on the number of scalar observations per anchor for either observation rule.
\begin{equation}\label{eq:pairedcost}
 \begin{aligned}
 Q_p&=2\sum_{j=0}^{k(E_0)}N_j\cost_{\rm pil}(\beta_j)
        +2\sum_{j\in\mathcal J}N_j\cost(B_p,t_j/8)\\
    &=O\big(L^2l_*(E_0/W)^2 n^2\beta\big).
 \end{aligned}
\end{equation}
Indeed $t_j^2/\beta_j\le4E_0^2$ bounds the first sum by
$O(L^2l_*(E_0/W)^2)$ since $k(E_0)=O(L)$ for our parameters.
The bound for the second sum from \eqref{eq:searchcost} also covers
the first since $n^2\beta\ge1$. For small $\beta$, a fixed pilot
precision across levels would incur a factor $1/\beta$ in the pilot
cost $O(Ll_*(E_0/W)^2/\beta)$.

\begin{lemma}\label{lem:pilot}
At a good anchor of a convex set, $v(x)\le\beta/4$ at every center
in either test.
\end{lemma}
\begin{proof}
The function $f$ is $CP/1024$-Lipschitz. Apply the rotation argument of
Section~\ref{sec:bounded} to $f(x+sZ)$, this time using the triangle
inequality in $L^p$ along the arc. For $p=2,4$ and $G_1\sim N(0,1)$,
\begin{equation}\label{eq:increment}
 \|f(z)-f(z')\|_p\le(\pi/2)\|G_1\|_p\,sCP/1024\le3sCP/1024.
\end{equation}
Conditional on position the derivative of a smooth approximation has
Gaussian law of standard deviation at most $sCP/1024$. Uniform approximation
gives \eqref{eq:increment}.

In the bit test the excluded intervals in the common variable $a$ are
nested up to null sets. Given $Z,Z'$ the bits differ with probability
$|f(z)-f(z')|/M$ almost surely. For the trees the difference of values
is bounded by $|f(z)-f(z')|+2T^{-250}$. Consequently \eqref{eq:increment}
gives the respective bounds
\[
 v(x)\le\frac{3sCP}{2048M}\le\frac{s}{4\sqrt L},\qquad
 v(x)\le\frac12\left(\frac{3sCP/1024+2T^{-250}}{M}\right)^2
       \le\frac{s^2}{4L}.
\]
Here $s=n^{-1/4}P^{-3/2}(C\Lambda)^{-1/2}$ and
$2T^{-250}\le sCP/1024$.
Only the convex-input analysis uses nesting.
\end{proof}

\subsection{The two-sided decisions and costs}

\begin{proof}[Proof of Theorems~\ref{thm:non} and~\ref{thm:two}]
A good anchor should survive both the loss and curvature checks.
On a far input, every anchor with small population loss must face
the curvature search. The mass and loss rules of
Section~\ref{sec:unpaired} use fresh batches, independent of the
searches given the anchors. Shared bits use $J=\ceil{10P}$ anchors
chosen in advance and $H_c=0$. Adaptive trees spend $H_c$ queries
on one empirical anchor and have $J=1$.

Each retained anchor gets the levels \eqref{eq:levels} and the paired
search of Section~\ref{sec:screen} with $E_0=\BM$. Any variance or
matrix flag disqualifies it. The tester accepts if the estimated mass
is at most $e/2$ or some surviving anchor passes the loss check.
For the non-adaptive test all batches, including both members of
every pair, are scheduled before the first reply.

Conditional on anchors and centers, require the pilot events
in \eqref{eq:relpilot} and matrix accuracy wherever the population value
$v(x)\le\beta$ and $j\in\mathcal J$. Equation~\eqref{eq:pair}
justifies the latter requirement on that fixed list. On these events
$h(x)\ge t_j$ forces disqualification at either kind of level. At a good
anchor Lemma~\ref{lem:pilot} guarantees passage of every pilot test.
There are at most $JN(\BM)$ additional scalar estimates, and
$N(\BM)\le N\le T^{23}$. The two schedules have $C\le\Lambda$, $l_*\le\Lambda$ and
$J\le\ceil{10P}$. Thus $2T^{-216}$ covers all estimation
failures. By the original anchor and center arguments the two error
bounds are
\[
 2T^{-216}+2^{-12}+64N(\BM)T^{-470}/W^2,\qquad
 2T^{-216}+J\exp(-96l_*),
\]
both below $1/100$. Here $2^{-12}$ covers either $\exp(-10)$
or $\exp(-K_c)+2^{-14}$. The far-input argument conditions
only on the initial draws, leaving all later lists independent.

Allowing $b_*$ even for a direct label gives the deterministic bound
\begin{equation}\label{eq:twobudget}
 H_c+b_*\left\{\cost(1,e/8)+J[Q_{\rm loss}+Q_p]\right\}.
\end{equation}
By \eqref{eq:pairedcost} and the definitions,
\[
 \BM/W=2nP^{11/2}C^2L^{1/2}\Lambda^{3/2},\qquad
 Q_p=O(n^4P^{11}L^3\Lambda^3 C^4 l_*\beta).
\]
The loss cost is $O(nP^8L^3\Lambda C^2)$ and the empirical anchor
costs $O(nP^4)$. Substituting $\depthRaw=O(L)$ gives, respectively,
\[
 O(n^4P^{12}L^3\Lambda^8\beta),\qquad O(n^4P^{11}L^4\Lambda^3\beta).
\]
In the first bound $\beta$ is the maximum of $1/n^2$ and
$n^{-1/4}P^{-3/2}\Lambda^{-1}L^{-1/2}$. In the second it is the
maximum of $1/n^2$ and $n^{-1/2}P^{-3}/(2L\Lambda)$. These give the
two asserted bounds.
\end{proof}

\section{\texorpdfstring{T\kern0.04em urning}{Turning} excess variance into a certificate}\label{sec:variance}

A two-sided tester can discard a high-variance anchor. A one-sided
tester needs a pair of rays on which a large change in the radial
function occurs over a displacement that the anchor hull can absorb.
We find such a pair by decomposing the variance into a local term
and an integral of squared gradients.

The final tester retains the homogeneous tree \eqref{eq:hompar},
the sampled anchor, the label and midpoint trials, and the initial
endpoint rule. Its variance floor and gradient scale are
\[
 \beta=\max\{1/n^2,s^2/\Lambda^2\},\qquad \xi=\frac V{16}\sqrt{\beta/L}.
\]
As before, all numerical estimates initially refer to ideal trees.

\subsection{An ordered pair of rays}\label{sec:ordered}

Consider the strict inequality
\begin{equation}\label{eq:ordered}
 g(z)>g^+(z')+|z-z'|/r .
\end{equation}
Writing $\Delta=g(z)-g^+(z')$, we have
\[
 p^-(z)=\frac{g^+(z')}{g(z)}p^+(z')
       +\frac{\Delta}{g(z)}\left(c+\frac{z-z'}{\Delta}\right),
\]
where the first term is omitted if $z'=c$. The point in parentheses
lies in $c+r\ball$, hence in $\Poly$ on \eqref{eq:ball}. It need
not itself have a positive label. Whenever \eqref{eq:ordered} holds,
apply the routine of Section~\ref{sec:recovery} to the point in
parentheses and use the displayed weights. Reject with the resulting
indices and coefficients only if the full identity verifies. Accept on a failed check.
The ball inclusion is used solely to show success on far inputs.

\subsection{Searching at a center of high variance}\label{sec:high}

For $x\in D$ let $\eta(x)=\Var(g(x+sZ))/V^2$. We seek
\eqref{eq:ordered} given $\eta(x)\ge\beta/4$. Two useful bounds are
\begin{equation}\label{eq:scale}
 4s/r+20\sqrt\Lambda\,\delta\le\xi/4,\qquad \|g(x+sZ)\|_8\le V .
\end{equation}
For the first, use
\[
 s=2^{-9}P^{-3/2}L^{-1/4}\Lambda^{-1}n^{-1/4},\qquad
 \xi=512P\Lambda\sqrt\beta\ge512Ps.
\]
Thus $4s/r+20\sqrt\Lambda\,\delta\le (P/32+1)s\le\xi/4$ by
$r=128/P$, $d\le s/16$ and $\delta\le d/(64\sqrt\Lambda)$.
For the second use \eqref{eq:bracket},
$|x-c|\le2R$ and $\||Z|\|_8\le105^{1/8}\sqrt n\le2\sqrt n$.

Smoothing for a short time leaves nearby pairs to test directly.
The variance lost during the rest of the smoothing interval measures
the strength of a gradient signal. Put $t_0=s^2/(2n)$ and for
$t_0\le t\le s^2$ define
\[
 y_t=x+\sqrt{s^2-t}\,Z,\quad f_t(y)=\E_G g(y+\sqrt t\,G),\quad
 K_t(y)=\E_G[G g(y+\sqrt t\,G)]=\sqrt t\,\nabla f_t(y),
\]
where $G$ denotes a fresh standard Gaussian vector. Then
\begin{equation}\label{eq:heat}
 V^2\eta(x)=\E_Z\Var_G(g(y_{t_0}+\sqrt{t_0}G))
       +\int_{t_0}^{s^2}\E_Z|K_t(y_t)|^2\,\frac{\dd t}{t}.
\end{equation}
Indeed let $P_u$ denote Gaussian convolution of variance $u$.
Using $\partial_t f_t=\tfrac12\Delta f_t$ and the Laplacian product rule,
\[
 \frac{\dd}{\dd t}P_{s^2-t}(f_t^2)(x)
  =P_{s^2-t}\big(f_t\Delta f_t-\tfrac12\Delta(f_t^2)\big)(x)
  =-P_{s^2-t}|\nabla f_t|^2(x).
\]
For fixed parameters and $t\ge t_0>0$, derivatives of the convolution
grow at most linearly by \eqref{eq:bracket}. This justifies the
differentiation and Gaussian integration by parts on the open interval
and passage to the endpoints by domination. The terminal value is
$(\E g(x+sZ))^2$. Adding the conditional variance to the initial value
gives $\E g(x+sZ)^2$. Integration proves \eqref{eq:heat} without any
regularity assumption on the angular labels.

\paragraph{Pairs at small separation.}
Each of $J_r=\ceil{2^{16}/\beta^2}$ independent trials uses a new
$y_{t_0}$ and two conditionally independent draws
\[
 z=y_{t_0}+\sqrt{t_0}G,\qquad z'=y_{t_0}+\sqrt{t_0}G'.
\]
The trial tests \eqref{eq:ordered}. If the first term of \eqref{eq:heat}
is at least $\beta V^2/8$, conditional exchangeability gives
\[
 \|(g(z)-g(z'))_+\|_2^2
 =\E_Z\Var_G(g(y_{t_0}+\sqrt{t_0}G))\ge\beta V^2/8.
\]
The $L^2$ norm of the rounding and distance corrections together is
at most $\delta(8\sqrt\Lambda+1)+\sqrt{2nt_0}/r\le\xi/4$ by
\eqref{eq:scale}. By contraction of the positive part, the corrected
positive gap has $L^2$ norm at least $V\sqrt\beta/8$. Its fourth moment
is at most $V^4$ since it is bounded by $g(z)$. Cauchy--Schwarz applied
to its square on its support gives success probability at least
$\beta^2/4096$. All trials miss with probability at most $\exp(-16)$.

\paragraph{Finding a gradient.}
The integral suggests sampling time uniformly on a logarithmic scale.
Each of $J_g=\ceil{16V^2/\xi^2}$ independent candidates has time
density $1/(t\log(2n))$ on $[t_0,s^2]$ and center $y_t$ as above.
Accepting a uniform proposal with probability $t_0/t$ gives this law.
Candidates with $|y_t-c|>16\sqrt{n\Lambda}$ are skipped. At every
other candidate the mean routine estimates $K_t(y_t)$ from fresh
observations $Gg(y_t+\sqrt t\,G)$ with parameters $(4V\sqrt n,\xi/4)$.
Indeed
\[
 \big\||G|g(y_t+\sqrt t\,G)\big\|_2
 \le M(16\sqrt{n\Lambda}+\sqrt{n+2})\le4V\sqrt n
\]
by the fourth Gaussian moment. The first estimate of norm at least
$3\xi/2$, if one exists, determines a unit vector $v$ by normalization.

Suppose the integral in \eqref{eq:heat} is at least $\beta V^2/8$.
Since $\log(2n)\le L$, under the sampling law
$\E|K_t(y_t)|^2\ge\beta V^2/(8L)=32\xi^2$. For fixed $y$,
Cauchy--Schwarz against unit vectors gives
\[
 |K_t(y)|^2\le\E_G g(y+\sqrt t\,G)^2 .
\]
A skip requires $|Z|>8\sqrt{n\Lambda}$, an event of probability at most
$T^{-15}$ by the exponential moment of $|Z|^2/4$ and $n\Lambda\ge L$. At each fixed $t$ the
marginal of $y_t+\sqrt t\,G$ is that of $x+sZ$. Cauchy--Schwarz and
\eqref{eq:scale} thus bound the omitted expectation by
$V^2T^{-7}\le16\xi^2$ (using $\beta\ge n^{-2}$). On retained candidates the same unit-vector bound
and \eqref{eq:bracket} give $|K_t(y_t)|\le2V$. The unconditional chance
of retention with norm at least $2\xi$ is consequently at least
$(16\xi^2-4\xi^2)/(4V^2)=3\xi^2/V^2$. Except with probability
$\exp(-48)+J_gT^{-256}$, some candidate triggers and the first selected
one satisfies $v\cdot K_t(y_t)\ge3\xi/2-\xi/4\ge\xi$.

The selected direction gives an ordered pair by biasing just one
coordinate. Each of $J_d=\ceil{64V^2/\xi^2}$ fresh trials uses a
standard Gaussian $G_\perp$ on $v^\perp$ and an independent $b>0$
of density $b\exp(-b^2/2)$, the norm of a two-dimensional standard
Gaussian. The trial tests \eqref{eq:ordered} on
\[
 z=y_t+\sqrt t(G_\perp+bv),\qquad z'=y_t+\sqrt t(G_\perp-bv).
\]
The difference of the two one-dimensional densities is
$u\exp(-u^2/2)$ on the entire line. Hence for a successful selection,
\begin{equation}\label{eq:gradient}
 \E[g(z)-g(z')]=\sqrt{2\pi}\,v\cdot K_t(y_t)\ge2\xi.
\end{equation}
Since $\E b^2=2$ and $|y_t-c|\le16\sqrt{n\Lambda}$, the expected corrections
are at most $4s/r+20\sqrt\Lambda\,\delta\le\xi/4$ and $\|g(z)\|_2\le2V$.
Cauchy--Schwarz gives success at least $\xi^2/(4V^2)$ per trial,
hence miss probability at most $\exp(-16)$.

The two searches run in order until a certificate is found. The last
trials are omitted if no gradient candidate qualifies. Since one term of \eqref{eq:heat}
is at least $\beta V^2/8$, the ideal miss probability is at most
\begin{equation}\label{eq:highmiss}
 2\exp(-16)+J_gT^{-256}.
\end{equation}
The total number of radial evaluations is at most
$D_g=2J_r+J_g\cost(4V\sqrt n,\xi/4)+2J_d$.

\subsection{Paired estimation and choice of branch}\label{sec:pilotone}

In the Borel experiment of Section~\ref{sec:transfer} we assign
independent pilot and matrix batches to the potential centers before
inspecting any flags. The rule of Section~\ref{sec:screen} uses
$l_*=1$, $E_0=\BV$ and $N^0=N(\BV)$. For the homogeneous tree
$v(x)=\eta(x)$, so $\widehat\eta$ denotes the same pilot as $\widehat v$.
Given the list of centers, \eqref{eq:relpilot} and \eqref{eq:pair}
bound the probability of any pilot failure or any matrix failure at
$j\in\mathcal J$ with $\eta(x)\le\beta$ by $2N^0T^{-256}$.

The first variance flag takes precedence over every matrix flag.
On the accuracy event it implies $\eta(x)>\beta_j/4\ge\beta/4$.
The variance search at that center uses fresh draws, so
Section~\ref{sec:high} applies.
With no variance flag the same event guarantees that all retained
centers at $j\notin\mathcal J$ have $h(x)<t_j$ and that every
estimated matrix is accurate. Hence a center reaching its threshold
must produce a matrix flag in this branch.

Suppose there is no variance flag. At the first matrix flag let
$\mathbf w,\mathbf w'$ be as in Section~\ref{sec:flags}. For
$I=\{i:\mathbf w'_i<t_j/(8\sqrt n)\}$ we have
\[
 |\mathbf w_I|\le|\mathbf w'_I|+t_j/4\le3t_j/8,\qquad |\mathbf w|\ge t_j/2 .
\]
An index drawn with probabilities $\mathbf w_i^2/|\mathbf w|^2$ therefore has chance
at least $1-9/16=7/16$ to give
$v_i^\top H(x)v_i\le-W/(16\sqrt n)$. The tester draws $32$ indices
independently with replacement and assigns $A$ fresh trials to each
draw. The chance of no good direction is at most $(9/16)^{32}$.
For a good direction the raw gap
in \eqref{eq:segmentid} has mean at least $d/q_0>2d$, since
$2\phi(1)<1/2$. Thus \eqref{eq:segmentprob} applies and $\exp(-16)$
covers the chance of missing on the first good draw.

\subsection{Selection through two successive choices}\label{sec:selection}

We again fix only the far Borel input and the successful initial
batch with positive eligible mean. The paired list has cost $Q_p$
from \eqref{eq:pairedcost} with $E_0=\BV$. Every new radial argument
has reference scale $\sigma$. Each possible center has its own
independent lists for both branches, including all candidate times,
perturbations, direction choices and final trials. The selection rules
reveal only part of these lists. We bound the probability of \emph{using}
an irregular argument in this experiment before conditioning on the
estimation event, a flag or a stop.

Ignoring skips, the nearby pairs and gradient observations at a fixed
time each add Gaussian noise of covariance $s^2I_n$ to the original
center. So do the paired observations in $Q_p$. Their unselected
marginals therefore satisfy \eqref{eq:regularprob}.

For the final signed draws, fix a potential center and candidate index.
Given the history through the choice of $y_t,t,v$, the fresh draw in
\eqref{eq:gradient} has likelihood ratio $\sqrt{2\pi}(\pm v\cdot G)_+$
relative to $y_t+\sqrt t\,G$, of $L^2$ norm $\sqrt\pi<2$. Write $I$
for the indicator of entering the pair trial, before either argument
is drawn. Counting both arguments also covers a stop at the first one.
Let $b_t(y_t)$ denote the
conditional probability of irregularity under the reference draw.
By conditional Cauchy--Schwarz the joint probability of use and
irregularity is at most
$2\E[I\sqrt{b_t(y_t)}]\le2\sqrt{\E b_t(y_t)}$.
Dropping $I$ restores the unselected law for this fixed index pair. At fixed $t$, $X+\sqrt{s^2-t}\,Z+\sqrt t\,G$ has law $\sigma X$,
so the bound is $2T^{-500}$. Curvature trials still cost $10T^{-500}$
each. Summing over potential indices bounds the probability of an
irregular stop when $n>2^{16}L$ by
\begin{equation}\label{eq:double}
 (4A+Q_p+N^0 D_g)T^{-1000}
 +10N^0(96A+2J_gJ_d)T^{-500}<T^{-400}.
\end{equation}
The second term includes the $N^0J_g$ possible center and candidate
pairs. Only the probability bound counts these unused lists. The
inequality follows from $N^0\le T^{33}$, $A\le T^{32}$, $Q_p\le T^{41}$,
$D_g\le T^{15}$ and $J_gJ_d\le T^{20}$.
Indeed $\beta^{-1}\le n^2$. Substitute
this in the three trial counts and use $B_p\le B/2$,
$\cost_{\rm pil}(\beta_j)\le T^6$, $Q(B)\le T^{37}$ and
$\xi^2/V^2=\beta/(256L)$.

\newpage
\subsection{The complete one-sided tester}\label{sec:procedure}

Algorithm~\ref{alg:one} uses \eqref{eq:hompar} and
Sections~\ref{sec:end} and~\ref{sec:high}, with $l_*=1$,
$\beta=\max\{1/n^2,s^2/\Lambda^2\}$ and $\widehat\eta=\widehat v$.
Before diagonalization a matrix estimate of Frobenius norm above
$2E_0$ is set to zero. The analysis uses ideal draws. For bounded work
the test accepts immediately if any rejection-sampled draw exhausts its
$1024nL$ attempts (Section~\ref{sec:local}).

Centers are ordered by level, then index. Draws are fresh except for
sharing within trials. The transcript stores queries, bits, endpoints
and mixture data. Reports use indices and omit the upper endpoint at $c$.
Every accept or reject ends the test. Degenerate draws without a
certificate lead to acceptance.

\newcounter{algorithm}
\newcommand{\step}[2]{\textnormal{#1}& #2\\}
\newcommand{\nest}{\advance\leftskip by 1.15em\relax}
\newcommand{\Ray}{\textsc{Ray}}
\newcommand{\Report}{\textsc{Report}}
\begin{center}
\begin{minipage}{\linewidth}
\refstepcounter{algorithm}\label{alg:one}
\small
\noindent\textbf{Algorithm \thealgorithm. Adaptive one-sided Gaussian convexity test}\par
\smallskip
\renewcommand{\arraystretch}{1.17}
\begin{tabular}{@{}r@{\hspace{.9em}}>{\raggedright\arraybackslash}p{\dimexpr\linewidth-2.4em\relax}@{}}
\toprule
\step{1}{\textbf{Terminal procedure} \Report$(i_-,\mathcal I_+)$ with the retained mixture data}
\step{2}{\nest Recover and compress the mixture by Section~\ref{sec:recovery}. Check the labels, $i_j\in\mathcal I_+$, $k\le n+1$, $\omega_j\ge0$, $\sum_j\omega_j=1$ and $\sum_j\omega_jx_{i_j}=x_{i_-}$. Accept on failure.}
\step{3}{\nest \textbf{Return reject} with $(i_-,(i_1,\omega_1),\ldots,(i_k,\omega_k))$.}
\midrule
\step{4}{\textbf{Procedure} \Ray$(z,\lambda)$ for every normalized evaluation of $g$ or $g^+$}
\step{5}{\nest If $z=c$, return two zeros with no endpoint indices.}
\step{6}{\nest Query $w$ in \eqref{eq:w}. If positive go to step 10. A negative triggers steps 7--9.}
\step{7}{\nest\nest If $n\le2^{16}L$, call \Report$(i_w,\mathcal I_0)$.}
\step{8}{\nest\nest Otherwise compute $\alpha$ as in Section~\ref{sec:stop}. Accept if $\alpha\ge1$.}
\step{9}{\nest\nest Query the $H_1$ fresh points for $z,\lambda$ in Section~\ref{sec:stop}. Accept if fewer than $K_1$ are positive. For the first $K_1$ positive indices $\mathcal I_1$, call \Report$(i_w,\mathcal I_0\cup\mathcal I_1)$.}
\step{10}{\nest With a positive initial label, bisect $\depthHom$ times as in Section~\ref{sec:bracket}.
Return the scaled ends and the indices of all recorded endpoints.}
\midrule
\step{11}{\textbf{Main procedure} on input $n,\eps$ and the membership oracle}
\step{12}{\nest Query the $H_0$ points in Section~\ref{sec:anchorball}. Record the first $K_0$ positive indices in $D$ as $\mathcal I_0$, or accept if too few. Let $c$ be the mean of the retained points.}
\step{13}{\nest Accept if $|c|>3\sqrt\Lambda$. Query $c$. If negative call \Report$(i_c,\mathcal I_0)$.}
\step{14}{\nest Call \Ray$(z,\lambda)$ for every radial evaluation, including pairs and gradient estimates. Set $\lambda=1$ for unperturbed $X$ in steps 15--16 and $\lambda=\sigma$ otherwise.}
\step{15}{\nest Try $A$ Gaussian $X$, skipping $X\notin D$. Query $X$ and its bracket. If positive with $g(X)>1$, call \Report{} for $p^-(X)$ with $c,X$. If negative with $g^+(X)<1$, call \Report{} for $X$ with $c,p^+(X)$.}
\step{16}{\nest Try $A$ midpoint triples $(X,X+sZ,X-sZ)$. On \eqref{eq:gap} call \Report{} for $p^-(X)$ with $c$ and the recorded upper positives.}
\step{17}{\nest Draw \eqref{eq:levels} with $E_0=\BV$. At centers in $D$ run the pilot at $\beta_j$ and, only for $j\in\mathcal J$, estimate the matrix as in \eqref{eq:screen}. Store flags, bases and weights.}
\step{18}{\nest \textbf{If} any $\widehat\eta>\beta_j/2$, take the first such center and ignore all matrix flags.}
\step{19}{\nest\nest Try $J_r$ nearby pairs. Then search up to $J_g$ gradient candidates as in Section~\ref{sec:high}, trying $J_d$ signed pairs at the first qualifying candidate.}
\step{20}{\nest\nest As soon as \eqref{eq:ordered} holds in either search, call \Report{} for $p^-(z)$ with $\mathcal I_0$ and the upper positive for $z'$ if present. Accept if no gap occurs.}
\step{21}{\nest \textbf{Otherwise}, accept if no matrix flag occurs. At the first matrix flag draw $32$ indices independently with replacement, with probabilities $\mathbf w_i^2/|\mathbf w|^2$.}
\step{22}{\nest\nest For each draw try $A$ triples \eqref{eq:segment}. On \eqref{eq:gap} call \Report{} for $p^-(y)$ with $c$ and the recorded upper positives. Accept after all $32$ draws fail to give a gap.}
\bottomrule
\end{tabular}
\end{minipage}
\end{center}

\subsection{Completed measurability}\label{sec:measurable}

For Borel inputs all choices, including the rotations and the finite
hull checks, are measurable with fixed tie conventions. For an arbitrary
completed-measurable input choose a Borel representative and a Borel
Lebesgue null set containing the difference. We run the Borel test
first and couple the original test to it with the same seed. For each
fixed tuple of indices the mean before selection has a density.
Restricting to the event that the tuple is retained only decreases its
law as a measure. A finite sum over tuples thus gives an absolutely
continuous subprobability law for the mean on reaching that step.

For almost every such anchor $c$, each possible fixed radius $\sqrt n/a$
of a normalized query, including $\sqrt n/M$, meets the null difference
only on a surface-null set of directions. This follows by integrating
over $c$ first for each direction and applying Fubini, then taking the
finite union over dyadic midpoint scales. In dimension one use counting
measure on the two directions. Given the initial batch in the Borel
run, unselected arguments have densities. The same is true of the
subprobability laws restricted to use, by the likelihood comparisons
in Sections~\ref{sec:transfer} and~\ref{sec:selection}. This application
uses only absolute continuity, independently of farness or estimation
success. Polar coordinates therefore exclude the
exceptional directions almost surely. Queries of $c$, direct Gaussian
labels and fresh biased samples also avoid the null difference.
A first discrepancy would require a query in the null difference.
Thus the two runs agree almost surely, without any measurability
assumption on restrictions to individual spheres.

\subsection{Success and query count}

\begin{proof}[Proof of Theorem~\ref{thm:one}]
The only rejecting instruction returns a verified convex combination
of queried positives equal to a queried negative. Thus every convex
input is accepted. For a far input we first charge failure of
\eqref{eq:ball} on the Borel run. A negative mean certifies rejection.
Fix a successful initial batch with positive eligible mean. If $\HH<W$,
Section~\ref{sec:drift} bounds the ideal miss by the label and midpoint
errors. Otherwise \eqref{eq:miss} finds a qualifying center except with
probability $\exp(-96)$. On estimation success either the first variance
flag leads to \eqref{eq:highmiss} or the first matrix flag supplies the
weighted directions. Including the case $\HH<W$, we obtain the common ideal miss bound
\[
 \exp(-96)+2N^0T^{-256}+2\exp(-16)+J_gT^{-256}
          +(9/16)^{32}+\exp(-16).
\]
On \eqref{eq:ball} the indicated hull checks succeed unless an initial
negative interrupts the search. Equation~\eqref{eq:double} bounds an
irregular interruption in the original experiment. Given the history at a regular stop,
the single fresh batch fails with probability at most
$\exp(-K_1)+2^{-13}$. The small dimension case needs neither allowance.
Including the sampler cap proved below, we add at most
$\exp(-K_0)+T^{-40}+T^{-400}+\exp(-K_1)+2^{-13}+T^{-200}$.
The total is less than $1/100$ since $K_0,K_1\ge16$ and $T\ge2^{17}$.

A deterministic bound, allowing both final searches in the count, is
\begin{equation}\label{eq:onebudget}
 H_0+1+H_1+A+(\depthHom+1)\big[Q_p+100A+D_g\big].
\end{equation}
Here $100A$ covers one label argument and three midpoint arguments
per trial, plus three arguments for each of $32$ direction draws per
trial. Using $\BV=B/(2n)$ in \eqref{eq:pairedcost} gives
\[
 Q_p=O(n^4P^{11}L^4\Lambda^7\beta).
\]
The extra searches are paid for only once. In detail,
\[
 J_r=\ceil{2^{16}/\beta^2},\quad
 J_g=\ceil{2^{12}L/\beta},\quad J_d=\ceil{2^{14}L/\beta},\qquad
 \cost(4V\sqrt n,\xi/4)=(256L+1)\ceil{2^{24}Ln/\beta}.
\]
Since $\beta\ge 2^{-18}n^{-1/2}P^{-3}L^{-1/2}\Lambda^{-4}$,
\[
 D_g=O(nL^3/\beta^2)=O(n^2P^6L^4\Lambda^8),\quad
 A=O(n^2P^{22/3}L^{4/3}\Lambda^{14/3}).
\]
Both fit within the matrix rate since $n^2\beta\ge1$ and
$\Lambda\le P$. With $\depthHom+1=O(L)$ and the initial and fresh
batch bounds of Section~\ref{sec:quarticone}, the total is
\[
 O(n^4P^{11}L^5\Lambda^7\beta)
 =O(n^2P^{11}L^5\Lambda^7+n^{7/2}P^8L^{9/2}\Lambda^3).
\]
\end{proof}

\subsection{Local work with exact reals}\label{sec:local}

We give an implementation of Theorems~\ref{thm:non}--\ref{thm:one}
with polynomial worst-case local work in $n,1/\eps$. Count each
arithmetic operation on reals, comparison, square root, and independent
scalar standard normal or uniform draw at unit cost. There are two
potentially unbounded loops.

First, before any diagonalization in a paired test, replace a matrix
estimate of norm greater than $2E_0$ by zero. This never changes an
estimate required to be accurate on the success events, since
$\|H(x)\|_{\Frob}\le E_0$ and $t_j/8<E_0/4$. Variance flags take
priority over all matrix decisions. The pivot rule of
Section~\ref{sec:flags} now takes $O(n^2\log(2E_0/W))=O(n^2L)$
rotations, each implementable by scanning the matrix and updating
its entries and basis. A zero off-diagonal norm needs no rotation.

Second, each individual rejection-sampled draw has its own limit of
$1024nL$ attempts. Exhaustion terminates the test with acceptance.
A segment draw succeeds per attempt with
probability $q_0>1/3$ for each of the inner and outer laws. The
time draw in Section~\ref{sec:high} succeeds with probability at least
$t_0/s^2=1/(2n)$. Each failure probability is therefore at most
$\exp(-1024L/3)$. Only the one-sided test needs these samplers.
Even allowing both final searches, there are at most
$192A+J_g<T^{40}$ such draws. The per-draw failure bound holds given
any history reaching the draw. A union bound on the draws actually
requested gives the $T^{-200}$ allowance above, since the capped and
ideal samplers agree up to the first exhaustion.

Every list size and bisection depth is polynomial. Rounded counts can
be found by doubling and comparisons, using the cubed inequality for
$A$. Forming point coordinates, sorting scalar block means, comparing
all pairs of matrix block means and sampling a direction from its
cumulative weights all take polynomial work. Section~\ref{sec:recovery}
bounds the remaining certificate computation, including unsuccessful
attempts. No representation of the hull by its facets is needed.
These modifications preserve the prescribed query budgets and the
fixed list in Theorem~\ref{thm:non}. The exact real primitives matter,
as the following obstruction illustrates.

\section{The obstruction to finite point descriptions}\label{sec:limits}

A null change of a measurable input preserves its distance to convexity.
To obtain a compact counterexample we need a set with strict distance
slack before deleting the query support. Alternating strips in Gaussian
probability coordinates give the exact slack.

\begin{proof}[Proof of Theorem~\ref{thm:null}]
Let $\Phi$ denote the one-dimensional Gaussian distribution function.
For an integer $k\ge1$ set
\[
 S_k=\left\{x:\Phi(x_1)\in
       \bigcup_{j=0}^{k-1}[j/k,(j+1/2)/k)\right\}.
\]
Its mass is $1/2$. On the uniform coordinate $u=\Phi(x_1)$ the
primitive from zero of $2\ind_{S_k}-1$ lies between $0$ and $1/(2k)$.
The integral of the sign over any interval is therefore at most
$1/(2k)$. Each section of a convex $K$ parallel to the first axis
is an interval, possibly empty. Fubini gives
\[
 \gamma(S_k\triangle K)
 =\tfrac12-\int_K(2\ind_{S_k}-1)\dd\gamma
 \ge\tfrac12-\frac1{2k}.
\]
A slab selecting one positive interval attains equality.

For $k$ large enough this bound strictly exceeds $\eps$. Let $N$
be a Borel null set containing the common null support of the
empty-input queries. Inner regularity gives a compact $S\subset S_k\setminus N$
with $\gamma(S_k\setminus S)<1/2-1/(2k)-\eps$. Then
$d_\gamma(S,\Cvx)>\eps$. Couple the runs on $S$ and the empty set
with the same random draws. Almost surely every empty-input query
misses $S$. Induction gives identical answers and decisions.
The range of a fixed decoder on finite strings is countable, hence
null. More generally a countable sequence of singular query marginals
on the all-zero path is covered by the union of their null supports.
\end{proof}

To see sharpness, if the mass differs from $1/2$ the empty set or all
of $\R^n$ gives distance below $1/2$. At mass $1/2$ the Lebesgue density
theorem and positivity and continuity of $\phi_n$ give a ball on which
the relative Gaussian mass of $S$ exceeds $1/2$. This ball improves on
the empty comparator. The obstruction concerns descriptions of exact
points. An oracle that samples a real point inside a described cell
would have different semantics.

\subsection{Limits of the statistics}

\paragraph{Labels cannot be omitted.}
In dimension one take $S=\{|x|\le1\}\cup\{|x|\ge2\}$ with $c=0$.
The untruncated excluded scales form $(|z|/2,|z|)$ up to endpoints.
Their length $|z|/2$ and its Gaussian smoothing are convex. Yet any
interval meeting both $[0,1]$ and $[2,3]$ contains $(1,2)$, while
other intervals miss at least one of the two selected pieces.
Their three Gaussian masses have a positive minimum, a lower bound on
the distance. This example explains the role of \eqref{eq:dichotomy}.

\paragraph{A strict ordered gap still requires a hull check.}
In dimension two consider the convex strip
$S=\{x:|x_2|\le\sqrt2/M\}$, with $c=0$ the mean of a symmetric list
of positives. Every initial endpoint is positive. For
$z=(0,\sqrt2)$ every midpoint of the normalized bisection is negative,
so $g(z)=M-\delta$. For $z'=c$ we have $g^+(z')=0$ and
$M-\delta>\sqrt2/r$, giving \eqref{eq:ordered}. But the recorded
negative is outside the strip and hence outside the hull of the
positives. Here \eqref{eq:ball} fails. The explicit feasibility check
in Algorithm~\ref{alg:one} prevents a false rejection.

\paragraph{A single direction can lose the signal.}
The zero function and $x_1^2-x_2^2$ have the same Hessian trace.
Even a full matrix estimate can misidentify the strongest direction.
At threshold one in dimension $49$, take true diagonal
$(0,-1/12,\ldots,-1/12)$ and estimate $(-1/8,-1/12,\ldots,-1/12)$.
The Frobenius error is $1/8$ and the estimated negative part has norm
above $1/2$. Its most negative entry corresponds to a flat direction.
This is why the test keeps the basis and samples using the whole
negative diagonal.

\paragraph{Tolerance and sampling.}
Removing the two tails beyond $a>1$ from the full line changes Gaussian
mass by at most $2\exp(-a^2/2)$ but changes the excluded length at
$c=0,z=1$ by $1/a$ for $M\ge1$. Both sets are convex. Small Gaussian
changes alone therefore give little control of the ray statistic.
The upper bounds therefore retain exact convexity on the yes side.

\section{Gaussian distance of a quadratic epigraph}\label{sec:epidist}

How many queries are necessary even when the tester can name arbitrary
real points? We first relate the distance of a centered quadratic
epigraph to the total energy in its negative spectrum. For two-sided
error we hide this energy from linear measurements and then simulate
adaptive comparisons using one matrix block and the trace. For one-sided
error a simpler obstruction suffices. Some horizontal difference of two queried
positives must expose a negative direction. Finally we move the distance
arbitrarily close to $1/2$ and pass to compact inputs and expected costs.

Hereafter $e$ is the base of natural logarithms and $d=n-1$ is the
horizontal dimension. Write $A=A_+-A_-$ for the positive and negative
spectral parts, both positive semidefinite, and set
$\tau=\|A_-\|_{\Frob}/\sqrt d$.

\begin{lemma}\label{lem:epidist}
The epigraph $E_A$ is convex exactly when $A\succeq0$, and
$d_\gamma(E_A,\Cvx)\le\tau$ for every $A$. If
$\|A\|_{\Frob}\le\sqrt d$, then
\begin{equation}\label{eq:epidist}
  2^{-37}\tau\le d_\gamma(E_A,\Cvx)\le\tau .
\end{equation}
\end{lemma}

In an eigenbasis the coefficient of $f_A$ at the orthonormal Hermite
polynomial $(x_i^2-1)/\sqrt2$ is $\sqrt2\lambda_i(A)/\sqrt d$.
Ferreira Pinto Jr.\ et al.~\cite[full paper, Appendix A, Lemma 50]{FPMN}
prove that these coefficients are nonnegative for convex functions
in Gaussian $L^2$. The Parseval calculation in the proof of their
Corollary~51 thus bounds the \emph{squared} approximation error below
by the sum of the squared negative coefficients, here $2\tau^2$.
For epigraphs the cost is disagreement of threshold labels, and a
convex competitor may have arbitrary vertical sections. We instead
construct a random segment with controlled endpoint densities.

\begin{proof}
Convexity follows from the Hessian for $A\succeq0$, and a negative
eigenvector gives a midpoint violation otherwise. With $X$ standard
Gaussian in $\R^d$, compare vertical sections to those of $E_{A_+}$.
Since $\E f_{A_-}(X)^2=2\tau^2$ and the vertical density is bounded by
$1/\sqrt{2\pi}$, the disagreement probability is at most $\tau/\sqrt\pi$.

For the lower bound assume $\tau>0$ and put $B=A_-/\|A_-\|_{\Frob}$.
Then $B\succeq0$, $\operatorname{tr}B^2=1$ and $\|B\|_{\op}\le1$.
For an independent copy $G$ of $X$ put
\[
 Z=B^{1/2}G/2,\qquad Q=G^\top B^2G,\qquad L=X^\top B^{3/2}G .
\]
Since $A=-\tau\sqrt d\,B$ on the range of $B$,
\[
 f_A(X\pm Z)=f_A(X)-\tau Q/4\mp\tau L.
\]
We have $\E Q=1$ and $\E Q^2=1+2\operatorname{tr} B^4\le3$.
Cauchy--Schwarz gives $\Pr(Q\ge1/2)\ge1/12$. For such a fixed $G$,
$L$ is centered normal with variance $G^\top B^3G\le Q$.
Hence $|L|\le Q/8$ with probability at least $1/16$, since
$\sqrt Q/8\ge1/12$ and $\phi=\phi_1$ is at least $3/8$ on
$[-1/12,1/12]$.

We need the height of the midpoint under this conditioning. Align
the first axis with $B^{3/2}G$. Only the first coordinate $U$ of $X$
is now restricted, to $|U|\le a$ for some $a>0$. Writing
$p_a=\Pr(|U|\le a)$ for a standard normal $U$, integration by parts gives
\begin{equation}\label{eq:truncnorm}
 \begin{aligned}
 \E[U^2\mid |U|\le a]&=1-\frac{2a\phi(a)}{p_a},\\
 \E[(U^2-1)^2\mid |U|\le a]&=2-\frac{2a(a^2+1)\phi(a)}{p_a}.
 \end{aligned}
\end{equation}
Indeed the derivatives of $-u\phi(u)$ and $-(u^3+u)\phi(u)$ are
$(u^2-1)\phi(u)$ and $((u^2-1)^2-2)\phi(u)$, respectively. Integrate
from $-a$ to $a$ and use evenness of $\phi$. The untruncated formulas
follow as $a\to\infty$.

In block coordinates $X=(U,V)$ we have
\[
 \sqrt d\,f_A(X)=a_{11}(U^2-1)+2U w^\top V+V^\top D V-\operatorname{tr}D ,
\]
where $w$ and $D$ are the off-diagonal column and complementary block
of $A$. The remaining vector $V$ is independent standard Gaussian.
The mixed expectations vanish by symmetry or centering. By
\eqref{eq:truncnorm} the three squared terms contribute at most
$2a_{11}^2$, $4|w|^2$ and $2\|D\|_{\Frob}^2$, summing to at most
$2d$. Thus $|f_A(X)|\le3$ with conditional probability at least $7/9$.

Each endpoint $X\pm Z$ has marginal law $\nu=N(0,I+B/4)$. Under
$\nu$, the log density ratio relative to $\gamma_d=N(0,I_d)$ has law
\[
 \frac12\sum_i\big[t_i U_i^2-\log(1+t_i)\big],
\]
where $t_i$ are the eigenvalues of $B/4$ and $U_i$ are independent
standard normals. Its mean is at most $1/64$ and variance $1/32$, by
$\sum_i t_i^2=1/16$ and $t-\log(1+t)\le t^2/2$ for $t\ge0$.
Discard a draw if either log ratio exceeds $6$. Subtracting these two
unconditional tail probabilities by Chebyshev leaves a joint event of
probability at least
\[
 \frac1{12}\frac1{16}\frac79-\frac{2/32}{(6-1/64)^2}\ge\frac1{512}.
\]
Both endpoint heights are now at most $f_A(X)-\tau/16$.
An independent standard normal $Y$ falls in
$[f_A(X)-\tau/16,f_A(X))$ with conditional probability at least
$\tau 2^{-18}$, since $\tau\le1$ and $\phi>2^{-14}$ on $[-4,4]$.

The two points $(X\pm Z,Y)$ lie in $E_A$ and their midpoint does not.
For any convex competitor $C$, at least one of the three labels must
differ. Put $p=\gamma(E_A\triangle C)$. The midpoint disagrees with
probability $p$. For each endpoint the joint probability of disagreement
and retention is at most $e^6p$ by its unconditional marginal density
bound. Consequently $\tau 2^{-27}\le(1+2e^6)p\le2^{10}p$.
\end{proof}

\subsection{Why the norm bound must grow}\label{sec:capacity}

We prove the necessary bound in Theorem~\ref{thm:family}. The horizontal
halfspace $\{y\ge0\}$ agrees with $E_A$ on a fraction
$1/2+\E[1-\Phi(|f_A(X)|)]$ of the Gaussian measure. It suffices to show
that the centered height lies in $[-1,1]$ with probability at least
$c/(1+K')$. Large positive and negative values alone would not imply
this for an arbitrary function. For a quadratic, a rotation between two
independent inputs has controlled speed with positive probability.

Write $s_A=\|A\|_{\Frob}/\sqrt d\le K'$ and suppose $s_A>0$, since
otherwise the claim is immediate. Put $f=f_A/s_A$.
In an eigenbasis, $f(X)=\sum_i b_i(X_i^2-1)$ with $\sum_i b_i^2=1$.
Then $\E f=0$, $\E f^2=2$ and $\E f^4=12+48\sum_i b_i^4\le60$.
H\"older gives $\E|f|\ge 2^{3/2}/\sqrt{60}$. Each sign has probability
at least $1/60$ by Cauchy--Schwarz, since the means of both parts are
$\E|f|/2$.

Let $G$ be an independent copy of $X$ and $Z=X^\top A G/\|A\|_{\Frob}$.
With probability at least $1/3600-5/256^2>1/7200$, we have
$f(X)>0>f(G)$ and $|f(X)|,|f(G)|,|Z|\le256$, using $\E Z^2=1$.
On this event the function
\[
 f(X\cos t+G\sin t)=f(X)\cos^2t+f(G)\sin^2t+Z\sin(2t)
\]
has a zero in $[0,\pi/2]$ and derivative bounded by $1024$ in absolute
value. On a subinterval of length at least $1/(1024(1+K'))$ about
that zero, possibly clipped at an endpoint, its absolute value is at
most $1/(1+K')$. Average over a uniform angle. Each fixed angle gives
a standard Gaussian vector before restricting to the event. Thus
\[
 \Pr(|f_A(X)|\le1)\ge\frac{2}{7200\pi\cdot1024(1+K')}.
\]
Multiplying by $1-\Phi(1)$ proves the claimed improvement over $1/2$.

\section{Indistinguishable linear measurements}\label{sec:sketch}

The spectral and statistical requirements pull in different directions.
Many negative coefficients must survive in the spectrum, yet their
presence must have little effect on the joint law of a fixed list of
measurements. We construct the coefficients first and compare the
projected laws separately. The normalization $\|A\|_{\Frob}\le\sqrt d$
at distance $2^{-55}$ also gives a bound for testing positive
semidefiniteness. Section~\ref{sec:full} adjusts the spectrum for
every fixed distance below $1/2$.

\subsection{Signed coefficients}

Chen, De, Servedio and Tan~\cite[full paper, Propositions 3.1--3.2]{CDST}
match moments of a nonnegative law and a law with some negative mass
for Boolean monotonicity testing. Here the negative mass must stay
bounded away from zero as the matching order grows. We adapt the square
nodes and factorial estimate from \v{S}palek's dual polynomial for
OR~\cite[Definition 3 and Lemmas 4--5]{Spalek}. Two extra fractional
nodes give enough decay for a uniform second moment bound.

\begin{lemma}\label{lem:atoms}
For each integer $k\ge1$ there are probability laws $U,V$ on $[-1,k^2]$
matching moments through degree $k+2$, both with second moment at most
$16$. The law $U$ is supported on $[0,k^2]$. The law $V$ is supported on
$\{-1\}\cup[0,k^2]$ and gives $-1$ mass at least $1/2048$.
\end{lemma}
\begin{proof}
Let $p$ be the monic polynomial with simple roots
\[
 -1,\quad 0,\quad 1/4,\quad 1/2,\quad 1^2,\quad 2^2,\quad\ldots,\quad k^2 .
\]
Set $w(x)=p'(0)/p'(x)$ at each root. Taking the coefficient of degree
$k+3$ in Lagrange interpolation gives $\sum_x w(x)x^j=0$ for
$0\le j\le k+2$. The signs alternate, with $w(0)=1$. Divide the
positive and absolute negative weights by their common total $S$
to form $U$ and $V$.

Using $\sum_{i\ge1}i^{-2}\le2$ and $-\log(1-u)\le u/(1-u)$ for
$0\le u<1$ gives
\[
 \begin{aligned}
 |w(-1)|&=\tfrac1{15}\prod_{i=1}^k(1+i^{-2})^{-1}
            \ge e^{-2}/15\ge1/120,\\
 |w(1/4)|&=\tfrac85\prod_{i=1}^k(1-1/(4i^2))^{-1}\le\tfrac85e^{2/3}<4,\\
 |w(1/2)|&=\tfrac23\prod_{i=1}^k(1-1/(2i^2))^{-1}\le\tfrac23e^2<6.
 \end{aligned}
\]
For $1\le j\le k$, factoring $|i^2-j^2|$ gives
\[
 \prod_{1\le i\le k,\,i\ne j}\frac{i^2}{|i^2-j^2|}
 =\frac{2(k!)^2}{(k-j)!(k+j)!}\le2,\qquad
 |w(j^2)|\le\frac{2}{(1+j^2)(4j^2-1)(2j^2-1)}\le\frac{2}{3j^6}.
\]
The square nodes therefore contribute at most $4/3$ to either the
absolute mass or its second moment. Hence $1\le S\le16$ and
$\sum_x|w(x)|x^2\le16$, which imply both assertions.
\end{proof}

\subsection{A normalized pair of matrix laws}

For sufficiently large $d$ let $k=\ceil{8\log_2 d}$ and
$m=\lfloor d/4096\rfloor$. In the symmetric matrix space with
Frobenius inner product consider a standard
Gaussian $H$, with independent standard normal coordinates in any
orthonormal basis. Independently draw standard Gaussian columns
$z_i\in\R^d$ and independent coefficients $a_i$, all with law $U$ on
the convex side and $V$ on the far side. Define
\begin{equation}\label{eq:matrix}
 A=\frac{16I+H/\sqrt d}{128}
     +\frac1d\sum_{i=1}^m a_i(z_i z_i^\top-I).
\end{equation}
Both laws are invariant under orthogonal conjugation. We compare them
before conditioning on the following conclusions.

\begin{lemma}\label{lem:matrix}
With probability $1-o(1)$, $\|A\|_{\Frob}\le\sqrt d$ on either side.
With the same probability $A$ is positive definite on the convex side,
and has at least $2^{-25}d$ eigenvalues at most $-1/32$ on the far side.
\end{lemma}
\begin{proof}
The columns of $Z=[z_1\ \cdots\ z_m]$ need not be orthogonal.
A lower singular value bound lets us isolate the negative coefficients
inside their span. We first prove that with probability $1-o(1)$,
\[
 \|H\|_{\op}\le8\sqrt d,\qquad
 \sqrt d/2\le\sigma_{\min}(Z)\le\sigma_{\max}(Z)\le2\sqrt d,
 \qquad\sum_i a_i^2\le64m .
\]
On a $1/4$-net of the unit sphere of size at most $9^d$, each quadratic
form of $H$ is standard normal. Bound their absolute values by $4\sqrt d$
and approximate the maximizing direction, losing at most
$2\|H\|_{\op}/4$. For $Z$ take a $1/8$-net in dimension $m$ of size
at most $17^m$. Both net sizes follow by packing disjoint balls of
half the mesh. For fixed unit $u$, $|Zu|^2$ has law $\chi^2_d$.
The exponential moment $(1-2s)^{-d/2}$ gives each tail at $vd$ a
bound $(ve^{1-v})^{d/2}$ for $v=9/16,25/16$, at most $e^{-d/32}$.
The union bound tends to zero. The upper norm is at most
$(5/4)\sqrt d/(1-1/8)$, so the lower bound is at least
$(3/4-2/8)\sqrt d$. Finally $\Var(a_i^2)\le16k^4=o(m)$, giving the
sum bound by Chebyshev. On the far side the count $r$ of coefficients
equal to $-1$ is at least $m/4096\ge2^{-25}d$ with probability
$1-o(1)$ by Lemma~\ref{lem:atoms} and the binomial variance bound.

In $128A$ the centering correction has magnitude at most
$128\cdot8m/d\le1/4$. The rank terms have Frobenius norm at most
\[
 (128/d)\|Z\|_{\op}^2\Big(\sum_i a_i^2\Big)^{1/2}\le64\sqrt d .
\]
Thus $\|128A\|_{\Frob}\le(16+8+1/4+64)\sqrt d$. On the convex side
the minimum eigenvalue of $128A$ is at least $16-8-1/4$. On the far
side $Z^\top$ maps the column space of $Z$ isomorphically onto $\R^m$.
The inverse image there of the negative coordinate subspace has
dimension $r$ and eliminates every positive rank-one term. For each
unit vector $v$ in this space,
\[
 v^\top(128A)v\le16+8+1/4-(128/d)|Z^\top v|^2
             \le16+8+1/4-32<-4 .
\]
The min--max principle finishes the proof.
\end{proof}

In particular $\|A_-\|_{\Frob}^2\ge2^{-35}d$ on the good far event,
and \eqref{eq:epidist} gives distance at least $2^{-37-35/2}>2^{-55}$.

\subsection{A comparison uniform in the measurement space}

The lengths and mutual angles of the measurement vectors are arbitrary.
As in the reduction to orthonormal rows preceding Theorem~4 of
Li and Woodruff~\cite[full paper]{LW}, we compare laws on the whole
measurement span. Their proof truncates a Gaussian perturbation.
Here the cutoff for each projected perturbation must be independent of
its coefficient to preserve moment cancellation.

Yang~\cite[Sections 2.1 and 4]{Yang} matches low moments of the squared
singular values and adds Gaussian noise while preserving a gap for
multiplicative Schatten norm estimation. Our decision depends on signs.
Even identical singular values are compatible with different answers,
as for $I$ and $\operatorname{diag}(-1,1,\ldots,1)$.

\begin{lemma}\label{lem:sketch}
Let $k=\ceil{8\log_2 d}$, $m=O(d)$, and let $s,L>0$ be fixed.
Consider the two laws of
\[
 H+\frac{s}{\sqrt d}\sum_{i=1}^m a_i(z_i z_i^\top-I)
\]
with the independence above, where the two coefficient laws are
supported on $[-Lk^2,Lk^2]$ and match moments through degree $k$.
For
\[
 b=\frac{d}{64s^2L^2 k^4},\qquad q\le b^2/64 ,
\]
the total variation distance of any $q$ fixed real linear measurements
under the two laws is $o(1)$ uniformly over the list.
\end{lemma}

\begin{proof}
Each linear functional is represented by a symmetric matrix, so the
list factors through orthogonal projection $P$ onto their span. Rank
zero is immediate. In orthonormal coordinates on this span the noise
is standard Gaussian and each shift is $aD(z)$, with $a,z$ independent
and
\[
 R(z)=P(zz^\top-I),\qquad D(z)=(s/\sqrt d)R(z).
\]
Replacing the coefficient laws one at a time leaves a convolution with
the common law of all other shifts. This contracts total variation,
so we have the full Gaussian noise for each one-shift comparison.

We truncate on the column alone. Call $z$ good if
$\|R(z)\|_{\Frob}\le b$. By the Gaussian fourth
moment, $\E(z^\top Tz-\operatorname{tr}T)^2=2$ for each unit Frobenius
direction $T$. Summation over an orthonormal basis gives
$\E\|R(z)\|_{\Frob}^2\le2q$. On the ball of radius $2\sqrt d$,
\[
 \|zz^\top-ww^\top\|_{\Frob}\le(|z|+|w|)|z-w|\le4\sqrt d\,|z-w|.
\]
Extend the norm of $R$ by composing with nearest-point projection
onto this ball. The extension is $4\sqrt d$-Lipschitz, bounded by $5d$,
and agrees with the norm except on a set of probability $e^{-\Omega(d)}$.
Its mean is at most $\sqrt{2q}+5de^{-\Omega(d)}\le b/2$ eventually.
The rotation estimate of Section~\ref{sec:gausstail} gives
\[
 \Pr(z\text{ bad})\le e^{-\Omega(d)}+e^{-\Omega_{s,L}(d/k^8)}
      =o(d^{-2}).
\]
Replace $D(z)$ by $D_0(z)=D(z)\ind_{\{z\text{ good}\}}$.
Coupling costs at most this probability for either law.

We can now exploit the matching moments. For standard Gaussian
measure $\nu$ on the span, translation by $u$
has likelihood ratio $\exp(\langle u,y\rangle-|u|^2/2)$. The inner
product of two such likelihood ratios in $L^2(\nu)$ is
$\exp(\langle u,v\rangle)$. With $\Delta$ the difference of the
coefficient laws and $z,z'$ independent, the squared $L^2(\nu)$
distance between the two mixture likelihood ratios is
\begin{equation}\label{eq:likelihood}
 \E_{z,z'}\iint e^{aa'J}\dd\Delta(a)\dd\Delta(a'),\qquad
 J=\langle D_0(z),D_0(z')\rangle .
\end{equation}
Bounded shifts for each $d$ justify the integrations. Conditional on
$z,z'$, the term of degree $j$ is
$J^j(\int a^j\dd\Delta(a))^2/j!$, zero through degree $k$.
The absolute remainder for the exponential at $h$ is at most
$2^{-k-1}e^{2|h|}$ by its series. Both coefficients can have magnitude
$Lk^2$, so we need a bound on $\E e^{2L^2k^4|J|}$.

Given a good first draw, before truncating the second draw, idempotence
and self-adjointness of $P$ give
\[
 2L^2k^4\langle D(z),D(z')\rangle=z'^\top Mz'-\operatorname{tr}M,
 \qquad M=\frac{2s^2L^2k^4}{d}R(z).
\]
Here $\|M\|_{\Frob}\le1/32$. For $|u|\le1/4$ the power series gives
\begin{equation}\label{eq:logmgf}
 -u-\tfrac12\log(1-2u)\le u^2/(1-2|u|)\le2u^2 .
\end{equation}
Sum over the eigenvalues of either $M$ or $-M$. Each signed exponential
moment of the untruncated quadratic is at most $e^{2\|M\|_{\Frob}^2}$.
Summing the estimates for both signs bounds $e^{|h|}$ by $e^h+e^{-h}$
in expectation. Zeroing a failed second draw can only decrease
$e^{|h|}$.
A bad first draw contributes one. Thus $\E e^{2L^2k^4|J|}\le
2e^{2/32^2}<3$.

The absolute mass of $\Delta$ is at most two, so \eqref{eq:likelihood}
is at most $12\cdot2^{-k-1}$. By Cauchy--Schwarz the one-shift total
variation distance, including both coupling costs, is at most
$\tfrac12\sqrt{12\cdot2^{-k-1}}+2\Pr(z\text{ bad})
=O(d^{-4})+o(d^{-2})$. Summing over $m$ replacements proves the lemma.
\end{proof}

\begin{corollary}\label{cor:sketch}
For symmetric $A$ with $\|A\|_{\Frob}\le\sqrt d$, distinguishing
$A\succeq0$ from $\|A_-\|_{\Frob}^2\ge2^{-35}d$ with probability
at least $2/3$ requires $\Omega(d^2/\log^8 d)$ non-adaptive real
linear measurements in the worst case. Here the list is measurable
in the private seed and the decision is jointly measurable in that
seed and the real observation vector.
\end{corollary}
\begin{proof}
A correct test would have an acceptance gap of at least $1/3$ on the
two laws conditioned on the conclusions of Lemma~\ref{lem:matrix}.
Before conditioning, subtracting the deterministic term in
\eqref{eq:matrix} and multiplying by $128\sqrt d$ puts the observations
in Lemma~\ref{lem:sketch} with $s=128,L=1$. Conditioning on an event
of probability $1-\alpha$ costs $\alpha$ in total variation before
observation and at most $\alpha$ afterwards. The gap is therefore
$o(1)$ uniformly over fixed lists, hence also after averaging over
the private seed.
\end{proof}

\section{\texorpdfstring{F\kern0.04em rom}{From} measurements to membership transcripts}\label{sec:paths}

The lower bounds use two different features of a transcript. A two-sided
tester may use the entire distribution of labels. For a one-sided tester
we can instead ask which transcripts are even eligible for rejection.

\subsection{The block and the trace}

A bit at $(x,y)$ is the comparison
\begin{equation}\label{eq:bitquad}
 \langle A,xx^\top-I\rangle\le\sqrt d\,y .
\end{equation}
At bounded depth the conditioned laws above give
the non-adaptive two-sided lower bound at $0<\eps\le2^{-55}$. To allow
adaptivity we adapt the bilinear-query simulation of
NSW~\cite[full paper, Lemma 14]{NSW} to centered threshold comparisons.

\begin{lemma}\label{lem:block}
For any conjugation-invariant law of $A$, a deterministic membership
tree of depth $h\le d$ on $E_A$ can be simulated in distribution using
only $\operatorname{tr}A$ and the leading $h\times h$ principal block.
The simulation map is the same for every such law.
\end{lemma}
\begin{proof}
The simulator records the original query locations at the visited
nodes. It maintains an orthonormal basis of the horizontal span in order
of first independent appearance. For the next vector it forms the
coordinates in this basis, appending the length of the orthogonal
residual if nonzero. It pads with zeros to length $h$ and uses these
coordinates only to compute the answer in \eqref{eq:bitquad} from the
block and trace. Zero and dependent vectors add no coordinates.

On a fixed root-to-leaf path all original vectors are deterministic.
Extending the path basis to a full orthonormal basis shows that one
orthogonal map takes every vector on the path to its simulated vector
padded to dimension $d$. The event of reaching this leaf is the
conjunction of its weak or strict comparisons. The vertical coordinates
and the trace are unchanged. Conjugation invariance gives this
conjunction exactly the same probability in both experiments.
This holds for every leaf, including early stops, and hence for the
transcript law.
\end{proof}

For $h\le c'd/k^4$ with sufficiently small $c'>0$ the
$1+h(h+1)/2$ measurements fit Lemma~\ref{lem:sketch}. Conditioning
preserves conjugation invariance. Apply data processing once to the
block and trace, then average over the seed. Indeed the hard inputs
are closed, their comparisons are Borel in the matrix and query, and
the assumed seed measurability gives joint measurability by induction
on finite histories. This proves the adaptive two-sided obstruction
for the normalized family. The reduction concerns membership queries,
without any assertion for arbitrary adaptive linear measurements.

\subsection{A necessary pair for every one-sided rejection}\label{sec:polytope}

A consistent finite list has a convex witness from a countable
collection. If there are no positives, the empty set suffices.
Otherwise the compact positive hull has positive distance from the
finite set of negatives, when nonempty. Around each positive there
is a closed rational box of diameter strictly below this distance. Every convex combination of box
vertices lies within the largest box diameter of a convex combination
of the original positives. Thus their rational polytope excludes the
negatives. With no negatives one large rational box
suffices. These polytopes and the empty set are compact.

For each witness, perfect completeness excludes a null set of seeds.
Taking the countable union gives a single exceptional null set.
Outside it a consistent terminating transcript cannot reject, since
on that witness the same seed gives the same queries and decision.
This uses completeness on every convex input, or every compact convex
input in the compact problem. Completeness only on convex quadratic
epigraphs would not justify this step.

For positive queries $(x_i,y_i)$, convex weights $\lambda_i$ and
$\bar x=\sum_i\lambda_i x_i$, expansion gives
\begin{equation}\label{eq:pairquad}
 \sum_i\lambda_i f_A(x_i)-f_A(\bar x)=
 \frac1{\sqrt d}\sum_{i<j}\lambda_i\lambda_j
      (x_i-x_j)^\top A(x_i-x_j).
\end{equation}
If all pair terms are nonnegative, then $\sum_i\lambda_i y_i\ge
f_A(\bar x)$, so the entire positive hull belongs to $E_A$. Thus
a negative pair is necessary even for a certificate using many points.

For the normalized example, rotate a diagonal matrix with
$r=\lfloor d/4\rfloor$ entries $-1$ and all others $+1$ by a uniform
orthogonal map. Lemma~\ref{lem:epidist} gives distance at least
$2^{-37}\sqrt{r/d}>2^{-55}$ for large $d$. For fixed $u\ne0$,
normalize a Gaussian vector to represent its rotated direction.
Exponential Markov at parameter $-1/8$ for the signed sum of squares
gives
\[
 \Pr(u^\top Au<0)\le (5/4)^{-(d-r)/2}(3/4)^{-r/2}
             \le(375/256)^{-d/8}.
\]
Zero differences cannot be negative. More generally, if every fixed
difference has probability at most $p_d$ of negativity, a list of
$q$ locations can reject with probability at most $q^2p_d$ averaged
over rotations and seeds. At fixed seed an adaptive binary tree of
depth $h$ has fewer than $2^h$ query nodes. Taking all pairs of
nodes before seeing any answers bounds rejection by $4^hp_d$.
Thus $p_d=e^{-\Omega(d)}$ suffices for both one-sided lower bounds.
We convert these depth bounds to expected costs after extending
the distance range.

\section{Every fixed distance below one half}\label{sec:full}

The normalized construction puts a small fixed fraction of the
spectral energy in negative directions. To obtain distance close to
$1/2$, we arrange that on the far side nearly all the energy comes
from a negative projection. The epigraph then resembles the exterior
of a cylinder.

\subsection{A ball viewed from a shifted origin}

For a convex set containing the origin, the ball correlation inequality
of Lim and Luo~\cite[preprint, Theorem 1.1]{LimLuo} applies to centered
balls under laws with continuous strictly positive radial density.
The origin hypothesis matters.
A halfspace lying wholly outside the ball violates the same inequality.
We need a uniform asymptotic statement allowing arbitrary competitors.

\begin{lemma}\label{lem:outside}
For $D_r=\{x\in\R^r:|x|^2\ge r\}$,
\[
 \inf_{C\text{ convex}}\gamma_r(C\triangle D_r)\longrightarrow1/2
 \qquad (r\to\infty).
\]
The same conclusion holds for $D(P)=\{(x,y):|Px|^2\ge r\}$ for
orthogonal projections $P$ of rank $r$ in any horizontal dimension
$d\ge r$.
\end{lemma}
\begin{proof}
The central limit theorem for a sum of squared standard normals gives
$\gamma_r(D_r)\to1/2$, so the empty competitor suffices for the upper
bound. Any sequence beating $1/2$ by a fixed amount along a subsequence
must have mass bounded below by some $p>0$ there. Closure preserves
mass. Let $b$ be the nearest point of $C$ to zero. If $b\ne0$,
the supporting halfspace $b\cdot x\ge|b|^2$ has Gaussian mass at least
$p$, so $|b|$ stays bounded.

For standard Gaussian $X$, write $X-b=RU$ with $R\ge0$ and $|U|=1$.
Then
\[
 |X|^2-R^2=2b\cdot X-|b|^2=O_{\Pr}(1).
\]
For any fixed window width the probability that $|X|^2$ lies that
close to $r$ tends to zero by the central limit theorem. Tightness
of $|X|^2-R^2$ lets us then send the width to infinity. Thus $D_r$
differs from $\{R\ge\sqrt r\}$ with probability $o(1)$. Also $R/\sqrt r\to1$ and
$h=b\cdot U=(b\cdot X-|b|^2)/R\to0$ in probability.

The polar Jacobian $R^{r-1}$ shows that, given $U$, the law of $R$
is the ordinary chi law tilted by $\exp(-h(R-\sqrt r))$ and normalized.
For an ordinary chi radius $W$, $\E|W-\sqrt r|\le
\E|W^2-r|/\sqrt r\le\sqrt2$. Applying Section~\ref{sec:gausstail}
to the norm and its negative shows that $|W-\sqrt r|$ has uniformly
bounded exponential moments at every fixed parameter. Hence for
$|h|\le1$,
\[
 \E|e^{-h(W-\sqrt r)}-1|
 \le |h|\E\big[|W-\sqrt r|e^{|W-\sqrt r|}\big]=O(|h|).
\]
For small $|h|$ the normalizer is at least $1/2$, so the tilt changes
any probability by $O(|h|)$. It follows that
$q(U)=\Pr(R\ge\sqrt r\mid U)$ tends to $1/2$ in probability and in
$L^1$, using the ordinary chi-square limit and $0\le q\le1$.

Along a ray from $b$ the section of $C$ is an initial interval.
Conditional on $U$, its indicator has nonpositive covariance with
$\ind_{\{R\ge\sqrt r\}}$ by taking the product of differences at two
independent radii. Therefore
\[
 \Pr(X\in C,\ R\ge\sqrt r)\le\E[\Pr(X\in C\mid U)q(U)]
 \le\gamma_r(C)/2+o(1).
\]
Subtract twice the intersection from the sum of the masses. This
excludes the proposed subsequence and gives uniformity over $C$.
For a cylinder condition on the orthogonal complement and $y$.
Each section of a convex competitor remains convex, so the same
uniform lower bound applies.
\end{proof}

\subsection{Approximating the exterior}

Fix $0<\eps<1/2$ and put
\[
 \Delta=1/2-\eps,\qquad t=(\Delta/1024)^3,\qquad K=2048/\Delta.
\]
In particular $0<t\le1/1024$. If $B$ is symmetric and $P$ is a
rank-$r$ orthogonal projection satisfying
\begin{equation}\label{eq:closeproj}
 r\ge t^2 d/128,\qquad \|B+P\|_{\Frob}\le200\sqrt t\,\sqrt r,
\end{equation}
let $A=B/\zeta$, where $\zeta>0$ satisfies
$\zeta\sqrt{d/r}\le\Delta/16$. Then
$d_\gamma(E_A,\Cvx)\ge\eps+\Delta/2$ for all sufficiently large $d$.
The point is to keep the vertical Gaussian separate from the error in
the quadratic form. At independent standard Gaussians $X,Y$, membership
is equivalent to
\[
 |PX|^2-r\ \ge\ Q-\zeta\sqrt d\,Y,\qquad
 Q=X^\top(B+P)X-\operatorname{tr}(B+P).
\]
Here $\E Q^2=2\|B+P\|_{\Frob}^2\le80000tr$. A disagreement with $D(P)$
requires either $|Q|>\Delta\sqrt r/16$ or
\[
 \big||PX|^2-r\big|/\sqrt r\le(\Delta/16)(1+|Y|).
\]
The first probability is at most $80000\cdot256t/\Delta^2<\Delta/16$.
For the second, condition on $Y$. The centered chi-square variable
on the left before taking absolute values converges to $N(0,2)$,
whose density is below $1/2$. Dominated convergence bounds the
probability by $\Delta(1+\E|Y|)/16+o(1)\le\Delta/8+o(1)$.
The estimate is uniform since the rank tends uniformly to infinity.
Thus $\gamma(E_A\triangle D(P))\le3\Delta/16+o(1)$. Apply
Lemma~\ref{lem:outside} and the triangle inequality.

\subsection{\texorpdfstring{T\kern0.04em wo}{Two}-sided testing at the new scale}

To concentrate the negative energy we move the square nodes out by
a factor $1/t$. With the same $k$, the interpolation of
Lemma~\ref{lem:atoms} now uses the nodes
\[
 -1,\quad 0,\quad t,\quad 1,\quad 1^2/t,\quad 2^2/t,\quad\ldots,\quad k^2/t .
\]
Write $U,V$ for the new laws. The signs at the first four nodes are
$-,+,-,+$. The positive node at $1$ is absent from $V$, which keeps
the positive energy on the far side small. With the same normalization
$w(0)=1$, the product estimates are
\[
 \begin{aligned}
 t/8&\le |w(-1)|=\frac{t}{2(1+t)}\prod_{i=1}^k(1+t/i^2)^{-1}\le t,\\
 |w(t)|&=(1-t^2)^{-1}\prod_{i=1}^k(1-t^2/i^2)^{-1}\le2,\\
 |w(1)|&=\frac{t}{2(1-t)}\prod_{i=1}^k(1-t/i^2)^{-1}\le2t .
 \end{aligned}
\]
Here we used the logarithm bounds of Lemma~\ref{lem:atoms}. For
$x=j^2/t$ the factorial ratio there gives
\[
 |w(x)|\le\frac{2t}{(1+x)(x-t)(x-1)}\le8t/x^3 .
\]
These nodes contribute at most $16t^2$ to the unnormalized second
moment. Consequently $1\le S\le4$ and for either law
$\E|a|\le8t$, $\E a^2\le4t$. Also
$\Pr_V(a=-1)\ge t/32$ and $\E_V[(a_+)^2]\le18t^2$.

For $m=\lfloor td\rfloor$ and the independent variables of
\eqref{eq:matrix} with these new coefficients, put
\[
 B=32t^2I+t^2H/\sqrt d+\frac1d\sum_{i=1}^m a_i(z_i z_i^\top-I),
 \quad A=B/\zeta,\quad \zeta=\Delta t/256 .
\]
With probability $1-o(1)$ on both sides,
\[
 \|H\|_{\op}\le8\sqrt d,\quad
 \|Z^\top Z/d-I\|_{\op}\le16\sqrt t,\quad
 \sum_i|a_i|\le16tm,\quad\sum_i a_i^2\le8tm .
\]
On the far side also require
\[
 r=\#\{i:a_i=-1\}\ge tm/64\ge t^2d/128,\qquad
 \sum_i(a_i)_+^2\le32t^2m .
\]
The coefficient estimates follow from Chebyshev using fourth moments
$O_t(k^4)$ and the binomial variance bound. For the Gram estimate use
$\Pr(|\chi_d^2/d-1|>u)\le2e^{-du^2/8}$ at $u=8\sqrt t\le1/2$.
This follows from the exponential moment as in Lemma~\ref{lem:matrix},
using $u-\log(1+u)\ge u^2/4$ and $-u-\log(1-u)\ge u^2/2$.
A $1/4$-net costs at most $2\cdot9^m e^{-8dt}=o(1)$ in failure
probability, and passage to the sphere loses a factor of two.

The scalar correction has magnitude at most $16t^2$. On the convex
side $B$ is positive definite since $32-8-16>0$. Using
$\|Z\|_{\op}^2/d\le2$ gives on both sides
\[
 \|B\|_{\Frob}\le56t^2\sqrt d+2\sqrt{8tm}\le8t\sqrt d.
\]
Hence $\|A\|_{\Frob}\le K\sqrt d$, and on the far side
$\zeta\sqrt{d/r}\le\Delta\sqrt{128}/256<\Delta/16$.
For the negative columns $Z_-$
on the far side let $P$ project onto their span. Restricting the Gram
estimate gives rank $r$ and
$\|Z_-Z_-^\top/d-P\|_{\Frob}\le16\sqrt t\sqrt r$. The positive
terms cost at most $2\sqrt{32t^2m}$ in Frobenius norm. Thus
\[
 \|B+P\|_{\Frob}/\sqrt r\le56\sqrt{128}\,t
     +2\sqrt{32\cdot128t}+16\sqrt t\le200\sqrt t,
\]
as needed for \eqref{eq:closeproj}.

For the measurement comparison form $(\zeta A-32t^2I)\sqrt d/t^2$.
This known invertible affine rescaling works for every fixed list. In
Lemma~\ref{lem:sketch} the parameters are $s=t^{-2}$ and $L=t^{-1}$.
The multiplier of $R(z)$ in the likelihood calculation is
$2k^4/(t^6d)$, so $b=t^6d/(64k^4)$ again gives the cutoff $1/32$.
Condition on the indicated good events of the generating variables.
They are invariant under simultaneous rotation of the columns and
conjugation of $H$, and conditioning costs $o(1)$ in total variation.
The argument of Section~\ref{sec:paths} now applies with constants
depending on $\eps$.

\subsection{One-sided testing, compactness and expected costs}

For the one-sided bounds take $r=\lfloor td\rfloor$, a uniformly
rotated rank-$r$ projection $P$, $B=2tI-P$ and $A=B/\zeta$ with
$\zeta=\Delta\sqrt t/256$. Then $r\ge td/2$ eventually,
$\zeta\sqrt{d/r}\le\Delta\sqrt{2}/256$ and
$\|B+P\|_{\Frob}=2t\sqrt d$, so \eqref{eq:closeproj} holds.
Also $\|B\|_{\Frob}\le(2t+\sqrt t)\sqrt d\le 2\sqrt{td}$,
giving $\|A\|_{\Frob}\le K\sqrt d$.
For fixed $u\ne0$, negativity of $u^\top Au$ requires
$|Pu|^2/|u|^2>2t$. This ratio has the law of the sum of the first
$r$ squared standard normal coordinates divided by the sum of all
$d$. Except with probability $\exp(-\Omega_t(d))$, the numerator
is at most $3r/2$ and the denominator at least $3d/4$, which precludes
negativity. Independence between the two sums is unnecessary.
Equation~\eqref{eq:pairquad} and the list and tree bounds now give
vanishing rejection probability at cutoffs $\exp(c_\eps d)$ and
$c_\eps d$, respectively, for sufficiently small $c_\eps>0$.

\begin{proof}[Completion of Theorem~\ref{thm:lower} and the lower bounds
in Theorem~\ref{thm:family}]
For the compact problem intersect the hard inputs with the closed ball
of radius $2\sqrt n$. Convexity on the convex side is preserved, and
the lost mass is $o(1)$, covered by the $\Delta/2$ distance margin.
Outside the ball the answer is deterministically zero. Inside, the same
comparisons apply. The hull of positive queries stays inside the ball,
so the one-sided argument still works. Its countable witnesses are
compact as required.

At each of the four cutoffs, rounded down to an integer, truncate
before the first excess query and accept on truncation. If the
worst-case expected cost on promised inputs were at most one twelfth
of the cutoff, Markov's inequality would cost at most $1/12$ in far
rejection probability. Convex acceptance can only increase. The
two-sided gap would remain at least $1/4$, contradicting the $o(1)$
comparison. Perfect completeness would be preserved with far rejection
at least $7/12$, contradicting the one-sided bound. A non-adaptive
prefix remains fixed by the seed even with early stopping. Since
$d=n-1$ and $k=\Theta(\log n)$, these are the stated rates.
\end{proof}

\section{Testing centered quadratic epigraphs with a known axis}\label{sec:family}

A membership bit on this family compares a quadratic to a chosen
height. We can estimate the whole matrix from independent bits or
adaptively follow a descent direction without learning the matrix.
The second method finds a midpoint certificate using only linearly
many comparisons.

For $S=E_A\in\mathcal E_K$, querying $(x,cy)$ implements membership
in $E_{A/c}$ at $(x,y)$. One common scale $c$, uniform on $[K,2K]$,
is independent of the other draws. Trials are independent given $c$.
This invertible linear change preserves
convexity and certificates. We use the distance upper bound in
Lemma~\ref{lem:epidist} \emph{before} scaling. A far input has
$\|A_-\|_{\Frob}\ge\eps\sqrt d$. Thus, renaming $A/c$ as $A$,
it suffices to work under
\begin{equation}\label{eq:normalized}
 \|A\|_{\Frob}\le\sqrt d,\qquad
 \|A_-\|_{\Frob}\ge\alpha\sqrt d\ \text{on the far side},
 \qquad \alpha=\eps/(2K).
\end{equation}
We only transfer the spectral gap. Gaussian distance may change.
All bounds below hold for fixed $\alpha$ and sufficiently large $d$.

\subsection{\texorpdfstring{T\kern0.04em wo}{Two} non-adaptive lists}

\paragraph{\texorpdfstring{T\kern0.04em wo}{Two}-sided estimation.}
Let $X\in\R^d$ be standard Gaussian and $Y$ independent with density
$p(y)=1/(2(1+|y|)^2)$. One bit in the scaled coordinates gives
\[
 U=\frac{\ind_{\{Y\ge0\}}-\ind_{E_A}(X,Y)}{p(Y)},
 \qquad M=U(XX^\top-I)/2 .
\]
Integrating the signed interval between $0$ and $f_A(X)$ gives
$\E[U\mid X]=f_A(X)$. The Gaussian fourth moment then gives
$\E M=A/\sqrt d$. Also $\E[U^4\mid X]\le8(1+|f_A(X)|)^7$ by
integrating $p^{-3}$ over this interval. In the eigenbasis,
$f_A(X)=\sum_i b_i(X_i^2-1)$ with $\sum_i b_i^2\le1$. By
\eqref{eq:logmgf}, at either parameter $\pm1/4$ the log moment
generating function is at most $2\sum_i(b_i/4)^2$. The seventh
absolute moment is therefore bounded uniformly. Since
$\E\|XX^\top-I\|_{\Frob}^4=O(d^4)$, Cauchy--Schwarz yields
$\E\|M\|_{\Frob}^2=O(d^2)$.

Average $\ceil{C d^2/\alpha^2}$ independent observations for a
sufficiently large absolute $C$. The expected squared error of the
average is $O(\alpha^2/C)$, so with probability at least $2/3$ the
Frobenius error is at most $\alpha/4$. Diagonalize to within a further
$\alpha/8$ by the rotations of Section~\ref{sec:flags}. Reject when
the norm of the negative diagonal part exceeds $\alpha/2$.
Frobenius distance to the positive semidefinite cone is 1-Lipschitz
and equals the norm of the negative part. The target distance is zero
for convex family members and at least $\alpha$ on the far side.

\paragraph{A one-sided list.}
Query $(0,-2\sqrt d)$ and pairs $(\pm Ru,-2\sqrt d)$ with independent
uniform unit directions $u$ and radii $R$ uniform on
$[4\sqrt{d/\alpha},8\sqrt{d/\alpha}]$. Reject only if two positive
endpoints have the queried negative midpoint. Since
$|\operatorname{tr}A|\le d$, the midpoint is negative on the family.
A direction with $u^\top Au\le-\alpha/2$ makes both endpoints positive.

On the far side some eigenvalue $\lambda_1$ is at most $-\alpha$.
Generate $u$ by normalizing a standard Gaussian $G$ in the eigenbasis.
Require
$|G_i|\le\sqrt\alpha$ for every $i>1$ and $G_1^2\ge 8d$.
The first event has probability at least $(c\sqrt\alpha)^{d-1}$
for an absolute $c>0$, since $0<\alpha\le1$. The second is independent
and has probability $\exp(-O(d))$ by integrating the density over
a unit interval. Since $\sum_i|\lambda_i|\le d$, these events imply
\[
 G^\top AG\le-\alpha G_1^2+\alpha d
 \le -\tfrac{\alpha}{2}(G_1^2+\alpha d)
 \le -\tfrac{\alpha}{2}|G|^2 .
\]
Thus $\exp(O(d\log(2/\alpha)))$ independent pairs suffice for success
at least $2/3$.

\subsection{Directional descent using comparisons}\label{sec:descent}

The random directional step of NSW~\cite[full paper, Section 2.1]{NSW}
uses a bilinear form. To implement a step with comparisons while
controlling bias and cost, we round the
two displaced heights on independent shifted grids and reuse the
last center estimate as the reference for the next search.

Put $F(x)=\sqrt d\,f_A(x)=x^\top Ax-\operatorname{tr} A$.
A query at $(x,z/\sqrt d)$ compares $F(x)$ to $z$. Fix
\[
 \begin{gathered}
 \rho=\alpha^2,\qquad H=2^{14},\qquad\eta=2^{-32},
 \qquad\delta^2=\rho/(4096H),\\
 N=\ceil{64Hd/(\eta\rho)},\quad S_0=8d/\eta,\quad
 D=N+S_0+d+1,\\
 l_\delta=\ceil{\log_2(1/\delta)},\qquad B=\ceil{200D(1+l_\delta)}.
 \end{gathered}
\]
For the chosen scale run $50$ independent trials, each capped at $B$ queries. When a call
would exceed the cap, end that trial without rejecting. Accept if no
trial rejects. A trial starts from a standard Gaussian $x_0$ and
performs the following operations for $t=0,\ldots,N$.

\begin{enumerate}
\item \emph{Test for a hit before any new center search.}
Query whether $F(x_t)\le-2d$. On a hit check that $(\pm x_t,-2\sqrt d)$
are positive and $(0,-2\sqrt d)$ is negative. Reject only with these
three labels, and end the trial in either case. If there is no hit and
$t=N$, end the trial.
\item Estimate $F(x_t)$ to within $\delta$ by the grid search below,
starting at reference zero for $t=0$ and at the previous stored center
estimate otherwise. Store this estimate. Draw an independent
$g_t\sim N(0,I_d/d)$. With $x=x_t,g=g_t$, the quantities below are
for the analysis only. The oracle supplies neither of them directly.
\[
 a_t=g^\top Ag,\qquad b_t=g^\top Ax
      =\big(F(x+g)-F(x-g)\big)/4 .
\]
Estimate $F(x+g)$ and $F(x-g)$ on fresh grids, both with the current
center estimate as reference. Substitute the results in the difference
formula to get $\widehat b_t$.
\item Set $x_{t+1}=x_t-\eta\widehat b_t g_t$.
\end{enumerate}

A hit on the family always gives the required three labels, by
evenness and the trace bound. On any convex set rejection is impossible.
Each comparison or certificate check above denotes an actual membership
query, even if there is no threshold on the vertical line.

\paragraph{Grid search.}
Each search uses a fresh grid $\xi+\delta\mathbb Z$ with $\xi$
uniform on $[0,\delta)$. It returns the greatest grid point strictly
below $F(z)$ plus $\delta/2$. The remainder from the
lower grid point is uniform on $(0,\delta]$ up to null events. For
the ideal uncapped searches on a quadratic, conditional on the past
and $g_t$ the error $e_t=\widehat b_t-b_t$ has mean zero and
$|e_t|\le\delta/4\le\delta$.

The first comparison is at the grid point nearest the reference $r$,
with a fixed tie rule. Probes in the indicated direction at distances
$1,2,4,\ldots$ grid steps bracket $F(z)$. Bisection on the integer
indices then locates the desired point. Put $w=|F(z)-r|/\delta$. The initial point is within
$w+1/2$ steps of the target. If the first bracket is found at distance
$2^j$, then $j\le\ceil{\log_2(w+2)}$, also when a probe equals the
target. The initial comparison, at most $j+1$ probes and at most
$j$ bisections cost at most
\begin{equation}\label{eq:gridcost}
 2j+2\le8+2\log_2(1+w)\le8+2l_\delta+3|F(z)-r| .
\end{equation}
The last inequality uses $\delta\le1$ to separate the cost of precision
from that of moving the reference. The deterministic cap also terminates any unsuccessful search on an
input outside the family.

Measurability on arbitrary convex inputs requires some care.
The continuous scaling and radii avoid possible exceptional traces on
fixed spheres or hyperplanes. In the list test every endpoint has a
density, and the midpoint belongs to a fixed vertical line, where a
convex set cuts out an interval. For descent fix a finite bit history
and all directions and grid shifts. At that history every proposed
horizontal point other than the origin is a translate of $x_0$ or
$-x_0$, since the grid indices and updates are fixed along the history.
The vertical level before multiplying by $c$ is nonzero almost surely,
including at grid probes. Before restricting to the history, $x_0$ and
$c$ thus give the proposed point a density. The queries at the origin
again use a line. Taking the union over histories justifies all
comparisons for completed-measurable convex sets. The family inputs
themselves are closed.

\subsection{Accounting for a possible overshoot}

The step that first crosses the threshold may have large energy.
We bound its two displaced searches separately by their logarithmic
cost. The analysis follows the uncapped recursion even past a hit,
so the rounding law is never conditioned on finishing within budget.
Put $v_t=|Ax_t|^2/d$ and $T=\|A_-\|_{\Frob}^2$.
Except with probability $o(1)$,
\[
 |F(x_0)|\le d,\quad |x_0|\le2\sqrt d,\quad
 |a_t|\le2,\quad |g_t|\le2\qquad(0\le t<N).
\]
Indeed $\E F(x_0)^2\le2d$, and $\sqrt d(a_t-\operatorname{tr}(A)/d)$
has the same law as $f_A(X)$ for standard Gaussian $X$. Its exponential
tail and the chi-square norm tails give the claim by a union bound
over $N=O_\alpha(d)$ steps.

On this event, substitution and $2|b_t e_t|\le b_t^2/2+2\delta^2$
give, with $\Delta_t=F(x_{t+1})-F(x_t)$,
\begin{equation}\label{eq:descent}
 \begin{aligned}
 \Delta_t&=-2\eta b_t\widehat b_t+\eta^2 a_t\widehat b_t^2
          \le-\eta b_t^2+3\eta\delta^2,\\
 |\Delta_t|&\le4\eta(b_t^2+\delta^2).
 \end{aligned}
\end{equation}
The ceiling in $N$ gives $N\delta^2\le d/(32\eta)$. Sum only over
the initial steps whose destinations are still above $-2d$, excluding
any step entering the first hit. Telescoping gives
$\sum b_t^2\le3d/\eta+3N\delta^2\le S_0$ for those steps, hence
for the entire $N$-step recursion if there is no hit.

The center searches have total reference error at most
$d+N\delta+4\eta(S_0+N\delta^2)\le2D$. This includes the starting
center of the step entering a hit, since its reference depends only
on the preceding steps. A hit itself triggers no new center search.
Each displaced value differs from its reference by at most
$\delta+2+2|b_t|\le4+b_t^2$. For steps ending above the threshold
these errors sum to at most $8N+2S_0\le8D$. The linear bound in
\eqref{eq:gridcost} covers all these searches.

Only the two displaced searches on a step entering the first hit
remain. At its starting point $2\sum_{j<t}|b_j|\le N+S_0$, so
\[
 |x_t|\le2\sqrt d+2\eta\sum_{j<t}(|b_j|+\delta)\le6D,\qquad
 |b_t|\le12D^2
\]
by $\|A\|_{\op}\le\sqrt d$. The logarithmic bound for these two
searches is $16+4\log_2(1+27D^2/\delta)$ calls.
Counting at most $3(N+1)$
searches, $N+1$ hit tests and three certificate calls gives the
conservative bound
\[
 \begin{aligned}
 &(24+6l_\delta)(N+1)+30D+16+4(5+2D+l_\delta)+N+4\\
 &\hspace{20mm}\le200D(1+l_\delta).
 \end{aligned}
\]
Here $\log_2(1+27D^2/\delta)\le5+2\log_2 D+l_\delta
\le5+2D+l_\delta$.
Thus the cap preserves any first hit, including at times $0$ and $N$,
on the stated event.

\subsection{Why the descent finds a hit}

Let $\mathcal F_t$ contain the history of the uncapped recursion
through $x_t$, before drawing $g_t$. Conditional on $\mathcal F_t$,
$b_t$ is centered Gaussian with variance $v_t$. Thus
\[
 M_N=\exp\left(-\sum_{t<N} b_t^2/(2S_0)\right)
      \prod_{t<N}(1+v_t/S_0)^{1/2}
\]
has expectation one by successive conditional expectations, also when
some $v_t=0$. Before the square root the product dominates
$1+\sum_{t<N}v_t/S_0$. Markov's inequality gives
\begin{equation}\label{eq:predict}
 \Pr\left(\sum_{t<N} b_t^2\le S_0,\ \sum_{t<N}v_t>HS_0\right)
 \le e^{1/2}/\sqrt{1+H}<1/64 .
\end{equation}
On no hit, apart from this event and the $o(1)$ loss above,
$\sum_{t<N}v_t\le HS_0$.

It remains to see why this small sum is unlikely when the initialization
has substantial negative energy. Write $C=A_-$, $R=I+\eta C/d$ and
$W_t=R^{-t}Cx_t$. The inverse power removes the expected growth in
each negative eigenspace. By unbiased rounding,
$\E[\widehat b_tg_t\mid\mathcal F_t]=Ax_t/d$. Since $CA=-C^2$,
\[
 W_{t+1}-W_t=-\eta R^{-t-1}C(\widehat b_t g_t-Ax_t/d)
\]
has conditional mean zero. Its conditional second moment is at most
\begin{equation}\label{eq:driftinc}
 \eta^2\E[\widehat b_t^2|Cg_t|^2\mid\mathcal F_t]
       \le(\eta^2 T/d)(3v_t+\delta^2).
\end{equation}
Indeed $\|R^{-t-1}\|_{\op}\le1$ and subtracting the conditional
mean decreases the second moment. Given $g_t$ and the past, rounding
removes the mixed term. We have $\E|Cg_t|^2=T/d$, and the Gaussian
fourth moment gives
\[
 \E[b_t^2|Cg_t|^2\mid\mathcal F_t]
 =(T|Ax_t|^2+2|CAx_t|^2)/d^2\le3Tv_t/d .
\]

To bound the accumulated noise before the energy budget is exceeded,
we introduce the predictable indicator and stopped sum
\[
 I_t=\ind_{\{\sum_{j=0}^{t}v_j\le HS_0\}},\qquad
 Z_u=\sum_{t<u} I_t(W_{t+1}-W_t).
\]
The decision for increment $t$ includes $v_t$ and is made before
$g_t$. Once $I_t$ vanishes it remains zero. By orthogonality and
\eqref{eq:driftinc}, $\E|Z_N|^2\le(\eta^2 T/d)(3HS_0+N\delta^2)$.
The same bound holds after stopping again on first reaching norm
$\sqrt T/4$, since the additional indicator is predictable. Hence
for $T>0$,
\begin{equation}\label{eq:maximal}
 \Pr\left(\max_{u\le N}|Z_u|\ge\sqrt T/4\right)
 \le(16\eta^2/d)(3HS_0+N\delta^2)
 \le16\eta(24H+1/32)<1/256.
\end{equation}

\begin{proof}[Completion of Theorem~\ref{thm:family}]
On the far side $T\ge\rho d$. Initially
$\E|W_0|^2=T$ and $\E|W_0|^4=T^2+2\operatorname{tr}C^4\le3T^2$.
Thus $|W_0|^2\ge T/2$ with probability at least $1/12$ by
Cauchy--Schwarz. Suppose this holds, the exceptional events above
do not occur, and there is no hit. Then every $I_t=1$, and
\[
 |Ax_t|\ge|Cx_t|\ge|W_t|\ge(1/\sqrt2-1/4)\sqrt T>\sqrt{T/8}.
\]
It follows that $\sum_{t<N}v_t>N\rho/8\ge HS_0$, a contradiction.
By \eqref{eq:predict} and \eqref{eq:maximal} a capped trial succeeds
with probability at least $1/12-1/64-1/256-o(1)>1/24$. Conditional
on any chosen scale, $50$ independent trials fail with probability
at most $(23/24)^{50}<1/3$. Their total cost is at most $50B=
O(d\alpha^{-2}\log(2/\alpha))=O_\eps(n)$. This one-sided test also suffices for
the adaptive two-sided row. Together with the two lists this proves
the remaining upper bounds.
\end{proof}

\section{Independent labeled samples}\label{sec:passive}

A passive tester receives successive independent $X_i\sim\gamma$ with
their labels. Every example counts, including any that the tester
discards. It may stop after seeing any prefix. It cannot prescribe two
query directions in advance. For $n\ge2$ the directions are almost surely
distinct.

The three coefficients below reflect three geometric requirements.
Alternating shells force a positive close in direction to a negative,
with other positives canceling the transverse error. A radius that varies
smoothly with one coordinate forces a second close positive. For general
inputs we prove an upper bound by requiring the hull to cover almost
all positive mass. In each case the tester itself
looks only for a negative in that hull.

\begin{theorem}[One-sided sample complexity]\label{thm:passive}
Write $q_{\rm all}$ for the infimum of worst-case expected sample
sizes of one-sided testers. Write $q_{\rm radial}$ for the cost when
the far inputs depend only on $|x|$. More generally let $q_r$ denote
the cost when the far inputs depend only on $(z,|u|)$ in some
orthogonal coordinates $x=(z,u)\in\R^r\times\R^{n-r}$, for fixed
$r\ge1$. The subspace is unknown and may depend on the input.
In all three problems perfect acceptance is required on every convex set.
For fixed $0<\eps<1/2$,
\begin{align*}
 \tfrac3{16}n\log n-O_\eps(n)
 &\le\log q_{\rm all}(n,\eps)\le\tfrac14 n\log n+O_\eps(n),\\
 \log q_r(n,\eps)&=\tfrac3{16}n\log n+O_{\eps,r}(n),\\
 \log q_{\rm radial}(n,\eps)&=\tfrac16 n\log n+O_\eps(n).
\end{align*}
The upper bounds use a fixed number of samples. All three conclusions
also hold if we restrict both promises to compact sets.
\end{theorem}

For a fixed input the countable sample stream almost surely misses
the difference from any fixed Borel representative. For radial inputs
we retain radii where the representative's spherical average exceeds
$1/2$. For $q_r$ we average over transverse spheres at each $z$ in
the same way. Fubini gives Borel representatives of the prescribed
symmetry agreeing almost everywhere. This preserves distance and
requires no knowledge of the subspace by the tester.

The test in each upper bound rejects exactly when a negative lies
in the positive hull. One may enumerate affinely independent positive
subsets of size at most $n+1$ and solve for barycentric coordinates.
This finite test also gives joint measurability of hull membership in
the point and the sample. Only samples are charged here. Conversely,
include the entire sample stream in the seed. The countable polytope
argument of Section~\ref{sec:polytope} applies simultaneously to every
terminating prefix outside one null set of seeds. If the first $q$
samples from a far input contain a sampled negative in the hull of
sampled positives with probability $o(1)$, then the probability of
rejection by time $q$ is $o(1)$. For the stopping time $T$ we obtain
$\E T\ge q\Pr(T>q)\ge(2/3-o(1))q$.

\subsection{Radial alternatives}

\begin{proof}[Proof of the radial bounds]
We include a central ball in the positive set so that every negative
in the positive hull must lie near its outer radius. A single nearby
positive direction then suffices only if the other positives can cancel
its transverse displacement.

Let $C=C_\eps$ satisfy $1-2/C^2>2\eps$, and set $r=\sqrt n-C$,
$R=\sqrt n+C$. For large $n$ we have $r>0$. The annulus
$r\le |x|\le R$ has mass $m\ge1-2/C^2$ by Chebyshev, since
$\Var(|X|^2)=2n$ and $||X|-\sqrt n|>C$ implies
$\big||X|^2-n\big|>C\sqrt n$. Partition the annulus into $2j$
successive shells of equal Gaussian mass. The set $S$ consists of the
closed ball of radius $r$ and the even-numbered closed shells. Shared
boundaries have measure zero.

The radial law is the same in every direction, and a convex set cuts
the annulus along each ray in an interval, possibly empty. Its excess
of positive over negative mass in that interval is at most $m/(2j)$,
since the cumulative signed mass oscillates between $-m/(2j)$ and zero.
The error on each ray is at least $m/2-m/(2j)$, which exceeds $\eps$
for $j$ sufficiently large in terms of $\eps$ alone. Integration proves
farness.
One may replace the convex competitor by its closure before slicing.

For a negative $x$ in the positive hull let $\delta=n^{-1/6}$
and $u=x/|x|$. Call a positive $z$ near if
$|z/|z|-u|\le\delta$. We may ignore the null event of a zero sample.
For a convex representation $x=\sum_i\lambda_i z_i$, put $v_i=z_i/|z_i|$.
Taking the component in direction $u$ gives
\begin{equation}\label{eq:angular}
 \sum_i\lambda_i|z_i|\,|v_i-u|^2
 =2\left(\sum_i\lambda_i|z_i|-|x|\right)\le 4C .
\end{equation}
All far terms together have total weighted length at most $4C/\delta^2$
and total transverse displacement at most $4C/\delta$.
Consequently the sum of the near terms has projection at least
$r-4C/\delta^2\ge\sqrt n/2$ onto $u$ for large $n$, and transverse
component of norm at most $4C/\delta$. In particular the span of the
near directions contains a unit vector within $16C\delta^2$ of $u$.

For a uniform direction, the probability of lying within Euclidean
distance $b\le1/2$ of a specified unit vector is between
$(c_1b)^{n-1}$ and $(c_2b)^{n-1}$ for absolute $c_1,c_2>0$.
Indeed integrate $\sin^{n-2}\theta$ up to $2\arcsin(b/2)$ and divide
by its integral to $\pi$, using $2\theta/\pi\le\sin\theta\le\theta$
up to $\pi/2$ and integrating the denominator also on $[\pi/4,\pi/2]$.

Let $q=\lfloor c^n\delta^{-n}\rfloor$ for sufficiently small
$c=c_\eps>0$. By Carath\'eodory's theorem, or the elimination in
Section~\ref{sec:recovery}, at most $n+1$ distinct positives suffice.
If a witness uses $k\ge1$ near terms, each of the last $k-1$ of their
directions is within $2\delta$ of the first. Fix an ordered tuple of
$k+1$ distinct sample indices and discard all label and radius
constraints. Given the first $k$ directions, the last is uniform and
must lie within $16C\delta^2$ of a unit vector in their span.
Cover the unit sphere in the span by a $\delta^2$-net of size at most
$(3/\delta^2)^k$. A union bound over the tuples gives
\[
 \Pr(\text{witness among the first }q)
 \le\sum_{k=1}^{n+1}q^{k+1}
 (C_1\delta)^{(k-1)(n-1)}(3/\delta^2)^k
 (C_1\delta^2)^{n-1}=o(1),
\]
where $C_1\ge1$ depends only on $\eps$. Indeed the $k$th summand is
at most $(c C_1)^{n(k+1)}3^k\delta^{-3k-1}$, summable with vanishing
sum for $cC_1<1$. The expected cost on $S$ is at least
$(2/3-o(1))q$.

\paragraph{Matching upper bound for radial alternatives.}
The hull test now uses three independent batches of
$N=\ceil{C_2^n\delta^{-n}}$ samples for sufficiently large $C_2=C_2(\eps)$.
The first positive hull contains a ball that absorbs transverse error.
The other two batches supply a pair at the finer angular scale $\delta^2$.

With $C$ sufficiently large the mass outside $[r,R]$ in radius
is less than $\eps/8$. A radial far input has negative mass at least
$\eps$, so some $a_0\in[r,R]$ cuts off negative mass $\eps/4$ in
$[r,a_0]$. Farness from the ball of radius $a_0$ forces
positive mass at least $\eps/2$ in $(a_0,R]$. There is an
$h=h_\eps\in(0,1)$ such that positives in $[a_0+h,R]$ have
mass at least $\eps/4$. Indeed the density of a chi radius is uniformly
bounded for $n\ge2$. Its mode is $\sqrt{n-1}$ and the second derivative
of its log density on the unit interval to the right of the mode is
between $-2$ and $-1$, so the integral there bounds the maximum by $\exp(1)$.
These intervals only enter the proof. The tester uses all labels.

Directions remain independent and uniform conditional on the radii.
In the first batch require a positive of radius in $[a_0+h,R]$
within $\delta/2$ of each direction of a $\delta/2$-net of the sphere.
The failure probability is at most
\[
 (1+4/\delta)^n
 \exp\big(-N(\eps/4)(c_1\delta/2)^{n-1}\big)=o(1)
\]
for $C_2$ large. Separation then puts the centered ball of radius
$R_*=r(1-\delta^2)$ in the positive hull.

With probability $1-o(1)$ the second and third batches contain at
least $\eps N/8$ negatives and positives, respectively, in the two
specified intervals, by the binomial variance bound. Conditional on
the radii, count cross pairs of these two groups with direction
distance at most $h\delta^2/64$. Distinct pair indicators are pairwise
independent, even with one shared index, by rotation invariance.
The conditional variance is at most the mean, which is at least
$(\eps N/8)^2(c_1h\delta^2/64)^{n-1}\to\infty$ for $C_2$ large.
Thus such a pair exists with probability $1-o(1)$.

Write the pair as a negative $au$ and a positive $bv$, with $b-a\ge h$.
Put $\lambda=h\delta/16$. For large $n$, $b-R_*\le 2/\delta$,
$\lambda R_*\ge h/(32\delta^2)$ and $\lambda b>b-a$. Consequently
$0\le\lambda b-(b-a)\le\lambda R_*-h/2$. Now
\[
 \begin{aligned}
 |au-(1-\lambda)bv|^2
 &=\big(\lambda b-(b-a)\big)^2+(1-\lambda)ab|u-v|^2\\
 &\le(\lambda R_*-h/2)^2+4n(h\delta^2/64)^2
 \le(\lambda R_*)^2 ,
 \end{aligned}
\]
since $n=\delta^{-6}$. Hence the negative lies in the convex hull of
$bv$ and the first ball. All three batches together use
$\exp((n\log n)/6+O_\eps(n))$ samples, proving the radial upper bound.
\end{proof}

\subsection{A smooth variation of the radius forces a second close point}

\begin{proof}[Proof of the lower bounds for $q_r$ and $q_{\rm all}$]
It suffices to use a single distinguished coordinate. Its label rule
is allowed for every fixed $r\ge1$ by recovering the transverse radius
from the remaining $r-1$ coordinates and the norm in dimension $n-r$.
Write $n=m+1$ and $(z,u)\in\R\times\R^m$. We use a compact set
\[
 S=\{(z,u):|z|\le M,\ |u|^2\le m+\sqrt m\,f(z)\}
\]
with $M$, $\|f\|_\infty\le C$ and $\|f''\|_\infty\le L$ bounded in
terms of $\eps$ alone. To obtain it, take the alternating strips
$S_j$ of Section~\ref{sec:limits} with slack
$\sigma=1/2-1/(2j)-\eps>0$. For sufficiently large $M,C$, both
$\Pr(|z|>M)$ and $2/C^2$ are less than $\sigma/3$. On $[-M,M]$
let $f$ equal $C$ on the positive strips and $-C$ elsewhere, smoothing
the jumps within intervals of total Gaussian mass less than $\sigma/3$
by a fixed $C^2$ interpolation. Since
$\Pr(\big||u|^2-m\big|\ge C\sqrt m)\le 2/C^2$, the two sets differ
on mass less than $\sigma$. Thus $S$ is $\eps$-far.

Suppose a negative $(z,u)$ is a convex combination of at most $n+1$
positive points $(z_i,u_i)$ with strictly positive weights $\lambda_i$.
Then $|z|\le M$ and $\sqrt m-C\le |u|\le \sqrt m+C$ for large $m$.
The variance identity and Taylor's formula give, for each index $j$,
\begin{align*}
 \sum_i\lambda_i|u_i-u|^2
 &<\sqrt m\Big(\sum_i\lambda_i f(z_i)-f(z)\Big)\\
 &\le \tfrac12 L\sqrt m\sum_i\lambda_i|z_i-z|^2
 \le 2LM^2\sqrt m(1-\lambda_j).
\end{align*}
For the last step replace the mean $z$ by $z_j$ in the sum of
squares. Let $j$ index a point closest to $u$ in the last $m$ coordinates.
Since $1-\lambda_j>0$, at least one other point, and hence also $j$,
has $|u_i-u|\le\sqrt{2L}M m^{1/4}$. The factor $1-\lambda_j$
prevents a very large weight on one point from defeating the argument.

Put $v=u/|u|$ and $v_i=u_i/|u_i|$, ignoring zero samples as before.
At least two directions $v_i$ are within $O_\eps(m^{-1/4})$ of $v$.
Call all directions within $\delta=m^{-3/16}$ near. Applying
\eqref{eq:angular} in $\R^m$ to $u=\sum_i\lambda_i u_i$, the far terms
have weighted length at most $4C/\delta^2=o(\sqrt m)$ and transverse
displacement at most $4C/\delta$. Thus $v$ is within
$16C/(\sqrt m\,\delta)=16C m^{-5/16}$ of a unit vector in the near span.

Among the $k\ge2$ near positives, list the two closest to the negative
first. The second direction is within $O_\eps(m^{-1/4})$ of the first
and the others within $2\delta$. For a fixed ordered tuple of $k+1$
distinct indices, including the negative, we impose only these distance
constraints, dropping the ordering by distance, labels and radii.
Conditioning on the first $k$ directions leaves a fresh uniform
direction to test against an $m^{-5/16}$-net in their span. For
$q=\lfloor c^m m^{3m/16}\rfloor$ the probability of any witness is at most
\[
 \sum_{k=2}^{n+1}q^{k+1}
 (C_1m^{-1/4})^{m-1}(C_1\delta)^{(k-2)(m-1)}
 (3m^{5/16})^k(C_1m^{-5/16})^{m-1}=o(1).
\]
Indeed $4+3(k-2)+5=3(k+1)$, so the summands are bounded by
$(c C_1)^{m(k+1)}3^k m^{(8k+3)/16}$ for $C_1\ge1$ depending only on
$\eps$. For $c C_1<1$ the sum tends to zero. The bound follows from
$m\log m=n\log n-O(\log n)$.
\end{proof}

\subsection{Finding a triple without knowing the subspace}

Write $m=n-r$ and call $(z,w)=(z,|u|-\sqrt m)$ the profile.
Two positives with close transverse directions can retain nearly all
their interpolated radius. We seek a negative with a smaller radius
and with $z$ close to the same interpolation. For $r>1$ exact
alignment of three independent $z$'s has probability zero. We allow
an error of order $m^{-1/8}$ and absorb it using a fourth sample
batch. A difficulty is that the labels in profile space can oscillate
on arbitrarily fine scales. We address it by averaging over the
interpolation weight before taking a limit.

\begin{proof}[Proof of the upper bound for $q_r$]
Rotation preserves the Gaussian law and the hull event, so we may align
the distinguished subspace separately for each input. We claim that
four batches of $N=\ceil{(C_2m^{3/16})^m}$ samples suffice for some
$C_2=C_2(\eps,r)$ and all sufficiently large $m$. Otherwise there are
strictly increasing $m_j$ and far inputs on which $C_2=j$ gives success
below $2/3$. We will find a subsequence on which a single finite $C_2$
gives success tending to one. This contradicts monotonicity of the hull
event in the sample size. The argument gives no numerical estimate of
the dependence on $\eps,r$.

\paragraph{A violation in the limiting profiles.}
The subprobabilities of positive and negative profiles are tight.
Their sum converges to $N(0,I_r)\otimes N(0,1/2)$ by applying the
central limit theorem to $|u|^2$ and dividing the centered square by
$|u|+\sqrt m$. Along a weakly convergent subsequence the two limits are dominated
by this sum, so they have densities $f,g$. Each has mass at least
$\eps$. The densities can overlap and $f+g$ is the Gaussian density
above. Here $e$ denotes the last unit vector in profile space.
For some truncation of $f$ to a ball, some $t\in(0,1)$ and
$D>0$, the density of
\[
 (1-t)X+tY-De
\]
for two independent positive profiles from this truncated measure
has positive integral against $g$. We use unnormalized measures.

Indeed, form the union $U$ of the positivity sets of these densities
over all such parameters and all positive integer ball radii. Each density is
a convolution of two scaled $L^2$ functions, so it is continuous
jointly in the location, $t$ and $D$ by continuity of translation
and dilation in $L^2$. If every integral vanished, then $g=0$ almost
everywhere on $U$, using a countable subcover. Also $U$ contains
almost every point of positive $f$. At a density point of
$\{f>1/j\}$ inside a truncation ball, take $t=1/2$, $D=0$.
The set and its reflection about that point overlap in positive
measure in a small ball. The convolution is positive there at the
center, and remains positive for small $D>0$.

It follows that $f$ agrees almost everywhere on the open set $U$
with the positive Gaussian density. Thus any two points of $U$ have
neighborhoods with $f$ bounded below almost everywhere. Their strict
convex combinations, shifted down by any $D>0$, belong to $U$ by
convolving these neighborhoods. This holds also for $D=0$ by
continuity from a positive convolution value at zero shift.
Taking equal endpoints shows downward closure. Hence $U$ is convex
and downward closed. Its inverse image under the profile map is
convex by the triangle inequality. The boundary of $U$ has zero
limiting mass, so the positive mass outside $U$ and the negative
mass inside both tend to zero. This contradicts farness.

Let $K$ be the closed convex hull of the $z$-projection of the support
of $f$ (as a measure). Almost every positive profile projects to
$\operatorname{int} K$, since the projected law has a density. So do
the interpolations just considered. We may restrict the negative
profiles to a bounded region with $z$ in a ball $B$ of radius $\rho>0$
whose concentric triple lies in $\operatorname{int} K$, preserving a
positive integral. A countable cover by such balls and truncation
of $w$ suffice. These restrictions have null boundaries.
By continuity we may average over a closed interval $I\subset(0,1)$
of weights and a closed interval $J\subset(0,\infty)$ of downward
shifts, both of positive length, retaining a strictly positive integral.
There is $0<h<1/4$ with $I\subset[h,1-h]$ and $\min J\ge h$.

\paragraph{Stability at shrinking spatial tolerances.}
Write $f_m,g_m$ for the actual profile densities restricted to the
chosen positive and negative regions. They converge weakly as measures
to the corresponding restrictions of $f,g$. They have common bounded
support and uniformly bounded densities by the chi density estimate
in the radial proof. If $a_m\in\R^r$ tends to zero, then
\begin{equation}\label{eq:profile}
 \int_{I\times J}\iint f_m(x)f_m(y)
 g_m\big((1-t)x+ty-De+(a_m,0)\big)
 \dd x\dd y\dd t\dd D
\end{equation}
converges to the strictly positive limiting integral.

Weak convergence alone gives no control at a shrinking tolerance.
Averaging over $t$ supplies the missing uniform tail bound. With
Fourier phase $-2\pi i\,x\cdot\xi$, Plancherel writes
\eqref{eq:profile} as the integral over $\xi,t,D$ of
\[
 \widehat f_m((1-t)\xi)\widehat f_m(t\xi)
 \overline{\widehat g_m(\xi)}
 \exp\!\big(-2\pi i\,((a_m,0)-De)\cdot\xi\big).
\]
On bounded frequencies weak convergence gives pointwise convergence
and the integrands are uniformly bounded. The one-dimensional marginal
of $f_m$ in any unit direction has uniformly bounded $L^2$ norm by the
support and density bounds. Plancherel on the line through $\xi$,
with $u=(1-t)|\xi|$, gives
\[
 \int_I|\widehat f_m((1-t)\xi)|^2\dd t\le C/|\xi| .
\]
Cauchy--Schwarz in $t$ now bounds the integral over $|\xi|>R$
of the squared modulus of the $t$-integral of the two $f_m$ factors by
\[
 \frac C R\int_I\int|\widehat f_m(t\xi)|^2\dd\xi\dd t=O(1/R),
\]
using $t\ge h$ and fixed $r$. Integration in $D$ costs a fixed factor.
Pairing with $\widehat g_m$, bounded in $L^2$, gives a tail
$O(R^{-1/2})$ uniformly in $m$. This proves the claim.

Put $\lambda=(h/16)m^{-1/8}$. The lower bound in \eqref{eq:profile}
is uniform over $|a_m|\le\rho\lambda$, by the sequence criterion.
Integrating over this ball gives a factor of order $m^{-r/8}$.
For fixed $x,y,t$ the change from $(a_m,D)$ to the negative profile
has absolute determinant one. Since $|I|\le1$, three independent samples have probability at least
$c m^{-r/8}$ of being two positives and a negative in the specified
regions with, for some $t\in I$,
\[
 |z_0-z_t|\le\rho\lambda,\quad z_t=(1-t)z_1+tz_2,\quad
 (1-t)w_1+tw_2-w_0\in J .
\]
The indices $1,2,0$ denote the two positives and the negative.
The admissible weights form a compact interval when nonempty.
Its left endpoint is a measurable choice determined by the profiles
alone, before any transverse direction is exposed.

\paragraph{\texorpdfstring{T\kern0.04em wo}{Two} angular tests.}
Set $\delta=m^{-3/16}$, $\sigma=(h/8)m^{-1/4}$ and
$\tau=(h/64)m^{-5/16}$. There are finitely many bounded open
neighborhoods of positive support points such that selecting one point
from each gives a projected hull containing the concentric double of
$B$. Indeed a
finite inscribed polytope in the triple ball can strictly contain the
double ball. Approximate its vertices by finite convex combinations
of support projections, then shrink the neighborhoods to preserve
the strict margin. Each has positive-label probability bounded below
along the subsequence. Enlarge $C$ so $|w|\le C$ in these neighborhoods
and in the three regions above.

In the first batch require, in each neighborhood, a positive within
$\delta/2$ in transverse direction of each member of a $\delta/2$-net.
This holds with probability $1-o(1)$ for $C_2$ large by the radial
cap argument. At every $z$ in the double ball, the section of the
first positive hull contains the centered transverse ball of radius
$R_*=(\sqrt m-C)(1-\delta^2)$. Indeed for each direction interpolate
the corresponding positives to $z$. All have projection at least
$R_*$ in that direction, so separation in the section proves the claim.

Each of the three roles in a triple has a fresh batch. With probability
$1-o(1)$ there are at least $(c/2)m^{-r/8}N^3$ eligible profile
triples, since pairs of triples with any common index number $O(N^5)$
and disjoint triples are independent. Condition on all profiles.
The transverse directions remain independent and uniform. For a
candidate triple write $a=\sqrt m+w_0$, $b_i=\sqrt m+w_i$ for $i=1,2$,
and let $v_i$ be the three transverse directions. Define
\[
 W=(1-t)b_1v_1+tb_2v_2,\qquad b=|W|.
\]
A triple qualifies if it passes the following tests in order.
The first guarantees $b>0$, so we evaluate the second only on
success of the first.
\begin{equation}\label{eq:triple}
 |v_1-v_2|\le\sigma,\qquad |v_0-W/b|\le\tau .
\end{equation}
For such a triple $b\ge a+h/2$ since the projection of $W$ on $v_1$
loses at most $b_2\sigma^2/2$ from the interpolated radius.
With $\lambda$ as above, for large $m$,
$b-R_*\le2m^{1/8}$, $\lambda R_*\ge(h/32)m^{3/8}$ and
$0\le\lambda b-(b-a)\le\lambda R_*-h/4$. Hence
\[
 |av_0-(1-\lambda)W|^2
 \le(\lambda R_*-h/4)^2+4m\tau^2\le(\lambda R_*)^2.
\]
The required correcting section is at
$z_*=(z_0-(1-\lambda)z_t)/\lambda$, with $|z_*-z_0|\le\rho$.
It lies in the double ball. Giving the interpolated pair weight
$1-\lambda$ and this section weight $\lambda$ puts the negative in
the positive hull.

\paragraph{Dependence between triples.}
Write $p,q$ for cap probabilities of radii $\sigma,\tau$ on the
transverse unit sphere. Each indicator has mean $pq$. The expected
count is at least $(c/2)m^{-r/8}N^3pq\to\infty$ for $C_2$ large,
since $3\cdot3=4+5$ in units of $1/16$. Disjoint triples are independent.
For one shared index they are independent conditional on the shared
direction, and rotation invariance makes both conditional means constant.
Two shared positives give joint probability $pq^2$.

If a positive and the negative are shared, the joint probability is
at most $pq^2 C_3^m$ for a fixed $C_3$ along this subsequence. Indeed, after fixing the
first triple, write the second interpolated vector up to scaling as
$F(y)=(1-s)x+sy$, where $x$ is the shared positive direction and $y$
is fresh. Here $s\ge h/2$ for large $m$. On $|x-y|\le\sigma$ the norm
is at least $1/2$. The identity
$|F(y)|^2=1-s(1-s)|x-y|^2$ gives
\[
 \big||F(y)|-|F(y')|\big|\le2s\sigma|y-y'|
\]
for two admissible directions. Their normalized images are within
$2\tau$ of each other. Consequently
$s|y-y'|\le2\tau+2s\sigma|y-y'|$ and the admissible set, if nonempty,
is in a cap of radius $8\tau/h$. Its probability is at most $C_3^m q$
by the two cap estimates.

Write $Z$ for the count and $\mathcal F$ for all profiles. On the
event that the number of eligible profile triples is at least
$(c/2)m^{-r/8}N^3$, enlarging $C_3$ if needed gives
\[
 \frac{\Var(Z\mid\mathcal F)}{(\E[Z\mid\mathcal F])^2}
 \le \frac1{\E[Z\mid\mathcal F]}+\frac{C_3^m}{N^2p}=o(1),
\]
since there are at most $3N^4$ ordered pairs sharing two indices and
$2\cdot3>4$. Here $C_3^m$ also absorbs the polynomial $m^{r/4}$.
A triple exists with probability tending to one. The hull test uses
all four batches without locating the profiles or the subspace.
Since $m=n-r$ with $r$ fixed, this proves the matching bound.
\end{proof}

\subsection{Covering positives at a scale chosen by the analysis}

The distribution of positives is a Gaussian conditioned on a
measurable set. Even when the set has positive mass it may have no
interior and the conditional law need not be log-concave.
Brazitikos, Giannopoulos and Pafis~\cite[Theorems 1.4 and 1.5]{BGP}
give threshold estimates under additional hypotheses for centered
log-concave laws, with the upper estimate for uniform laws on convex
bodies. For arbitrary laws, B\'ar\'any et al.~\cite[Theorem 1.2]{BFGHR}
relate expected missing mass to the mass of points in halfspaces of
small probability. Here we need control uniform in $S$ as the
dimension grows.

Around a typical positive we seek a Gaussian cloud with a positive fraction of
its points in $S$ and no substantial bias in any direction. A return
estimate gives the mass on many scales. The heat equation bounds the
number of scales on which the bias can be large.

\begin{lemma}\label{lem:returns}
Let $G\sim\gamma$, $P_tf(x)=\E f(x+\sqrt t\,G)$ and $g_t=P_t\ind_S$.
For $0<p<1$, set $a=p^2/16$ and $b=a^2/16$. There is $c_p>0$
independent of $n,S$ such that, except on a subset of $S$ of Gaussian
mass less than $p$, each $x\in S$ admits a time
$t\in[c_p/\sqrt n,1/\sqrt n]$ with
\[
 g_t(x)\ge a,\qquad
 |\E[G\ind_S(x+\sqrt t\,G)]|=\sqrt t\,|\nabla g_t(x)|\le b .
\]
\end{lemma}
\begin{proof}
If all scales failed on the same set of substantial mass, disjoint
time intervals would require more gradient energy than the heat
equation allows. Fix an integer $J>16/(p^2b^2)$ and set $c_p=a^{J+1}$.
Replacing $S$ by a Borel representative leaves the convolutions
unchanged and affects the exceptional set only on a null set.
Differentiating the Gaussian kernel gives the asserted identity.
With $X\sim\gamma$, write $E_t=\E|\nabla g_t(X)|^2$.
The heat equation and integration by parts give
\[
 \frac{\mathrm d}{\mathrm dt}\E g_t(X)^2
 =-E_t+\tfrac12\E[(|X|^2-n)g_t(X)^2]\le -E_t+\sqrt{n/2}.
\]
Integrating from any positive time below $1/\sqrt n$ and using
$0\le g_t\le1$ gives $\int_0^{1/\sqrt n} E_t\dd t\le2$.

For any Borel $B$ of Gaussian mass at least $p$ and $T\le a/\sqrt n$,
$T>0$, start an independent standard Brownian motion $W$ at zero and set
$A=T^{-1}\int_0^T\ind_B(X+W_s)\dd s$. The law of $X+W_s$ has
total variation distance at most $s\sqrt{n/2}\le a$ from $\gamma$
for $s\le T$. Indeed the $L^1$ norm of the derivative of the
$N(0,(1+s)I)$ density in $s$ is
$\E\big||X|^2-n\big|/(2(1+s))$. Hence $\E A\ge p-a\ge3p/4$.
Expand $\E A^2$ over ordered pairs of times. Conditional on the first
location the increment over a lag $t$ is $N(0,tI)$. Replacing the law
of the first location by $\gamma$ costs at most $a$ after averaging,
so
\[
 \frac2{T^2}\int_0^T (T-t)\int_B P_t\ind_B\dd\gamma\dd t
 \ge (\E A)^2-a\ge p^2/2.
\]
Discarding $t<aT$ costs at most $2a$, leaving at least $3p^2/8$.

Now let $B$ be the subset of $S$ with no qualifying time in the
stated compact interval. This set is measurable by joint continuity
of the smoothed functions at positive times. Suppose $\gamma(B)\ge p$.
Whenever $[aT,T]$ lies in that interval, on $B$ either $g_t<a$ or
$\sqrt t|\nabla g_t|>b$ at each such $t$. Since $P_t\ind_B\le g_t$,
\[
 3p^2/8\le a+\frac2{b^2}\int_{aT}^T E_t\dd t.
\]
Here we used $2t(T-t)/T^2\le2$. Each interval consumes at least
$p^2b^2/8$ of the energy. The $J$ intervals with $T=a^j/\sqrt n$,
$1\le j\le J$,
have disjoint interiors, contradicting the energy bound.
\end{proof}

\begin{proof}[Proof of the unrestricted upper bound]
Apply Lemma~\ref{lem:returns} with $p=\eps/16$. Fix a qualifying $x$
with $|x|\le2\sqrt n$ and any qualifying $t$. Write
$A=\{x+\sqrt t\,G\in S\}$. For each unit vector $v$, $U=v\cdot G$
has density at most one, so $\E[|U|\ind_A]\ge(a/4)(a/2)=a^2/8$.
The bias bound gives $\E[U_+\ind_A]\ge (a^2/8-b)/2=a^2/32$.
Put $\eta=a^2/64$ and $D=2/\eta$. Cauchy--Schwarz yields
$\Pr(A,\ U\ge\eta)\ge\eta^2$. By Markov's inequality imposing
$|G|\le D\sqrt n$ leaves probability at least $\eta^2/2$.

On this event $y=x+\sqrt t\,G$ has norm at most $(2+D)\sqrt n$.
At $y$ the density of $\gamma$ divided by that of $N(x,tI)$ is
\[
 t^{n/2}\exp\big((|G|^2-|y|^2)/2\big)\ge(c'_p n^{-1/4})^n .
\]
Here $c'_p=\sqrt{c_p}\exp(-(2+D)^2/2)$ suffices.
Thus $N=\ceil{(C_p n^{1/4})^n}$ independent ordinary samples hit a
positive in the indicated region for every direction of an
$\eta/(2D\sqrt n)$-net, except with probability at most
$(1+4D\sqrt n/\eta)^n\exp(-2^n)=o(1)$ for $C_p$ large enough.
In every direction some positive then has displacement from $x$
with projection at least $\sqrt t\,\eta/2$. Separation puts $x$ in
the positive hull $H$.

The bound is uniform for each qualifying $x$. We integrate the
measurable indicator of a missed point, so no measurable choice of
$t$ is needed. Fubini and the Gaussian norm tail give
$\E\gamma(S\setminus H)\le p+o(1)$. With probability at least
$7/8-o(1)$ this missed mass is at most $\eps/2$. On a far input
$\gamma(H\setminus S)\ge\eps/2$ then follows from convexity of $H$.
An independent batch of $\ceil{2\log(24)/\eps}$ samples misses this
region with conditional probability at most $1/24$. The hull test on
the combined sample therefore succeeds with probability at least $2/3$
for large $n$, as required.
\end{proof}

\paragraph{The cost of covering most positives.}
The coefficient $1/4$ is sharp for the intermediate task of making
$\E\gamma(S\setminus H)$ small uniformly over $S$. Indeed the argument
above makes it at most $p+o(1)$ for any fixed $0<p<1$. Conversely take
$S$ to be the ball of radius $\sqrt n$. Its outer layer
$\sqrt n-1\le|x|\le\sqrt n$ has mass bounded below by an absolute
constant by the central limit theorem for $|X|^2$. For each fixed $x$
in this layer, membership in $H$ requires some positive with projection
at least $|x|$ on $x/|x|$. Its direction must be within $\sqrt2\,n^{-1/4}$
of $x/|x|$. For at most $(c n^{1/4})^n$ samples, the cap estimate and
a union bound make the probability $o(1)$ for small absolute $c$.
Integrating over the layer proves the assertion. The ball is convex,
so this obstruction concerns coverage alone. Testing requires just
one negative in the positive hull. Whether this weaker requirement
improves the coefficient $1/4$ for general inputs remains open.

\section{Verification scope}\label{sec:checks}

The companion script \texttt{verify.py} checks finite instances of
transport and Gaussian identities, rounded query counts, and examples
of certificate recovery and transcript simulation. It also checks
interpolation weights, angular exponents and scalar bounds in the
sample arguments. It does not run the full testers. The probability
estimates, limiting arguments and uniform guarantees are proved in
the text.

\section*{Author contributions and use of AI}
Qian Peng and Peiwei Wu conceived the research program, formulated the algorithmic framework and proof strategy, reviewed and revised the manuscript, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, verification scripting, and manuscript drafting.

\end{document}